\def\PlaneBoundOnly{1}
\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\PlaneBoundOnly
\usepackage{geometry,etoolbox}
\fi
\usepackage{amsmath,amssymb,mathtools,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{PlotBlue}{HTML}{007698}
\definecolor{PlotRust}{HTML}{BD4B19}
\definecolor{PlotInk}{HTML}{465663}
\tikzset{
  paper plot/.style={x=1mm,y=1mm,font=\small,line join=round,line cap=round,
                     >={Stealth[length=1.65mm,width=1.18mm]}},
  axis/.style={draw=PlotInk,line width=.48pt,->},
  tick/.style={draw=PlotInk,line width=.48pt},
  guide/.style={draw=PlotInk!75,line width=.44pt,dash pattern=on 2pt off 2pt},
  blue curve/.style={draw=PlotBlue,line width=1.05pt},
  rust curve/.style={draw=PlotRust,line width=1.05pt},
  solid mark/.style={circle,inner sep=0pt,minimum size=1.7mm,fill=#1},
  open mark/.style={circle,inner sep=0pt,minimum size=1.85mm,
                    fill=white,draw=#1,line width=.85pt}
}
\def\TriangleOval{%
  (0.4082483,0.0000000)--%
  (0.4053296,0.0070751)--%
  (0.4023934,0.0140519)--%
  (0.3994426,0.0209339)--%
  (0.3964793,0.0277245)--%
  (0.3935057,0.0344273)--%
  (0.3905233,0.0410456)--%
  (0.3875333,0.0475831)--%
  (0.3845369,0.0540431)--%
  (0.3815349,0.0604292)--%
  (0.3785278,0.0667447)--%
  (0.3755159,0.0729929)--%
  (0.3724996,0.0791772)--%
  (0.3694788,0.0853009)--%
  (0.3664535,0.0913671)--%
  (0.3634235,0.0973790)--%
  (0.3603884,0.1033397)--%
  (0.3573479,0.1092522)--%
  (0.3543014,0.1151195)--%
  (0.3512483,0.1209445)--%
  (0.3481880,0.1267301)--%
  (0.3451196,0.1324790)--%
  (0.3420424,0.1381941)--%
  (0.3389555,0.1438781)--%
  (0.3358579,0.1495336)--%
  (0.3327486,0.1551632)--%
  (0.3296265,0.1607696)--%
  (0.3264906,0.1663553)--%
  (0.3233396,0.1719227)--%
  (0.3201722,0.1774744)--%
  (0.3169873,0.1830127)--%
  (0.3137834,0.1885401)--%
  (0.3105592,0.1940589)--%
  (0.3073132,0.1995715)--%
  (0.3040438,0.2050802)--%
  (0.3007496,0.2105871)--%
  (0.2974288,0.2160947)--%
  (0.2940798,0.2216050)--%
  (0.2907008,0.2271204)--%
  (0.2872900,0.2326428)--%
  (0.2838454,0.2381746)--%
  (0.2803652,0.2437177)--%
  (0.2768471,0.2492742)--%
  (0.2732891,0.2548462)--%
  (0.2696890,0.2604357)--%
  (0.2660444,0.2660444)--%
  (0.2623530,0.2716745)--%
  (0.2586121,0.2773276)--%
  (0.2548193,0.2830055)--%
  (0.2509717,0.2887099)--%
  (0.2470664,0.2944423)--%
  (0.2431007,0.3002043)--%
  (0.2390712,0.3059972)--%
  (0.2349748,0.3118221)--%
  (0.2308082,0.3176802)--%
  (0.2265677,0.3235723)--%
  (0.2222498,0.3294989)--%
  (0.2178506,0.3354605)--%
  (0.2133660,0.3414570)--%
  (0.2087920,0.3474882)--%
  (0.2041241,0.3535534)--%
  (0.1993580,0.3596513)--%
  (0.1944889,0.3657803)--%
  (0.1895119,0.3719380)--%
  (0.1844220,0.3781212)--%
  (0.1792142,0.3843261)--%
  (0.1738831,0.3905477)--%
  (0.1684232,0.3967801)--%
  (0.1628290,0.4030160)--%
  (0.1570951,0.4092467)--%
  (0.1512158,0.4154619)--%
  (0.1451856,0.4216495)--%
  (0.1389991,0.4277953)--%
  (0.1326513,0.4338828)--%
  (0.1261374,0.4398933)--%
  (0.1194531,0.4458049)--%
  (0.1125948,0.4515931)--%
  (0.1055600,0.4572304)--%
  (0.0983469,0.4626859)--%
  (0.0909556,0.4679257)--%
  (0.0833873,0.4729131)--%
  (0.0756457,0.4776084)--%
  (0.0677365,0.4819702)--%
  (0.0596678,0.4859553)--%
  (0.0514507,0.4895207)--%
  (0.0430990,0.4926242)--%
  (0.0346296,0.4952259)--%
  (0.0260619,0.4972904)--%
  (0.0174181,0.4987879)--%
  (0.0087222,0.4996958)--%
  (0.0000000,0.5000000)--%
  (-0.0087222,0.4996958)--%
  (-0.0174181,0.4987879)--%
  (-0.0260619,0.4972904)--%
  (-0.0346296,0.4952259)--%
  (-0.0430990,0.4926242)--%
  (-0.0514507,0.4895207)--%
  (-0.0596678,0.4859553)--%
  (-0.0677365,0.4819702)--%
  (-0.0756457,0.4776084)--%
  (-0.0833873,0.4729131)--%
  (-0.0909556,0.4679257)--%
  (-0.0983469,0.4626859)--%
  (-0.1055600,0.4572304)--%
  (-0.1125948,0.4515931)--%
  (-0.1194531,0.4458049)--%
  (-0.1261374,0.4398933)--%
  (-0.1326513,0.4338828)--%
  (-0.1389991,0.4277953)--%
  (-0.1451856,0.4216495)--%
  (-0.1512158,0.4154619)--%
  (-0.1570951,0.4092467)--%
  (-0.1628290,0.4030160)--%
  (-0.1684232,0.3967801)--%
  (-0.1738831,0.3905477)--%
  (-0.1792142,0.3843261)--%
  (-0.1844220,0.3781212)--%
  (-0.1895119,0.3719380)--%
  (-0.1944889,0.3657803)--%
  (-0.1993580,0.3596513)--%
  (-0.2041241,0.3535534)--%
  (-0.2087920,0.3474882)--%
  (-0.2133660,0.3414570)--%
  (-0.2178506,0.3354605)--%
  (-0.2222498,0.3294989)--%
  (-0.2265677,0.3235723)--%
  (-0.2308082,0.3176802)--%
  (-0.2349748,0.3118221)--%
  (-0.2390712,0.3059972)--%
  (-0.2431007,0.3002043)--%
  (-0.2470664,0.2944423)--%
  (-0.2509717,0.2887099)--%
  (-0.2548193,0.2830055)--%
  (-0.2586121,0.2773276)--%
  (-0.2623530,0.2716745)--%
  (-0.2660444,0.2660444)--%
  (-0.2696890,0.2604357)--%
  (-0.2732891,0.2548462)--%
  (-0.2768471,0.2492742)--%
  (-0.2803652,0.2437177)--%
  (-0.2838454,0.2381746)--%
  (-0.2872900,0.2326428)--%
  (-0.2907008,0.2271204)--%
  (-0.2940798,0.2216050)--%
  (-0.2974288,0.2160947)--%
  (-0.3007496,0.2105871)--%
  (-0.3040438,0.2050802)--%
  (-0.3073132,0.1995715)--%
  (-0.3105592,0.1940589)--%
  (-0.3137834,0.1885401)--%
  (-0.3169873,0.1830127)--%
  (-0.3201722,0.1774744)--%
  (-0.3233396,0.1719227)--%
  (-0.3264906,0.1663553)--%
  (-0.3296265,0.1607696)--%
  (-0.3327486,0.1551632)--%
  (-0.3358579,0.1495336)--%
  (-0.3389555,0.1438781)--%
  (-0.3420424,0.1381941)--%
  (-0.3451196,0.1324790)--%
  (-0.3481880,0.1267301)--%
  (-0.3512483,0.1209445)--%
  (-0.3543014,0.1151195)--%
  (-0.3573479,0.1092522)--%
  (-0.3603884,0.1033397)--%
  (-0.3634235,0.0973790)--%
  (-0.3664535,0.0913671)--%
  (-0.3694788,0.0853009)--%
  (-0.3724996,0.0791772)--%
  (-0.3755159,0.0729929)--%
  (-0.3785278,0.0667447)--%
  (-0.3815349,0.0604292)--%
  (-0.3845369,0.0540431)--%
  (-0.3875333,0.0475831)--%
  (-0.3905233,0.0410456)--%
  (-0.3935057,0.0344273)--%
  (-0.3964793,0.0277245)--%
  (-0.3994426,0.0209339)--%
  (-0.4023934,0.0140519)--%
  (-0.4053296,0.0070751)--%
  (-0.4082483,0.0000000)--%
  (-0.4111462,-0.0071766)--%
  (-0.4140195,-0.0144579)--%
  (-0.4168637,-0.0218469)--%
  (-0.4196736,-0.0293464)--%
  (-0.4224433,-0.0369590)--%
  (-0.4251658,-0.0446867)--%
  (-0.4278332,-0.0525313)--%
  (-0.4304366,-0.0604939)--%
  (-0.4329656,-0.0685750)--%
  (-0.4354084,-0.0767743)--%
  (-0.4377519,-0.0850904)--%
  (-0.4399811,-0.0935209)--%
  (-0.4420792,-0.1020620)--%
  (-0.4440274,-0.1107085)--%
  (-0.4458049,-0.1194531)--%
  (-0.4473885,-0.1282866)--%
  (-0.4487531,-0.1371976)--%
  (-0.4498712,-0.1461720)--%
  (-0.4507134,-0.1551931)--%
  (-0.4512484,-0.1642410)--%
  (-0.4514439,-0.1732931)--%
  (-0.4512666,-0.1823236)--%
  (-0.4506836,-0.1913038)--%
  (-0.4496627,-0.2002027)--%
  (-0.4481746,-0.2089872)--%
  (-0.4461930,-0.2176229)--%
  (-0.4436971,-0.2260750)--%
  (-0.4406720,-0.2343095)--%
  (-0.4371104,-0.2422942)--%
  (-0.4330127,-0.2500000)--%
  (-0.4283881,-0.2574016)--%
  (-0.4232540,-0.2644784)--%
  (-0.4176352,-0.2712155)--%
  (-0.4115634,-0.2776031)--%
  (-0.4050755,-0.2836369)--%
  (-0.3982120,-0.2893180)--%
  (-0.3910158,-0.2946515)--%
  (-0.3835302,-0.2996466)--%
  (-0.3757982,-0.3043154)--%
  (-0.3678611,-0.3086721)--%
  (-0.3597578,-0.3127327)--%
  (-0.3515243,-0.3165139)--%
  (-0.3431932,-0.3200328)--%
  (-0.3347937,-0.3233065)--%
  (-0.3263518,-0.3263518)--%
  (-0.3178901,-0.3291848)--%
  (-0.3094279,-0.3318208)--%
  (-0.3009820,-0.3342744)--%
  (-0.2925664,-0.3365591)--%
  (-0.2841927,-0.3386876)--%
  (-0.2758705,-0.3406717)--%
  (-0.2676076,-0.3425221)--%
  (-0.2594101,-0.3442488)--%
  (-0.2512827,-0.3458610)--%
  (-0.2432291,-0.3473671)--%
  (-0.2352516,-0.3487748)--%
  (-0.2273518,-0.3500911)--%
  (-0.2195306,-0.3513225)--%
  (-0.2117882,-0.3524748)--%
  (-0.2041241,-0.3535534)--%
  (-0.1965376,-0.3545633)--%
  (-0.1890274,-0.3555089)--%
  (-0.1815920,-0.3563944)--%
  (-0.1742295,-0.3572234)--%
  (-0.1669379,-0.3579996)--%
  (-0.1597151,-0.3587259)--%
  (-0.1525585,-0.3594053)--%
  (-0.1454657,-0.3600403)--%
  (-0.1384342,-0.3606335)--%
  (-0.1314613,-0.3611870)--%
  (-0.1245442,-0.3617028)--%
  (-0.1176803,-0.3621827)--%
  (-0.1108666,-0.3626285)--%
  (-0.1041005,-0.3630416)--%
  (-0.0973790,-0.3634235)--%
  (-0.0906994,-0.3637754)--%
  (-0.0840588,-0.3640985)--%
  (-0.0774543,-0.3643937)--%
  (-0.0708832,-0.3646622)--%
  (-0.0643425,-0.3649046)--%
  (-0.0578296,-0.3651219)--%
  (-0.0513416,-0.3653145)--%
  (-0.0448757,-0.3654831)--%
  (-0.0384291,-0.3656283)--%
  (-0.0319990,-0.3657503)--%
  (-0.0255827,-0.3658498)--%
  (-0.0191774,-0.3659268)--%
  (-0.0127804,-0.3659816)--%
  (-0.0063888,-0.3660145)--%
  (-0.0000000,-0.3660254)--%
  (0.0063888,-0.3660145)--%
  (0.0127804,-0.3659816)--%
  (0.0191774,-0.3659268)--%
  (0.0255827,-0.3658498)--%
  (0.0319990,-0.3657503)--%
  (0.0384291,-0.3656283)--%
  (0.0448757,-0.3654831)--%
  (0.0513416,-0.3653145)--%
  (0.0578296,-0.3651219)--%
  (0.0643425,-0.3649046)--%
  (0.0708832,-0.3646622)--%
  (0.0774543,-0.3643937)--%
  (0.0840588,-0.3640985)--%
  (0.0906994,-0.3637754)--%
  (0.0973790,-0.3634235)--%
  (0.1041005,-0.3630416)--%
  (0.1108666,-0.3626285)--%
  (0.1176803,-0.3621827)--%
  (0.1245442,-0.3617028)--%
  (0.1314613,-0.3611870)--%
  (0.1384342,-0.3606335)--%
  (0.1454657,-0.3600403)--%
  (0.1525585,-0.3594053)--%
  (0.1597151,-0.3587259)--%
  (0.1669379,-0.3579996)--%
  (0.1742295,-0.3572234)--%
  (0.1815920,-0.3563944)--%
  (0.1890274,-0.3555089)--%
  (0.1965376,-0.3545633)--%
  (0.2041241,-0.3535534)--%
  (0.2117882,-0.3524748)--%
  (0.2195306,-0.3513225)--%
  (0.2273518,-0.3500911)--%
  (0.2352516,-0.3487748)--%
  (0.2432291,-0.3473671)--%
  (0.2512827,-0.3458610)--%
  (0.2594101,-0.3442488)--%
  (0.2676076,-0.3425221)--%
  (0.2758705,-0.3406717)--%
  (0.2841927,-0.3386876)--%
  (0.2925664,-0.3365591)--%
  (0.3009820,-0.3342744)--%
  (0.3094279,-0.3318208)--%
  (0.3178901,-0.3291848)--%
  (0.3263518,-0.3263518)--%
  (0.3347937,-0.3233065)--%
  (0.3431932,-0.3200328)--%
  (0.3515243,-0.3165139)--%
  (0.3597578,-0.3127327)--%
  (0.3678611,-0.3086721)--%
  (0.3757982,-0.3043154)--%
  (0.3835302,-0.2996466)--%
  (0.3910158,-0.2946515)--%
  (0.3982120,-0.2893180)--%
  (0.4050755,-0.2836369)--%
  (0.4115634,-0.2776031)--%
  (0.4176352,-0.2712155)--%
  (0.4232540,-0.2644784)--%
  (0.4283881,-0.2574016)--%
  (0.4330127,-0.2500000)--%
  (0.4371104,-0.2422942)--%
  (0.4406720,-0.2343095)--%
  (0.4436971,-0.2260750)--%
  (0.4461930,-0.2176229)--%
  (0.4481746,-0.2089872)--%
  (0.4496627,-0.2002027)--%
  (0.4506836,-0.1913038)--%
  (0.4512666,-0.1823236)--%
  (0.4514439,-0.1732931)--%
  (0.4512484,-0.1642410)--%
  (0.4507134,-0.1551931)--%
  (0.4498712,-0.1461720)--%
  (0.4487531,-0.1371976)--%
  (0.4473885,-0.1282866)--%
  (0.4458049,-0.1194531)--%
  (0.4440274,-0.1107085)--%
  (0.4420792,-0.1020620)--%
  (0.4399811,-0.0935209)--%
  (0.4377519,-0.0850904)--%
  (0.4354084,-0.0767743)--%
  (0.4329656,-0.0685750)--%
  (0.4304366,-0.0604939)--%
  (0.4278332,-0.0525313)--%
  (0.4251658,-0.0446867)--%
  (0.4224433,-0.0369590)--%
  (0.4196736,-0.0293464)--%
  (0.4168637,-0.0218469)--%
  (0.4140195,-0.0144579)--%
  (0.4111462,-0.0071766)--%
  cycle}
\def\ZeroMinimum{%
  (0.0000000,1.0000000)--%
  (0.0367700,1.0091506)--%
  (0.0738750,1.0183013)--%
  (0.1113148,1.0274519)--%
  (0.1490897,1.0366025)--%
  (0.1871994,1.0457532)--%
  (0.2256441,1.0549038)--%
  (0.2644237,1.0640544)--%
  (0.3035383,1.0732051)--%
  (0.3429878,1.0823557)--%
  (0.3827722,1.0915064)--%
  (0.4228916,1.1006570)--%
  (0.4633459,1.1098076)--%
  (0.5041352,1.1189583)--%
  (0.5452593,1.1281089)--%
  (0.5867185,1.1372595)--%
  (0.6285125,1.1464102)--%
  (0.6706415,1.1555608)--%
  (0.7131054,1.1647114)--%
  (0.7559043,1.1738621)--%
  (0.7990381,1.1830127)--%
  (0.8425068,1.1921633)--%
  (0.8863105,1.2013140)--%
  (0.9304491,1.2104646)--%
  (0.9749227,1.2196152)--%
  (1.0197312,1.2287659)--%
  (1.0648746,1.2379165)--%
  (1.1103529,1.2470671)--%
  (1.1561662,1.2562178)--%
  (1.2023145,1.2653684)--%
  (1.2487976,1.2745191)--%
  (1.2956157,1.2836697)--%
  (1.3427688,1.2928203)--%
  (1.3902568,1.3019710)--%
  (1.4380797,1.3111216)--%
  (1.4862375,1.3202722)--%
  (1.5347303,1.3294229)--%
  (1.5835580,1.3385735)--%
  (1.6327207,1.3477241)--%
  (1.6822183,1.3568748)--%
  (1.7320508,1.3660254)--%
  (1.7822183,1.3751760)--%
  (1.8327207,1.3843267)--%
  (1.8835580,1.3934773)--%
  (1.9347303,1.4026279)--%
  (1.9862375,1.4117786)--%
  (2.0380797,1.4209292)--%
  (2.0902568,1.4300798)--%
  (2.1427688,1.4392305)--%
  (2.1956157,1.4483811)--%
  (2.2487976,1.4575318)--%
  (2.3023145,1.4666824)--%
  (2.3561662,1.4758330)--%
  (2.4103529,1.4849837)--%
  (2.4648746,1.4941343)--%
  (2.5197312,1.5032849)--%
  (2.5749227,1.5124356)--%
  (2.6304491,1.5215862)--%
  (2.6863105,1.5307368)--%
  (2.7425068,1.5398875)--%
  (2.7990381,1.5490381)--%
  (2.8559043,1.5581887)--%
  (2.9131054,1.5673394)--%
  (2.9706415,1.5764900)--%
  (3.0285125,1.5856406)--%
  (3.0867185,1.5947913)--%
  (3.1452593,1.6039419)--%
  (3.2041352,1.6130926)--%
  (3.2633459,1.6222432)--%
  (3.3228916,1.6313938)--%
  (3.3827722,1.6405445)--%
  (3.4429878,1.6496951)--%
  (3.5035383,1.6588457)--%
  (3.5644237,1.6679964)--%
  (3.6256441,1.6771470)--%
  (3.6871994,1.6862976)--%
  (3.7490897,1.6954483)--%
  (3.8113148,1.7045989)--%
  (3.8738750,1.7137495)--%
  (3.9367700,1.7229002)--%
  (4.0000000,1.7320508)}
\def\PositiveMinimum{%
  (2.0000000,0.0000000)--%
  (2.0001389,0.0144334)--%
  (2.0005556,0.0288648)--%
  (2.0012500,0.0432923)--%
  (2.0022222,0.0577137)--%
  (2.0034722,0.0721271)--%
  (2.0050000,0.0865305)--%
  (2.0068056,0.1009220)--%
  (2.0088889,0.1152996)--%
  (2.0112500,0.1296614)--%
  (2.0138889,0.1440054)--%
  (2.0168056,0.1583297)--%
  (2.0200000,0.1726325)--%
  (2.0234722,0.1869119)--%
  (2.0272222,0.2011661)--%
  (2.0312500,0.2153932)--%
  (2.0355556,0.2295915)--%
  (2.0401389,0.2437593)--%
  (2.0450000,0.2578949)--%
  (2.0501389,0.2719965)--%
  (2.0555556,0.2860626)--%
  (2.0612500,0.3000916)--%
  (2.0672222,0.3140818)--%
  (2.0734722,0.3280318)--%
  (2.0800000,0.3419402)--%
  (2.0868056,0.3558054)--%
  (2.0938889,0.3696260)--%
  (2.1012500,0.3834008)--%
  (2.1088889,0.3971285)--%
  (2.1168056,0.4108077)--%
  (2.1250000,0.4244373)--%
  (2.1334722,0.4380162)--%
  (2.1422222,0.4515431)--%
  (2.1512500,0.4650171)--%
  (2.1605556,0.4784371)--%
  (2.1701389,0.4918022)--%
  (2.1800000,0.5051115)--%
  (2.1901389,0.5183640)--%
  (2.2005556,0.5315590)--%
  (2.2112500,0.5446957)--%
  (2.2222222,0.5577734)--%
  (2.2334722,0.5707913)--%
  (2.2450000,0.5837489)--%
  (2.2568056,0.5966456)--%
  (2.2688889,0.6094809)--%
  (2.2812500,0.6222542)--%
  (2.2938889,0.6349652)--%
  (2.3068056,0.6476134)--%
  (2.3200000,0.6601985)--%
  (2.3334722,0.6727202)--%
  (2.3472222,0.6851782)--%
  (2.3612500,0.6975722)--%
  (2.3755556,0.7099022)--%
  (2.3901389,0.7221679)--%
  (2.4050000,0.7343693)--%
  (2.4201389,0.7465064)--%
  (2.4355556,0.7585789)--%
  (2.4512500,0.7705871)--%
  (2.4672222,0.7825309)--%
  (2.4834722,0.7944104)--%
  (2.5000000,0.8062258)--%
  (2.5168056,0.8179771)--%
  (2.5338889,0.8296645)--%
  (2.5512500,0.8412884)--%
  (2.5688889,0.8528488)--%
  (2.5868056,0.8643460)--%
  (2.6050000,0.8757804)--%
  (2.6234722,0.8871523)--%
  (2.6422222,0.8984620)--%
  (2.6612500,0.9097098)--%
  (2.6805556,0.9208962)--%
  (2.7001389,0.9320215)--%
  (2.7200000,0.9430863)--%
  (2.7401389,0.9540909)--%
  (2.7605556,0.9650358)--%
  (2.7812500,0.9759215)--%
  (2.8022222,0.9867485)--%
  (2.8234722,0.9975173)--%
  (2.8450000,1.0082284)--%
  (2.8668056,1.0188825)--%
  (2.8888889,1.0294800)--%
  (2.9112500,1.0400215)--%
  (2.9338889,1.0505076)--%
  (2.9568056,1.0609390)--%
  (2.9800000,1.0713161)--%
  (3.0034722,1.0816396)--%
  (3.0272222,1.0919101)--%
  (3.0512500,1.1021283)--%
  (3.0755556,1.1122948)--%
  (3.1001389,1.1224102)--%
  (3.1250000,1.1324752)--%
  (3.1501389,1.1424903)--%
  (3.1755556,1.1524564)--%
  (3.2012500,1.1623739)--%
  (3.2272222,1.1722436)--%
  (3.2534722,1.1820662)--%
  (3.2800000,1.1918422)--%
  (3.3068056,1.2015724)--%
  (3.3338889,1.2112574)--%
  (3.3612500,1.2208978)--%
  (3.3888889,1.2304944)--%
  (3.4168056,1.2400478)--%
  (3.4450000,1.2495587)--%
  (3.4734722,1.2590277)--%
  (3.5022222,1.2684554)--%
  (3.5312500,1.2778426)--%
  (3.5605556,1.2871898)--%
  (3.5901389,1.2964978)--%
  (3.6200000,1.3057671)--%
  (3.6501389,1.3149984)--%
  (3.6805556,1.3241923)--%
  (3.7112500,1.3333496)--%
  (3.7422222,1.3424707)--%
  (3.7734722,1.3515563)--%
  (3.8050000,1.3606071)--%
  (3.8368056,1.3696236)--%
  (3.8688889,1.3786065)--%
  (3.9012500,1.3875563)--%
  (3.9338889,1.3964737)--%
  (3.9668056,1.4053593)--%
  (4.0000000,1.4142136)}

\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\e}{\mathrm e}
\newcommand{\eps}{\varepsilon}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\E}{\mathbb E}
\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\LL}{\mathcal L}

\newcommand{\PP}{\mathcal P}

\newcommand{\Dop}{\mathcal D}

\newcommand{\wh}{\widehat}
\newcommand{\sfn}{\mathcal S}
\newcommand{\Area}{\mathcal A}
\newcommand{\D}{\partial_\ell}
\newcommand{\Lap}{\mathcal L}

\ifdefined\PlaneBoundOnly
\title[Plane cyclicity and simultaneous limits]{The sharp plane bound and simultaneous limits near quadratic Hamiltonian fields with a center}
\fi
\ifdefined\PlaneBoundOnly
\author{Haibo Lu}
\hypersetup{pdfauthor={Haibo Lu}}
\newcommand{\manuscriptdate}{14 December 2026}
\makeatletter
\apptocmd{\@setauthors}{%
  {\centering\small
    Shanghai Institute of Technology, Shanghai, China\par
    \href{mailto:luhaibo1985@gmail.com}{\texttt{luhaibo1985@gmail.com}}\par
    \smallskip
    \manuscriptdate\par}%
}{\relax}{\PackageError{manuscript}{Cannot add title-page author information}{}}
\makeatother
\fi
\date{}
\begin{document}
\begin{abstract}
Fix a real planar Hamiltonian field of degree two with a center.
For each sufficiently close real field of degree at most two,
we prove a sharp bound on the total multiplicity of its limit
cycles in the plane. The bound is three if a Hamiltonian level
contains a triangle and two otherwise. Given that many distinct
regular ovals, we attain the bound along one straight line in
coefficient space with hyperbolic cycles tending to those ovals.
We classify simultaneous limits, including separatrix loops,
a multiple equilibrium and escape to
\ifdefined\PlaneBoundOnly
infinity. At a nontriangular base any two individually possible
limits can occur together. At a triangle we may prescribe any
three among the center, regular ovals and the full outer boundary.
Repetitions are allowed. One smooth curve of fields realizes each
list by distinct hyperbolic cycles. Stabilities alternate in one
nest and are opposite in two nests. Either assignment occurs.
\fi
\end{abstract}
\maketitle

\section{Plane cyclicity and limiting positions}

Let $H$ be a real polynomial of degree three in two variables
and suppose $X_H=(H_y,-H_x)$ has a center. How many limit cycles
can coexist in the whole plane for a single nearby quadratic
field? Can we attain this number with hyperbolic cycles, and
which limits can we prescribe for them simultaneously?

We work in the space $\mathcal Q=\R^{12}$ of real vector fields
of degree at most two. A limit cycle is an isolated periodic
orbit. Its multiplicity is the order of vanishing of the first
return displacement on a transversal. Let $N(X)$ be the sum
of these multiplicities over all limit cycles of $X$ in the
affine plane. The plane cyclicity of $X_H$ is
\[
 Z(X_H)=\inf_{\mathcal U\ni X_H}\ \sup_{X\in\mathcal U}N(X),
\]
where $\mathcal U$ ranges over open coefficient neighborhoods
of $X_H$. The neighborhood may depend on the base, and all
coefficients may vary. The count includes cycles that leave every
fixed disk as the coefficients approach those of $X_H$.

The hypothesis on the degree means that the homogeneous cubic
part $H_3$ is nonzero. The linear center requires a different
analysis. Indeed dilation takes $Jw+\epsilon Q(w)$ to $Jw+Q(w)$
for every $\epsilon>0$, where $J(x,y)=(-y,x)$ and $Q$ is an
arbitrary homogeneous quadratic field. At a linear base even
non-Hamiltonian fields can thus occur in the limit after rescaling.

We call the base \emph{triangular} if some real level of $H$
contains a \emph{triangle}, that is, three real nonconcurrent
lines forming the sides of a bounded triangle. An affine
change then takes the level to $xy(1-x-y)=0$.

\begin{theorem}\label{thm:global}
For every such $H$,
\[
 Z(X_H)=
 \begin{cases}
 3&\text{if a real level contains a triangle},\\
 2&\text{otherwise}.
 \end{cases}
\]
Both bounds are attained by distinct hyperbolic cycles on
straight lines $X_H+tY$, for all sufficiently small $t>0$.
Their limits may be any distinct regular ovals of the base,
including ovals in different annuli when available. Near a triangular
base three distinct cycles are nested with alternating stability.
Near any other base two distinct cycles have opposite stability.
\end{theorem}

\subsection{Simultaneous limits}\label{sec:simultaneous}
In Theorem~\ref{thm:global} we first choose the pair or triple
of distinct regular ovals and then a direction $Y$ common to
all of them. We now allow the limits to coincide or to lie
outside the open period annuli.
For example, two distinct hyperbolic cycles may approach the
same oval. The oval then occurs twice in the list of limits,
although each cycle contributes just one to $N(X)$. A \emph{nest}
consists of the cycles surrounding the same equilibrium.

For a center $C$ with maximal open period annulus $\mathcal A$,
we call $C$, any specified oval in $\mathcal A$, or the full
outer boundary $\partial(\mathcal A\cup\{C\})$ a \emph{finite level}.
We use Hausdorff distance for compact sets and identify a point
with its singleton. In particular, when the boundary contains
a multiple equilibrium, as in Section~\ref{sec:multipleline},
convergence to the whole boundary and convergence to that point
give different limiting positions.

A sequence of cycles $\Gamma_j$
\emph{escapes} if $\max_{\Gamma_j}\|(x,y)\|\to\infty$.
It escapes \emph{uniformly} if the minimum tends to infinity
as well.

When $H_3$ has a double linear factor, an escaping cycle may
still meet a bounded set. To describe its position we use two
scales. Fix base coordinates and their analytic continuation
to nearby fields as in Section~\ref{sec:normalform}, so that
\[
 \dot x=k(xy+d),\qquad
 \dot y=\rho+bx+cx^2+(\alpha+\beta x)y-y^2 .
\]
At the base $k=2$, $\alpha=\beta=0$ and
$(\rho,b,c,d)=(\rho_0,b_0,0,d_0)$ with $b_0,\rho_0>0$.
An escaping cycle eventually lies in $x>0$ with $c<0$.
For all escaping cycles of one field we use the same scale
$\sigma=-c$, $q=\sigma x$, $Y=\sqrt{\sigma}\,y$. The possible
limits in these coordinates are the center $(b_0,0)$, any oval
\[
 qY^2-b_0q^2/2+q^3/3=h,\qquad q>0,\qquad -b_0^3/6<h<0,
\]
or the outer curve $Y^2=b_0q/2-q^2/3$, $0\le q\le3b_0/2$.

Cycles with the same scaled outer limit can have different
finite accumulation sets. For each occurrence of the outer
curve we therefore also prescribe
$u=\lim\min_\Gamma x\in[u_*,+\infty]$, taking the minimum
before rescaling in the fixed choice of normalized coordinates.
We take the scaled limit and $u$ along the same subsequence.
The finite accumulation set consists of all finite limits of
points on these cycles along further subsequences, in the
normalized coordinates $(x,y)$ before rescaling.
Here $u_*=0$ if $d_0=0$. Otherwise $u_*$ is the unique
positive solution of $\rho_0+b_0u_*-d_0^2/u_*^2=0$.
Escape is uniform except for the outer curve with finite $u$.
In that case $u$ determines the finite accumulation set
described in Proposition~\ref{prop:double}.

For arbitrary perturbations we classify limits along
subsequences. Conversely, we construct one smooth curve
of fields for each prescribed pair or triple of limits.

\begin{theorem}\label{thm:positions}
Every sequence of limit cycles as the fields tend to $X_H$ has
a subsequence of one of the following types.
\begin{enumerate}
\item Convergence to a finite level.
\item Convergence to a multiple affine critical point distinct
from the center, when present.
\item Escape, possible precisely when $H_3$ has a repeated
linear factor. For a triple factor all escape is uniform.
For a double factor the list of possible scaled levels and
finite accumulation sets is given in
Proposition~\ref{prop:double}.
\end{enumerate}
At a nontriangular base any two available positions can be
prescribed simultaneously, including the finer choices in
Proposition~\ref{prop:double}. At a triangular base any three
finite levels can be prescribed simultaneously. Repetitions
are allowed. The cycles are distinct and hyperbolic for every
sufficiently small positive parameter on one $C^\infty$ curve
of fields through the base. Either choice of alternating
stability in a nest or opposite stability in two nests is possible.
\end{theorem}

\ifdefined\PlaneBoundOnly
For example, Theorem~\ref{thm:positions} allows two cycles
to approach the same finite two-saddle loop along one smooth
arc. We first choose a polynomial family $H_t$ with two distinct
ovals tending to the loop (Section~\ref{sec:prepare}). The
increment from $X_{H_t}$ to the field carrying both cycles in
the proof of Theorem~\ref{thm:positions} is flat at $t=0$.
\fi

Take $H=xyz$ in barycentric coordinates on the open triangle
$T$. In Figure~\ref{fig:levels}, $C$ is the center and $O$ is
the oval $H=1/54$ in $T$. For $0<t\le1$ the right panel shows
three regular levels of the fixed Hamiltonian with energies
\[
 27h_1(t)=t/6,\qquad 27h_2(t)=1/2-t/6,\qquad
 27h_3(t)=1/2+t/3 .
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper plot]
  \begin{scope}[shift={(0,13)},x=26mm,y=26mm]
    \coordinate (X) at (.8660254,-.5);
    \coordinate (Y) at (0,1);
    \coordinate (Z) at (-.8660254,-.5);
    \draw[rust curve] (Z) -- (Y) -- (X) -- cycle;
    \draw[blue curve] \TriangleOval;
    \foreach \p in {X,Y,Z}
      \node[fill=PlotRust,inner sep=0pt,minimum size=1.55mm] at (\p) {};
    \node[solid mark=black] at (0,0) {};
    \node[right] at (.025,0) {$C$};
    \node[PlotBlue] at (0,.648) {$O$};
    \node[PlotRust,left] at (-.48,.25) {$\partial T$};
    \node[below] at (X) {$x=1$};
    \node[above] at (Y) {$y=1$};
    \node[below] at (Z) {$z=1$};
  \end{scope}
  \begin{scope}[shift={(49,0)}]
    \draw[axis] (-1,0) -- (59,0) node[right] {$t$};
    \draw[axis] (0,-1) -- (0,40) node[above] {$27h$};
    \draw[guide] (0,36) -- (51,36);
    \draw[guide] (0,18) -- (51,18);
    \draw[guide] (30.6,0) -- (30.6,36);
    \draw[tick] (0,36) -- (-1,36);
    \node at (-13,36) {$C$};
    \node[PlotBlue] at (-13,18) {$O$};
    \node[PlotRust] at (-13,0) {$\partial T$};
    \node[left] at (-1,36) {$1$};
    \node[left,PlotBlue] at (-1,18) {$1/2$};
    \node[left,PlotRust] at (-1,0) {$0$};
    \draw[tick] (30.6,0) -- (30.6,-.9) node[below] {$t_0$};
    \draw[tick] (51,0) -- (51,-.9) node[below] {$1$};
    \draw[blue curve] (51,30) -- (0,18) -- (51,12);
    \draw[rust curve] (0,0) -- (51,6);
    \node[open mark=PlotRust] at (0,0) {};
    \node[open mark=PlotBlue] at (0,18) {};
    \node[solid mark=PlotRust] at (30.6,3.6) {};
    \node[solid mark=PlotBlue] at (30.6,14.4) {};
    \node[solid mark=PlotBlue] at (30.6,25.2) {};
    \node[right,PlotBlue] at (51,30) {$5/6$};
    \node[right,PlotBlue] at (51,12) {$1/3$};
    \node[right,PlotRust] at (51,6) {$1/6$};
  \end{scope}
\end{tikzpicture}
\caption{Three Hamiltonian ovals approaching two distinct limits.}
\label{fig:levels}
\end{figure}

The vertical line at $t_0$ selects all three ovals at once.
As $t\downarrow0$, the oval $H=h_1(t)$ tends to the whole boundary
$\partial T$ and the other two tend to $O$.

The construction in Section~\ref{sec:smootharc} gives one smooth
arc $t\mapsto X_t$ realizing $(\partial T,O,O)$. For every
sufficiently small $t>0$, $X_t$ has three distinct hyperbolic cycles,
each within Hausdorff distance $t$ of the corresponding oval.

\subsection{Comparison with known bounds}
Two earlier results give a plane bound of two for distinct
limit cycles throughout a neighborhood in the full space of
quadratic fields.
Gavrilov \cite[Theorem 1 and \S6]{Gav01} assumes four distinct
affine critical values over $\mathbb C$. Gavrilov and Iliev
\cite[Theorem 2]{GI00} treat the reversible Hamiltonians
$H=(x^2+y^2)/2-x^3/3+a x y^2$, $-1/2<a<0$.
Neither theorem statement specifies weights by return order.
Gavrilov counts both intersections with the centroid curve
(including its endpoints) and interior zeros with multiplicity
\cite[Theorem 5.3 and \S6]{Gav01}.
We estimate return orders directly in the proof of
Theorem~\ref{thm:global}.

Work on period annuli includes elliptic segments
(Chow, Li and Yi \cite{CLY}), hyperbolic segments
(Zhao and Zhu \cite{ZZ}) and a non-Morse critical point
(Zhao, Liang and Lu \cite{ZLL}). Li and Llibre \cite{LL}
gave a unified treatment of reversible Hamiltonian period annuli.

For a monodromic loop joining two nondegenerate saddles of $X_H$
by two heteroclinic connections, Gavrilov and Iliev
\cite[Theorems 1 and 3]{GI15} give an upper bound of three
distinct cycles under arbitrary quadratic perturbations, first
near the loop and then for the closed period annulus it bounds.
Their plane bound of three \cite[Theorem 5]{GI15} assumes four
distinct affine critical points over $\mathbb C$ and only three
critical values. They conjecture that the optimal bound in
each theorem is two \cite[\S5]{GI15}.

In the three-value case with a center, Theorem~\ref{thm:global}
gives a plane bound of two with multiplicity. A two-saddle
loop can also occur with just three finite
critical points, as for a line and a parabola. A second nest
can then appear far from the loop. In
Sections~\ref{sec:flat}--\ref{sec:apply} we compare weighted
travel times on two branches from a common minimum. We use this
comparison for finite two-saddle loops, a degenerate homoclinic
boundary and distant wells after rescaling. When nests are
possible on both sides of a separating line, the sign condition
for two cycles on one side excludes a cycle on the other
by \eqref{eq:joint}, as illustrated in Figure~\ref{fig:roots}.

In \cite[p.~110]{Iliev98} Iliev recalls his result
\cite{Iliev} that the open period annulus of the Hamiltonian
triangle has cyclicity three. After division by the disk area,
the four terms of his third-order Melnikov integral
\cite[pp.~114--115, Theorem 3(viii)]{Iliev98} give the same
function space as our interior expansion
(Section~\ref{T:sec:inside}). Xiong, Han and Xiao
\cite[abstract]{XHX} obtain at least three limit cycles from
the triangle itself. A first variation on regular ovals can
miss cycles at broken connections \cite[Appendix A]{GI15}.
We use the uniform division in \eqref{T:eq:divide} near the
families of centers to count interior and boundary limits
together in Section~\ref{T:sec:joint}. Proposition~\ref{prop:lines}
realizes any three distinct regular levels on one straight line.

Gavrilov and Iliev \cite[\S\S1--4]{GI02} study a focus $\zeta$
receding to infinity, starting with analytic one-parameter
perturbations. Their conditions are \textup{(H1)}
$\epsilon|\zeta|\to r_0>0$ and \textup{(H2)} $-\Delta\to\infty$
as $\epsilon\downarrow0$, where $\sqrt{-\Delta}$ is the magnitude
of the imaginary part of either eigenvalue at $\zeta$.
For the Bogdanov--Takens Hamiltonian (a triple factor of $H_3$),
they give a joint bound of two distinct cycles around the finite
and distant foci under \textup{(H1)} and \textup{(H2)}
\cite[Theorem 4.1 and Remark 4.1]{GI02}. They also construct a
perturbation with both cycles coming from infinity, using the
fractional powers allowed in \cite[Remark 3.2]{GI02}.

Uniform escape, discussed at the start of \cite[\S4]{GI02},
is an explicit restriction in \cite[Theorem 4.4]{GI02}.
For the Lotka--Volterra center \textup{(I)} and the Hamiltonian
center with two saddles \textup{(II)} ($C_0\ne-1$), at most
two uniformly escaping cycles surround a distant focus
satisfying \textup{(H1)}. In
\cite[Definition 3.1]{GI02} the ratio of maximum to minimum
distance from the origin must stay bounded. Here uniform
escape requires only that the minimum tend to infinity.
Sections~\ref{sec:apply} and \ref{sec:bt} count cycles with
multiplicity along arbitrary coefficient sequences, including
cycles returning to a bounded set at a double direction
(see Figure~\ref{fig:escape}).
Cases~3 and~4 of Section~\ref{sec:prepare} illustrate the
distance and frequency restrictions, respectively.

For quadratic fields Zegeling \cite[Theorem 1.2]{Zeg}
shows that if two nests are occupied, at least one contains
only one distinct limit cycle.
For the plane bound we must also control the number in a
single nest and decide when a second nest is excluded.

\subsection{From the geometry of the levels to the plane count}
To bound $N(X)$ we follow a finite list of cycles along a
sequence of fields tending to $X_H$, repeating a cycle at most
up to its multiplicity. On a common subsequence we compare
the restrictions that their limits impose on the coefficients
of the same field.

\noindent\textbf{A simple real factor of $H_3$.}
In coordinates depending on the nearby field, the line $x=0$
is invariant or crossed in only one direction. With three
distinct real factors there is only one possible nest. If the three
saddle values are distinct, the limiting normalized divergence
is affine. Its mean over a disk equals its value at the centroid.
We count intersections of the centroid curve with the zero line
and, at a boundary intersection, test whether the line also
passes through the saddle. If exactly two saddles share a value,
the centroids are collinear and we use two moments in transformed
coordinates. Equal values at all three saddles give the triangle
treated below.

If the other two factors are conjugate or coincide, there may
be two nests at different scales. In the Li\'enard equations
on the two sides of the line, the sign changes of the velocity
coefficient are those of a single quadratic polynomial divided
by $x$. Two cycles on one side require two roots on that side.
A cycle on each side requires roots of opposite signs. To prove
the first restriction we compare disk averages and, at a
degenerating boundary, weighted travel times along both
branches of the perturbed orbit.

\noindent\textbf{A triple factor of $H_3$.}
To compare the finite and distant nests we use a reciprocal
coordinate and the slope $y/x$. In Section~\ref{sec:bt} we obtain
$s'=\exp(y)-\mathcal F(s)$, $y'=-\mathcal G(s)$ in the rescaled
slope $s$ and a logarithmic coordinate $y$. The quotient
$\mathcal F'/\mathcal G$ is rational. When both nests are
occupied, the coefficient restrictions from the distant cycle
exclude a second finite cycle. In turn the finite cycle implies
that the derivative of the quotient has the same strict sign
on the two parts of the distant cycle's projection separated
by $s=1$. This gives uniqueness in the distant nest.

\noindent\textbf{A triangular level.}
All cycles belong to one nest. We choose two adjacent sides
so that the separatrix shifts away from
their common vertex are nonnegative. With these shifts and two
saddle ratios fixed, we solve the closing equation for the shift
on the third side as a function of position on a transversal.
For one field we count isolated intersections of these local
graphs with the same horizontal line.

Near the center each cycle gives two positions in signed radius,
and radius zero represents no cycle. Near the boundary every
nonconstant graph has at most two stationary points counted
with multiplicity. We use three reflection symmetries to control
cancellation among the leading powers of the three saddle passages.
In the interior the same symmetries give a uniform expansion in
four functions obtained from the area of a Hamiltonian disk.
Their growth toward the boundary restricts the number and
order of stationary points when some cycles have interior
limits (see Figure~\ref{fig:turns}).

\medskip\noindent\textbf{Organization.}
Section~\ref{sec:reduction} separates the cases by the factors
of $H_3$. Sections~\ref{sec:flux} and \ref{sec:moments} give
the count on an ordinary disk. Sections~\ref{sec:cusp} and
\ref{sec:flat} treat a shrinking well and a degenerating
boundary. We combine these estimates in Section~\ref{sec:apply},
including the case of escape at a double factor. Section~\ref{sec:bt} treats a triple factor.
For a triangle we derive the interior and boundary equations
in Sections~\ref{T:sec:normal}--\ref{T:sec:large} and combine
their zero counts in Section~\ref{T:sec:joint}, where we also
give an explicit polynomial family.
Section~\ref{sec:realize} proves attainment on straight lines
for distinct regular ovals, then uses moving ovals to realize
the lists in Theorem~\ref{thm:positions} on smooth curves.

\medskip\noindent\textbf{Conventions and notation.}
We allow affine changes and constant nonzero rescalings of time.
Time reversal exchanges attracting and repelling cycles. We often
argue along arbitrary sequences of fields converging to the base,
taking subsequences without changing notation. All counts include
multiplicities unless distinct cycles are specified. We write
$f\lesssim g$ for $|f|\le Cg$ uniformly in the indicated range
and $f\asymp g$ for two opposite bounds on nonnegative quantities.
Parameters in the different normal forms are local to their
respective analyses.

\section{The factors of the leading cubic and the possible nests}\label{sec:reduction}

We first relate nests to equilibria and distinguish the
possible saddle levels when $H_3$ has three simple real factors.
For any simple real factor we then put the equations on both
sides of a separating line in a common form.

\subsection{Geometry of a quadratic orbit}\label{sec:orbitgeometry}
Every periodic orbit of a quadratic field is strictly convex and
surrounds exactly one equilibrium. In fact a transverse line has
an even number of intersections with the orbit, and the normal
velocities alternate in sign. A polynomial of degree at most two
cannot have the three intervening zeros required by four crossings.
This gives convexity by perturbing a line witnessing nonconvexity,
and a straight boundary segment would be invariant. The index
of the orbit gives an interior equilibrium. A line through two
such equilibria would have a normal velocity with two interior
zeros and opposite signs at its two crossings, which is impossible.
The same argument rules out a real eigendirection of the derivative
at the interior equilibrium, since that would give a double zero.
In particular a Hamiltonian center is nondegenerate. At such a
center we may take the quadratic part of $H$ to be positive
definite.

We will also need the order of stability in a nest. On each ray
from the interior equilibrium of a periodic orbit the angular
velocity is affine in the radius. It has the same strict sign
at the equilibrium and on the orbit. Indeed the orbit is convex,
its tangent avoids the equilibrium, and the sense of rotation
agrees with that near the equilibrium. To see the last point,
on a whole line through the equilibrium the angular velocity
is affine in signed distance and has the same sign at the two
boundary points. It has that sign in between. Thus a radial
return is defined on the punctured disk, with no interval
of fixed points if the outer cycle is isolated, by analyticity.
If two consecutive fixed points are both simple, their
stabilities are opposite. If the trace at the equilibrium is
nonzero and the innermost cycle is simple, that cycle attracts
precisely when the trace is positive.

\subsection{Three simple real directions}
If $H_3$ is square-free, the leading derivatives have no common
projective zero, so the affine critical points have total complex
multiplicity four. When $H_3$ has three real factors, the index
on a large circle is $-2$. Indeed, up to linear changes $H_3$
is $\operatorname{Re}(x+iy)^3$, whose gradient has degree $-2$
on the circle. Any other finite critical point has Hessian of
rank at least one, since a point of rank zero would make the
translated Hamiltonian homogeneous up to a constant. At rank one,
splitting off the nonsingular quadratic variable gives a local
index in $\{-1,0,1\}$. Thus beside the center there must be three
distinct real simple saddles. No other critical point can have
the value of the center. The restriction to the joining line
would have two double zeros after subtraction of that value and
so would vanish identically. If the three saddles have the same
value, each joining line lies on its level by the same argument.
The three points cannot be collinear, since both derivatives
would vanish identically on the line. The level is a triangle.
When exactly two saddles share a value we use their joining
line in the next normalization. This allows us to treat
three and four distinct values by the same moment calculation
in Section~\ref{sec:realthree}. The triangle will be treated
in Proposition~\ref{T:thm:tri}.

\subsection{A separating line from a simple real factor}\label{sec:normalform}
Choose a simple real linear factor as the vertical direction.
The Hamiltonian becomes, up to an additive constant,
\begin{equation}\label{eq:H}
 H=x y^2+2d_0 y-\rho_0 x-b_0 x^2/2-c_0 x^3/3 .
\end{equation}
Indeed, the coefficient of $y^2$ has nonzero slope, a translation
of $x$ removes its constant term, and a shear and translation of
$y$ remove the terms $x^2y,xy$. A constant factor normalizes
$xy^2$. When exactly two saddles share a value we take their
joining line to be vertical. Constancy of $H$ on this line
then gives $x=0$ and $d_0=0$ in \eqref{eq:H}.
Three distinct real factors give $c_0>0$.
One real factor and a conjugate pair give $c_0<0$.
One double and one simple factor give $c_0=0$. In this last
case a center requires $b_0\ne0$, as we will see from
\eqref{eq:V}.
A triple factor reduces after normalizing
the quadratic part at the center to the system of
Section~\ref{sec:bt}.

Every nearby field becomes
\begin{equation}\label{eq:normal}
 \dot x=k(xy+d),\qquad
 \dot y=\rho+bx+cx^2+(\alpha+\beta x)y-y^2
\end{equation}
by analytic changes tending to the identity. At the base
$k=2$, $\alpha=\beta=0$ and the other coefficients have subscript
zero. The derivative of the first component's
$y^2$ coefficient under $x\mapsto x+\lambda y$ at zero shear
is $-3$. After eliminating this coefficient, translate $x$ to
remove the linear $y$ term in the first component, then shear and
translate $y$ to remove its $x^2$ and $x$ terms. Finally normalize
the $y^2$ coefficient in the second component.

The line $x=0$ is invariant or crossed in just one direction.
On $sx>0$, $s=\pm1$, put $q=s\sigma x$, $Y=\sqrt{\sigma}\,y$,
and use time $t/\sqrt{\sigma}$, with a positive scale $\sigma$.
Set
\begin{equation}\label{eq:scaled}
\begin{gathered}
 R=\sigma(\rho-\beta d),\quad b_*=sb,\quad c_*=c/\sigma,
 \quad D=s\sigma^{3/2}d,\\
 A=\sqrt{\sigma}\,\alpha,\qquad B=s\beta/\sqrt{\sigma},\qquad
 C=(2-k)D .
\end{gathered}
\end{equation}
With $z=q^{1/k}$ and $v=z(Y+D/q)$, direct substitution gives
\begin{equation}\label{eq:lienard}
\begin{aligned}
 z'&=v,\qquad v'=F(z)+G(z)v,\qquad q=z^k,\\
 F(z)&=zU(q),\quad U(q)=R+b_*q+c_*q^2-AD/q-D^2/q^2,\\
 G(z)&=A+Bq+C/q .
\end{aligned}
\end{equation}
We use $\sigma=1$ unless a scale is specified, as for a shrinking
well in \eqref{eq:smalllimit} or a distant one in
Section~\ref{sec:doublewell}. A cycle has two
turns $m<n$ in $z$, by convexity in $x,y$, with $F(m)>0>F(n)$.
Each zero of $F$ between these turns gives an interior equilibrium,
since the two branches have opposite velocities. There is just
one such zero and its derivative is negative by positivity of
the determinant $-F'$ at the equilibrium. We call the interval between
the adjacent zeros of $F$ on either side of that equilibrium
a well, allowing $0$ or infinity as endpoints. Write the positive
speeds on the two branches as $v_+$ and $v_-$, so $v=v_+$ or
$v=-v_-$. They satisfy
\begin{equation}\label{eq:energy}
 \frac{\dd}{\dd z}\frac{v_\pm^2}{2}=F\pm Gv_\pm,\qquad
 \int_m^n G(v_++v_-)\,\dd z=0 .
\end{equation}
Unless $G\equiv0$, the damping changes sign. If $G\equiv0$ the
energy integral excludes limit cycles. Thus two occupied sides
require
\begin{equation}\label{eq:BC}
 BC=\sigma\beta(2-k)d<0
\end{equation}
because $\beta x^2+\alpha x+(2-k)d$ then has roots of opposite
signs.

At the Hamiltonian base the energy is $v^2+V(q)$ with
\begin{equation}\label{eq:V}
 V(q)=a q^3+b_1 q^2+c_1 q-\frac{d_1}{q},
 \qquad
 (a,b_1,c_1,d_1)=(-c_*/3,-b_*/2,-R,D^2)
\end{equation}
using the limiting coefficients. In particular $F=-zV'(z^2)$.
On the original side $H=s(v^2+V)$ when $\sigma=1$.
For $c_0<0$, $V'''=6a+6d_1/q^4>0$.
Thus on each side there is at most one minimum and a double
stationary point, if present, is a coalescence of a maximum and a
minimum. For $c_0=0$ and $b_*<0$ the same argument applies
when $d_1>0$, since $V'''=6d_1/q^4>0$. When $d_1=0$,
$V''=-b_*>0$, so there is at most one stationary point and
it is a simple minimum. For $c_0=0$ and $b_*>0$ we have
$V''<0$ and hence no minimum.
If $c_0=b_0=0$, then $V''(q)=-2d_1/q^3\le0$ on both
sides, so neither side can contain a center.
The line $x=0$ can contain equilibria only if $d_0=0$.
There the two equilibria for $\rho_0>0$ are saddles, and
$\rho_0=0$ gives one degenerate equilibrium. In the latter
case a center requires $c_0<0$ and $b_0\ne0$.

\section{Counting cycles on a period disk with a simple saddle}\label{sec:flux}

Consider first a period disk bounded by a homoclinic loop at
a hyperbolic saddle. To count cycles tending to the center,
regular ovals and the loop together, we normalize the divergence
of a weighted field on the whole disk. The argument applies
unchanged after rescaling, even if the coefficients of the first
variation are much smaller than the perturbation.

\subsection{The normalized flux}
Let $X_j$ converge smoothly on a neighborhood of a closed period
disk to a Hamiltonian field with a nondegenerate center and a
homoclinic boundary at a hyperbolic saddle $S$. Suppose there
are smooth positive weights $\mu_j\to1$ and constants $K_j>0$
such that
\begin{equation}\label{eq:flux}
 \mu_j^{-1}\Div(\mu_j X_j)=K_j p_j,\qquad
 K_j\to0,\qquad p_j\to p
\end{equation}
smoothly. Let $D_h$ denote the disk of energy $h$, increasing from
the center value $h_c$ to the boundary value $h_b$. Define
\begin{equation}\label{eq:average}
 M(h)=\frac{\int_{D_h}p\,\dd x\,\dd y}{\operatorname{area}(D_h)} .
\end{equation}
At the center the quotient is taken by continuity.
At the outer boundary we will need both the disk average
$M(h_b)$ and the saddle value $p(S)$.

\begin{lemma}\label{lem:flux}
Assume that $M$ is nonzero as a function and satisfies the following
conditions.
\begin{enumerate}
\item On $[h_c,h_b)$ it has at most two zeros counted with
multiplicity. If $M(h_b)=0$, it has at most one zero on
$[h_c,h_b)$, counted with multiplicity.
\item If $M(h_b)=p(S)=0$, it has no zero below $h_b$, and
$\int_{\text{loop}}p\,\dd t\ne0$ in the limiting flow.
\end{enumerate}
Then at most two limit cycles can tend to levels of this disk,
including its center and boundary. If there is at most one zero
on the whole interval, simple below $h_b$ and with $p(S)\ne0$
at a boundary zero, the bound is one.
\end{lemma}

\begin{proof}
\textbf{Regular levels and the center.}
On a regular transversal measure distance by the flux of $\mu_j X_j$.
Let $D_j$ be the region bounded by the orbit arc to the first
return and the short transverse segment. By \eqref{eq:flux} the
displacement in this coordinate is
\[
 \Delta_j=\pm K_j\int_{D_j}\mu_jp_j\,\dd x\,\dd y ,
\]
with sign determined by orientation. The integrals converge with derivatives
in the initial position by smooth dependence of the passage.
For example they can be written as line integrals using a smooth
primitive of the area form $\mu_jp_j\,\dd x\wedge\dd y$.
The flux difference is the displacement in a regular
coordinate and has the same order of vanishing. Hence the order
of the limiting zero of \eqref{eq:average} is at least the total
multiplicity in each cluster, by Rolle's theorem.

At the center we use signed radius $\rho$ through the moving
equilibrium. The flux integral has a factor
$\rho^2$ with a smooth quotient, by polar coordinates over one
turn. The limiting area divided by $\rho^2$ is nonzero at zero,
and $h-h_c$ has order two there. Every small cycle gives two
positions, one on each ray. Rolle's theorem gives the same count
at the center.

\textbf{The saddle.}
A cycle tending to the boundary requires $M(h_b)=0$ by integrating
\eqref{eq:flux} on its disk. Take a section before the saddle
and use the positive flux distance $t$ from the incoming separatrix.
The return by the inner passage and the regular part is defined
for all sufficiently small $t>0$, allowing a signed output on
that section. Denote this return by $P_j$. By the variational
formula in flux coordinates,
\[
 \log P_j'(t)=K_j\int p_j\,\dd t_{\rm flow}
\]
along the return arc. Put $\ell=-\log t$.
The integral has the form
\begin{equation}\label{eq:logreturn}
 \frac{p_j(S_j)}{\lambda_j}\ell+J_j+O(\e^{-\nu\ell}),
 \qquad
 \partial_\ell O(\e^{-\nu\ell})=O(\e^{-\nu\ell}),
\end{equation}
where $\lambda_j$ is the expanding eigenvalue of the saddle $S_j$,
bounded away from zero. If $p(S)=0$, then
$J_j\to\int_{\text{loop}}p\,\dd t_{\rm flow}$.

For the expansion, straighten the two separatrices and write the
local vector field as $(U a(U,V),-V b(U,V))$ with $a,b$ uniformly
positive and smooth. In the integral subtract first the constant
multiple $p_j(S_j)/\lambda_j$ of $\dd\log U$.
The remaining integrand in flow time vanishes at the saddle.
Its restrictions to the axes are exact derivatives along the
respective one-dimensional flows of smooth functions of $U$ and
$V$. Subtract their full time derivatives. The remainder is
$UV$ times a uniformly bounded smooth function. In logarithmic
$U$ time the integral of this product and its input derivative
in $\ell$ are $O(\e^{-\nu\ell})$. Indeed $U=U_{\rm in}\e^\tau$,
$V\lesssim\e^{-c\tau}$ for some $c>0$, and the derivative of
$\log V$ at fixed $\tau$ with respect to $\log U_{\rm in}$
is bounded by the variational equation
$Z'=O(U)+O(V)Z$, $Z(0)=0$. The end terms from the primitives,
the smooth section changes and the regular arc have limits
with the same error. This proves \eqref{eq:logreturn}.

Two fixed points tending to the boundary, or a multiple fixed
point, require a zero of \eqref{eq:logreturn} between them or
at the point itself, hence $p(S)=0$.
Under the second hypothesis $J_j$ has a nonzero limit.
At any such zero the derivative of \eqref{eq:logreturn} in
$\ell$ is $(-J_j+o(1))/\ell$. All zeros in the intervening
range therefore have the same nonzero crossing direction, and
there cannot be two of them. The zeros are simple. Since
$P_j'-1$ has these same zeros with the same orders, this
excludes boundary cycles of total multiplicity three.
With one boundary occurrence, (1) allows at most one cycle
tending to a lower level. With two boundary occurrences, (2)
excludes every such cycle. This gives the joint count.
\end{proof}

\subsection{From turning point densities to disk averages}
To verify the hypotheses of Lemma~\ref{lem:flux} we express
the disk averages in terms of the two turns at each energy.
Let the limiting energy be
$v^2/2+V_0(z)$ with minimum zero and adjacent maximum $h_b>0$
on the left. The right turn at that energy is regular. One can equally
use a maximum on the right and regular turn on the left by
reflecting the potential variable. For an observable $p=p(z)$
define
\begin{equation}\label{eq:density}
 D_p(w)=\sum_{V_0(z)=w}\frac{p(z)}{|V_0'(z)|},
 \qquad J_p(h)=\int_0^h\sqrt{h-w}\,D_p(w)\,\dd w ,
\end{equation}
where we sum the two turning points of the well.
Then $M=J_p/J_1$. Multiplying the energy by a positive constant
does not affect the argument.

\begin{lemma}\label{lem:density}
Suppose $p$ ranges over the nonzero combinations of $1,p_1,p_2$.
For the boundary assertions we assume, as in Lemma~\ref{lem:flux},
a hyperbolic saddle and observables smooth up to and across
both terminal turns.
Write $X=D_{p_1}/D_1$, $Y=D_{p_2}/D_1$, $T(w)=\sqrt w\,D_1(w)$.
Assume the following properties.
\begin{enumerate}
\item $X,Y,T$ are analytic at zero and on $[0,h_b)$,
$X'$ is nonzero, and $X'Y''-Y'X''$ is nonzero of constant sign
there.
\item $T$ is positive and increasing and $wT'/T$ is increasing
and convex.
\end{enumerate}
On $[0,h_b)$ the area ratios $\xi=J_{p_1}/J_1$,
$\eta=J_{p_2}/J_1$ satisfy
\[
 \sgn(\xi'\eta''-\eta'\xi'')=\sgn(X'Y''-Y'X'').
\]
If $(D_{p_i}/D_1)'$ has strict constant sign on $[0,h_b)$,
then $(J_{p_i}/J_1)'$ has the same strict sign there.
These interior conclusions require no regularity at $h_b$.
With the boundary assumptions the hypotheses of
Lemma~\ref{lem:flux} hold, and a linear combination of density
ratios with nowhere zero derivative gives the one-cycle bound.
\end{lemma}

\begin{proof}
To compare the two curvatures, set $\mathbf c=(1,X,Y)$ and
let $\E$ denote expectation for the density $\pi(w)=D_1(w)/(Z\sqrt{h-w})$
on $(0,h)$ with normalization $Z$. Put $\psi=wT'/T$.
For $\mathbf J=(J_1,J_{p_1},J_{p_2})$ one has
\[
 \mathbf J=Z\E[(h-w)\mathbf c],\quad
 \mathbf J'=\tfrac Z2\E\mathbf c,\quad
 \mathbf J''=\tfrac Z{2h}\E[\psi\mathbf c+w\mathbf c'] .
\]
The second differentiation uses $w=ht$ in the formula for
$\mathbf J'$. The derivative of $J_{p_1}/J_1$ is a positive
multiple of $\Cov(w,X)$, and likewise for $Y$.

The sign of the determinant of the three rows is that of the
determinant with rows $\E\mathbf c,\E[w\mathbf c],
\E[\psi\mathbf c+w\mathbf c']$. The part with $\psi\mathbf c$
has the weak sign of $X'Y''-Y'X''$ by symmetrizing over three
independent samples. The integrand is a positive factor times the
product of the determinants with rows $(1,w_i,\psi(w_i))$ and
$\mathbf c(w_i)$, respectively. For the remaining part put
$\tau(t)=\int_0^t(\E w-w)\pi(w)\,\dd w$. Since
$\tau(0)=\tau(h)=0$, integration by parts gives
\[
 \E[w\mathbf c]-\E w\,\E\mathbf c
    =\int_0^h\tau(t)\mathbf c'(t)\,\dd t .
\]
Using this second row and interchanging the two variables on
half the square, we obtain
\[
 \int_{0<t<w<h}\!\!\!\!\!\!
 [\tau(t)w\pi(w)-\tau(w)t\pi(t)]
 [X'(t)Y'(w)-Y'(t)X'(w)]\,\dd t\,\dd w .
\]
The first bracket is positive. In fact $\tau(t)/(t\pi(t))$
decreases for $t\ge\E w$ by monotonicity of $t\pi(t)$, and below
$\E w$ it equals $\int_0^1(\E w-tr)\pi(tr)/\pi(t)\,\dd r$.
The ratio in this integral decreases since
$t(\log\pi(t))'=-1/2+\psi(t)+t/(2(h-t))$ increases.
The second bracket has the required strict sign because
$(Y'/X')'$ has that sign. At zero, the first three Taylor rows of
$\mathbf J/h$ are those of $T\mathbf c$ multiplied by the positive
beta factors $\mathrm B(n+1/2,3/2)$, $0\le n\le2$.
For $h>0$ the row determinant is
$J_1^3(\xi'\eta''-\eta'\xi'')$. At zero we use the same
identity for $\mathbf J/h$, since $(J_1/h)(0)>0$.
This proves the interior assertions.

At the boundary the density curve tends to
$(p_1(S),p_2(S))$, since the left turning density diverges.
The area curve has a finite limit. The line-intersection bound
follows from strict convexity or concavity as a graph, also
allowing the limiting endpoint once. The limiting tangent at that
endpoint points along the line joining the area and density
endpoints, since $Z\to\infty$ and $\E\mathbf c$ tends to the
density endpoint. Their first coordinates differ by strict
monotonicity. Thus $M(h_b)=p(S)=0$ excludes all lower zeros.
Moreover $D_p/D_1$ then has a zero at the endpoint and exactly
one sign change inside. Indeed the area integral vanishes and
the density curve permits at most two contacts in all.
Multiplication of the area weight by $1/(h_b-w)$ gives a nonzero
integral, since this multiplier is strictly increasing. The
integral is finite because $p(S)=0$, and is proportional to the
time integral on the loop. This proves the second hypothesis.
For a strictly monotone density combination the endpoint density
is distinct from its average, which proves the last assertion.
\end{proof}

\section{Two families of moment curves}\label{sec:moments}

The observables in the disk averages depend on the scale of
the well. For an ordinary well of \eqref{eq:V} they come from
the three terms of $G$ in \eqref{eq:lienard}. When two equilibria
coalesce, rescaling gives a cubic potential and a different
set of observables. We verify the density hypotheses of
Lemma~\ref{lem:density} for both families, allowing a nonzero
inverse term in \eqref{eq:V}.

\subsection{The density from the area of a cubic Hamiltonian disk}
We first verify the condition on $T$ in Lemma~\ref{lem:density}.
In both families the potential disk has the same area as a
period disk of a cubic Hamiltonian, up to fixed area and energy
factors. In \eqref{eq:lienard} this follows from
$\dd z\,\dd v=\tfrac12\dd q\,\dd Y$ at $k=2$.

\begin{lemma}\label{lem:T}
In \eqref{eq:density}, suppose the area $J_1$ up to a constant
factor is the area of a cubic Hamiltonian disk after a positive
linear energy rescaling at a nondegenerate center. Then $T$ has
the properties in part (2) of Lemma~\ref{lem:density}.
\end{lemma}
\begin{proof}
In affine polar coordinates the Hamiltonian above its central
value is $r^2(1-rP(\theta))$. Its disk area is analytic in the
energy on the regular interval by analytic dependence of the
radial intersection on energy. The oval is convex and transverse
to each ray from the center. At the center the small inverse of
$\sqrt h=r\sqrt{1-rP}$ is analytic in $\sqrt h$ uniformly in
$\theta$. Opposite rays cancel odd powers in the integral of
$r^2$. Thus $J_1$ is analytic on $[0,h_b)$.

We recover $T$ from this area. Differentiating
\eqref{eq:density} and integrating once more gives
\[
 \sqrt w\int_0^1\frac{J_1'(wt)}{\sqrt{1-t}}\,\dd t
 =\int_0^w\frac{J_1'(h)}{\sqrt{w-h}}\,\dd h
 =\frac{\pi}{2}\int_0^w D_1(v)\,\dd v ,
\]
since $\int_v^w[(h-v)(w-h)]^{-1/2}\,\dd h=\pi$.
The integral multiplying $\sqrt w$ is analytic on $[0,h_b)$
since $J_1'$ has a holomorphic extension to a neighborhood
of each compact subinterval. Differentiating and multiplying by $\sqrt w$
shows that $T=\sqrt w\,D_1$ extends analytically to zero
and is analytic throughout that interval.

Write $T(w)=\sum_{n\ge0}a_n w^n$ near zero. The coefficients
of $h^{n+1}$ in \eqref{eq:density} for $J_1$ are proportional to
$a_n\,\mathrm B(n+1/2,3/2)$. On the other hand Lagrange inversion
of $\sqrt h=r\sqrt{1-rP}$ gives the coefficient of $h^{n+1}$
in $r^2$ as $\binom{3n}{n}P^{2n}/(n+1)$.
Thus, apart from a positive geometric factor in $n$,
\begin{equation}\label{eq:angular}
 a_n=\binom{3n}{n}\frac{4^n}{\binom{2n}{n}}
             \int_0^{2\pi} P(\theta)^{2n}\,\dd\theta .
\end{equation}
The integral is log-convex in $n$ by Cauchy--Schwarz. Consecutive
ratios of the prefactor are
$\tfrac{27}4(n+1/3)(n+2/3)/(n+1/2)^2$, increasing in $n$.
All coefficients are positive. Their series converges for
$0\le w<h_b$ because $T$ is analytic on the intervening real
interval and a positive series must be singular at its finite
radius. For the latter fact, convergence of the Taylor series
about an alleged regular endpoint would imply convergence a little
farther by monotone summation of the termwise derivatives there.

Normalize $a_0=1$ and write $wT'/T=\sum_{n\ge1}c_n w^n$.
Induction using $c_1=a_1$ and log-convexity gives
\[
 0\le na_n-c_n
 =\sum_{j=1}^{n-1}c_j a_{n-j}
 \le \frac{a_n}{a_{n-1}}\sum_{j=1}^{n-1}c_j a_{n-1-j}
 =(n-1)a_n .
\]
Thus $a_n\le c_n\le n a_n$. The series for $wT'/T$ converges
for $0\le w<h_b$ and all its nonconstant coefficients are
positive, which proves the claim.
\end{proof}

\subsection{The rational potential with nonnegative cubic coefficient}
We turn to the two density ratios in Lemma~\ref{lem:density}.
Take $a,d_1\ge0$ in \eqref{eq:V} and a well with a simple minimum
at $p_*>0$. We assume that $V$ increases to the right of the
minimum up to a regular outer turn, and that the left turn
approaches a simple maximum at positive $q$, or approaches zero
with $d_1=0$. The latter alternative is used for the interior
only. The density ratios for $p_1=q$, $p_2=1/q$ refer to
$z=\sqrt q$ in \eqref{eq:density}.

\begin{lemma}\label{lem:rational}
Throughout the interior including the center we have
\[
 X'<0<Y',\qquad X'Y''-Y'X''<0 .
\]
The same inequalities hold for the two corresponding area ratios
$\xi=J_q/J_1$ and $\eta=J_{1/q}/J_1$.
\end{lemma}

\begin{proof}
Let $l<u$ be the two turns in $q$ at the same potential
value. In the phase coordinate $z=\sqrt q$ their weights in
\eqref{eq:density} are proportional to $l^{-1/2}/(-V'(l))$
and $u^{-1/2}/V'(u)$. Write $m=(l+u)/2$ and
$r_0=(u-l)/2$, which increases with energy. Put
\[
 S=lu,\quad H_0=d_1/S^2,\quad D_0=3am+b_1-H_0m,\quad
 k_0=\frac{r_0(a+H_0)}{D_0}.
\]
In the paired-turn calculations here and in
Section~\ref{sec:realthree}, $k$ abbreviates $k_0$. From $V(l)=V(u)$,
\begin{align*}
 0&=a(3m^2+r_0^2)+2b_1m+c_1+d_1/S,\\
 V'(u)&=2r_0D_0(1+k),\qquad -V'(l)=2r_0D_0(1-k).
\end{align*}
Thus $D_0>0$, $0\le k<1$ and $\dd m/\dd r_0=-k$.
Set $j=H_0/(a+H_0)$, taking $j=0$ if both vanish.
In these calculations $z$ now abbreviates the relative separation $z_1$,
\[
 z=z_1=\frac{\sqrt u-\sqrt l}{\sqrt u+\sqrt l},\qquad
 p=\left(\frac{\sqrt u+\sqrt l}{2}\right)^2 ,
\]
so $l=p(1-z)^2$, $u=p(1+z)^2$. A dot denotes
$r_0\partial_{r_0}$. With the weights just computed we get
\begin{align}
 X&=p(1-z^2)\frac{1-kz}{1+kz},&
 Y&=\frac{1+3z^2+kz(3+z^2)}{p(1-z^2)^2(1+kz)} . \label{eq:ratdens}
\end{align}
Differentiation gives
\begin{equation}\label{eq:jet}
\begin{aligned}
 \dot z&=\frac{z(1+z^2+2kz)}{1-z^2},&
 \dot p&=-\frac{2pz(z+k)}{1-z^2},\\
 \dot j&=4j(1-j)r_0(r_0+mk)/S .
\end{aligned}
\end{equation}
For the last parameter,
\begin{equation}\label{eq:krate}
\begin{aligned}
 \dot k&=k\left[1+3k^2+
  4j\,\frac{r_0^2(1+k^2)+2r_0mk}{S}\right].
\end{aligned}
\end{equation}
In particular $\dot X<0$. For the determinant, using
$r_0=2pz$, $m=p(1+z^2)$, formulas
\eqref{eq:ratdens}--\eqref{eq:krate} give
\begin{equation}\label{eq:curv}
 \dot X\ddot Y-\dot Y\ddot X
    =-\frac{32z^4 Q_1Q_2}{(1-z^2)^7(1+kz)^3},
\end{equation}
where
\begin{align*}
 Q_1&=(1-j)(3k+2z-kz^2)^2+j(k(1+z^2)+2z)^2,\\
 Q_2&=\PP+24j(1-k^2)(1-z^2)kz(1+kz),\\
 \PP&=5+7z^2+(14z+10z^3)k+(6+12z^2-18z^4)k^2\\
 &\quad +(18z-10z^3-32z^5)k^3+(-3+21z^2-22z^4-8z^6)k^4 .
\end{align*}
We check $\PP>0$ on the larger range $-1<k<1$ needed in
Section~\ref{sec:realthree}. With $k=(t-1)/(t+1)$ the five
coefficients of $(1+t)^4\PP/8$ in increasing powers of $t$ are
\begin{equation}\label{eq:signedpoly}
 \begin{gathered}
 (1-z)^5(1+z),\quad (1-z)^2(4z^4+7z^2+9z+4),\\
 6z^2(1-z^2)(z^2+3),\quad
 (1+z)^2(4z^4+7z^2-9z+4),\quad (1-z)(1+z)^5 .
 \end{gathered}
\end{equation}
They are positive since $0<z<1$ and $7z^2-9z+4>0$.
Here $0\le j\le1$ and $k\ge0$, so $Q_1>0$ and $Q_2\ge\PP$.

At the center $k=O(z)$, $Q_1\asymp z^2$ and $\dot h\asymp z^2$
for the energy $h$ above its minimum. The density ratios are
analytic in $h$ there. Since
\begin{equation}\label{eq:changeenergy}
 \dot X\ddot Y-\dot Y\ddot X=\dot h^{\,3}(X'Y''-Y'X''),
\end{equation}
both the numerator in \eqref{eq:curv} and $\dot h^{\,3}$ have
order six in $z$. Thus the curvature numerator in energy is
strictly negative even at the center. Formula \eqref{eq:ratdens}
gives $X'(0)<0<Y'(0)$ since $p$ decreases, $k/z$ has a finite
nonnegative limit and the coefficients of $z^2$ in
$X/p$ and $pY$ have opposite strict signs. Now $Y'/X'$ decreases,
so $Y'>0$ throughout. By Lemma~\ref{lem:T} the interior
assertions of Lemma~\ref{lem:density} apply to the area averages.
\end{proof}

\subsection{The rational potential for three real directions}
\label{sec:realthree}
For three simple real factors we have $a<0$ in \eqref{eq:V}.
Horozov and Iliev \cite[abstract]{HI94} obtained the sharp
bound of two distinct cycles for quadratic perturbations of
generic quadratic Hamiltonian fields with three saddles and
one center. When the four critical values are distinct, we
prove by real methods that each line meets the curve of
ordinary disk centroids at most twice, counting multiplicities,
as in \cite[Theorem 5.3]{Gav01}.
For the return estimate we also need the saddle value and a
time integral on the loop. When exactly two saddles share a
value, the centroids are collinear. We use instead the two
averages $\xi,\eta$ in the transformed disk.

Use the side containing the center. Distinct critical values
require $d_0\ne0$, since otherwise $x=0$ contains two saddles.
For exactly two saddles of equal value the choice in
Section~\ref{sec:normalform} gives $d_0=0$, $\rho_0>0$.
In both cases $V$ has a minimum
and a maximum to its right, since $V'$ is negative at infinity.
To the left is a maximum at positive $q$ if $d_1>0$, and the
line endpoint $q=0$ if $d_1=0$. These are all the relevant
turns by the count of the four critical points. Write $h_L$
for the left maximum value or $0$ at the line, and $h_R$ for
the right maximum value. The boundary energy is $\min(h_L,h_R)$.
Outside the triangle case the lower value determines the side
where the boundary is attained. A maximum gives a hyperbolic
saddle. If the line gives the lower value, the boundary is
a two-saddle loop with a regular right turn.

\begin{lemma}\label{lem:realthree}
With these choices and excluding a triangle, the curvature
numerators of the density and area curves for $q,1/q$ are
nonzero throughout the interior including the center.
If the boundary is attained on the right then $X',\xi'>0$.
If on the left then $Y',\eta'>0$, and for a two-saddle
loop also $X',\xi'<0$. At a homoclinic boundary the tests
in Lemma~\ref{lem:flux}(1)--(2) hold for every nonzero
linear combination $p$ of $1,q,1/q$. In particular a boundary zero leaves room for
at most one lower zero. If also $p(S)=0$, there is no lower
zero and $\int_{\rm loop}p\,\dd t\ne0$.
\end{lemma}
\begin{proof}
We establish nonvanishing of curvature, then choose a
monotone coordinate according to the lower barrier.

\textbf{Step 1. Two factors of the curvature numerator.}
In the notation of \eqref{eq:ratdens}--\eqref{eq:curv},
$m=(l+u)/2$ is the midpoint of the turns in $q$, $k=k_0$
now lies in $(-1,1)$, and
$z=z_1=(\sqrt u-\sqrt l)/(\sqrt u+\sqrt l)$. Put
\[
        \mu^2=-ap/D_0,\qquad \nu^2=H_0 p/D_0,\qquad
        \mu>0,\quad \nu\ge0 .
\]
Then $k=2z(\nu^2-\mu^2)$, $jk=2z\nu^2$.
At $k=0$ use the latter product in \eqref{eq:krate}
and continuity in \eqref{eq:curv}. These identities are
rational identities derived solely from the turning equation.
Since $jk=2z\nu^2\ge0$, the extra term in $Q_2$ beyond
$\PP$ is nonnegative. By \eqref{eq:signedpoly}, $\PP>0$
for both signs of $k$ and at $k=0$.

For $Q_1$ define
\begin{equation}\label{eq:threeF}
 F_\pm=1+\nu^2(1+z^2)+\mu^2(z^2-3)\pm2\mu\nu(1-z^2).
\end{equation}
Substitution in \eqref{eq:curv} gives $Q_1=4z^2F_+F_-$.
We show that neither factor vanishes, even at the center.
To see their geometric meaning put $S_0=(1-z^2)^2$ and write
\[
 \frac{V(p t)}{p^2D_0}=-\mu^2t^3+B_* t^2+C_* t
                                         -\frac{\nu^2 S_0^2}{t}.
\]
From $D_0$ and the equality of the two turning values we have
\[
 B_*=1+(3\mu^2+\nu^2)(1+z^2),\qquad
 C_*=-2(1+z^2)-(\mu^2+\nu^2)(3(1+z^2)^2-4z^2).
\]
Consequently
\begin{equation}\label{eq:threeI}
 B_*^2+4\mu^2 C_*\pm8\mu^3\nu S_0
  =F_\pm\big(1+\nu^2(1+z^2)+\mu^2(1-3z^2)
                           \mp2\mu\nu(1-z^2)\big).
\end{equation}
If a left side vanishes, multiplying the scaled potential
minus a suitable constant by $t$ gives
\[
       -\mu^2\left(t^2-\frac{B_*}{2\mu^2}t
                      \pm\frac{\nu S_0}{\mu}\right)^2 .
\]
For $\nu>0$ this gives coinciding critical values or a
nonsimple critical point, impossible in the chosen case.
Indeed a nonzero double root corresponds to a critical point
by $y=-d_0/x$, also over $\mathbb C$. For $\nu=0$ the potential
has a positive double zero. With $d_0=0$ the conic in
\eqref{eq:H} at $H=0$ is $y^2=\rho_0+b_0x/2+c_0x^2/3$.
The quadratic on the right then has a double root and positive
leading coefficient, so the conic splits into two lines and
the level contains a triangle. This proves the claim.
Now $|Q_1|\asymp z^2$ as $z\to0$. By \eqref{eq:curv} and
\eqref{eq:changeenergy}, division by $\dot h^{\,3}\asymp z^6$
again gives nonzero curvature in energy at the center.

\textbf{Step 2. Derivative signs.}
Write $\dot X_0,\dot Y_0$ for the derivatives obtained by
omitting the term with $j$ in \eqref{eq:krate}. The actual
derivatives have the extra terms $X_k E,Y_k E$ with
\[
 E=\frac{16jkz(z+k)(1+kz)}{(1-z^2)^2},\qquad
 X_k<0<Y_k .
\]
In particular $E$ has the weak sign of $z+k$. With
$L=1+(\nu^2-\mu^2)(3-z^2)$ we will use
\begin{equation}\label{eq:xybase}
 \dot X_0=-\frac{4pz^2 L(1+k^2-2k^2z^2)}
                    {(1-z^2)(1+kz)^2},\qquad
 \dot Y>0\quad(k\ge-z).
\end{equation}
The first formula follows by differentiation. The last
inequality for $k\ge0$ is immediate from \eqref{eq:jet}
and \eqref{eq:ratdens}, using
$pY(1-z^2)^2=1+z^2+2z(z+k)/(1+kz)$.
For $-z\le k\le0$ put $k=-zt/(1+t)$. The coefficients in
increasing powers of $t$ of
\[
      \frac{p(1-z^2)^4(1+kz)^2(1+t)^3}{2z^2}\dot Y_0
\]
are
\[
 \begin{gathered}
  2(5z^2+3),\quad 3(1-z^2)(7z^2+5),\\
  12(1-z^2)^2(z^2+1),\quad (1-z^2)^3(3-2z^2).
 \end{gathered}
\]
This proves the sign including $k=-z$ by the leading
coefficient. The positive derivative in energy at the center
also follows, since $\dot Y_0\gtrsim z^2$ there when $k\ge-z$.

At a left saddle $k\to1$, since the left derivative of the
potential tends to zero and the right turn stays regular.
Thus $F_+>0$ there by \eqref{eq:threeF}, since $\nu>\mu$.
At a line endpoint $\nu=0$, $z\to1$ and $\lim k>-1$
by regularity of the right turn. Hence $F_+\to1+\lim k>0$.
In either case $F_+>0$ throughout. This implies $k>-z$.
Indeed for $\mu>\nu$ one has
\[
 F_+=1-(\mu^2-\nu^2)
      \left(1+z^2+\frac{2\mu}{\mu+\nu}(1-z^2)\right)
       \le 1-2(\mu^2-\nu^2).
\]
This proves the sign for $Y$ on a left boundary. When $\nu=0$
we also have $L=F_+>0$, $E=0$, hence $\dot X<0$ with strict
derivative in energy at the center.

At a right saddle $k\to-1$ with limiting $z<1$. Here
$\mu>\nu$ near the limit, so $F_+<0$ by the same inequality.
Thus $F_+<0$ throughout and $\mu>\nu$ everywhere. We have
\[
       F_-\le F_+<0,\qquad L=F_++2(1-z^2)\nu(\nu-\mu)<0 .
\]
The curvature numerator is negative by \eqref{eq:curv}.
Also $\dot X_0>0$, and $X'>0$ at the center since
$E=O(z^3)$ there. If $\dot X$ vanished at an interior level
we would need $k>-z$ by \eqref{eq:xybase} and $X_k<0$.
Then $Y'>0$ and strict negative curvature gives $X''>0$,
impossible at the first zero of $X'$.

Applying the transfer in Lemma~\ref{lem:density}, with the
two coordinates interchanged when using $Y'$, proves all
the assertions for area. Its endpoint proof applies at a
right saddle by reflection of the potential variable.
\end{proof}

We can now use the affine divergence in the original plane
when the four critical values are distinct.

\begin{corollary}\label{cor:generic}
Suppose $H_3$ has three distinct real linear factors and the
four critical values are distinct. Each line meets the
parametrized disk centroid curve at most twice, counting
orders in energy at the center and in the interior. At
the saddle level count one for zero disk mean of the affine
equation of the line, and one more if it also vanishes at
the saddle. In the latter case its time integral on the
loop is nonzero. At most two limit cycles can approach
the closed period disk, counted with multiplicity.
\end{corollary}
\begin{proof}
At scale one the centroid on side $s$ is $(s\xi,-sd_0\eta)$,
since $\dd z\,\dd v=\tfrac12|\dd x\,\dd y|$ as area elements
and the fibers are centered at $y=-d_0/x$. This is a nonsingular
linear change in the two moments, so Lemmas~\ref{lem:realthree}
and \ref{lem:density} give the line count. The fiber midpoint
also gives the saddle value and the loop integral, since the
two branches at fixed $x$ have opposite velocities of equal
magnitude in $x$. Normalize the affine divergence of the
perturbed fields by its largest absolute coefficient. Zero
divergence excludes limit cycles. Otherwise take a limiting
affine function, nonzero by normalization, and use
Lemma~\ref{lem:flux} with unit density.
\end{proof}

\subsection{The cubic potential at a coalescence}
The rescaling in Section~\ref{sec:cusp} leads to the following
limiting system, which also occurs in Section~\ref{sec:bt}.
\begin{equation}\label{eq:btpotential}
 z'=v,\quad v'=1-z^2,\qquad V_0=z^3/3-z+2/3 .
\end{equation}
We compute the density ratios for $p_1=z$ and $p_2=z(z^2-1)$
in \eqref{eq:density}.

\begin{lemma}\label{lem:btmoment}
The functions $1,z,z(z^2-1)$ give the two-cycle bound of
Lemma~\ref{lem:flux}, and $1,z$ alone give the one-cycle bound.
The last function of the triple may be replaced by $z^3$ or,
in the integral tests, by $v^2$.
\end{lemma}
\begin{proof}
For turns $m\pm r_0$ one has $m^2+r_0^2/3=1$, with
$m$ decreasing from $1$ to $1/2$. Directly from the two weights
in \eqref{eq:density},
\[
 X=2m-1/m,\qquad
 Y=2(1-m^2)(4m^2-1)/m .
\]
The curvature numerator in $m$ is
$-12(8m^4+8m^2-1)/m^3<0$, and $\dd X/\dd m>0$.
The derivative of $m$ in energy is strictly negative including
at the center, by $h=V_0(m+r_0)$ and $r_0^2=3(1-m^2)$.
Lemmas~\ref{lem:T} and \ref{lem:density} apply.
The difference $v^2-z(z^2-1)$ is the derivative of $zv$
along \eqref{eq:btpotential}. It integrates to zero on every
disk by the divergence theorem, and on the loop in flow time.
It vanishes at the saddle. In particular, up to and including
the center, $(J_z/J_1)'<0$ and the curve of disk means of
$z,v^2$ has nonzero curvature.
\end{proof}

\subsection{An ordinary well under perturbation}
We return to \eqref{eq:lienard} in the case where the left
maximum is simple and stays away from zero in $q$. For the
joint count we need the sharper bound when $BC\le0$, since
two occupied sides require \eqref{eq:BC}.

\begin{corollary}\label{cor:regular}
In \eqref{eq:lienard}, suppose $k\to2$,
$(A,B,C)\to0$ and the limiting potential \eqref{eq:V} has
$a,d_1\ge0$. Suppose $V$ has a simple maximum at $l>0$ and
a simple minimum at $p_*>l$, and increases from $p_*$ to a
regular turn at energy $V(l)$. Then the well has at most
two limit cycles, and at most one if $BC\le0$.
\end{corollary}
\begin{proof}
Their left turns lie between the continued saddle and the
continued minimum. Both branches have bounded speed on compact
intervals in $z$ by integrating \eqref{eq:energy} and using
$\sup v_\pm^2\lesssim1+\sup v_\pm$ there. Since $G=o(1)$,
we obtain $v_\pm^2(z)=V(m^2)-V(z^2)+o(1)$ up to the moving
turns on each such interval.
At a fixed abscissa $z$ just beyond the limiting outer right
turn this difference would be negative. Hence the cycles stay
to its left and have regular, central or homoclinic limits.
For $K=\max(|A|,|B|,|C|)>0$ divide $G$ by $K$ and take
a limiting direction. Lemmas~\ref{lem:T} and \ref{lem:rational}
give the density hypotheses of Lemma~\ref{lem:density}.
Since $q,1/q$ are smooth across both terminal turns and
the saddle is hyperbolic, the boundary assertions apply as well.
Lemma~\ref{lem:flux} gives the two-cycle count. If $BC\le0$, the
density combination has strict derivative of constant sign unless
the limit is constant, in which case there is no zero at all.
\end{proof}

\section{A well shrinking to a multiple critical point}\label{sec:cusp}

In Corollary~\ref{cor:regular} the saddle and the minimum
remain apart. When two positive roots of $U$ coalesce, even
normalization by the three coefficients of $G$ can give an
identically zero first variation. We use a positive density
to remove the part of $G$ proportional to the force. At the midpoint $z_c$ of the
two roots in $z$, we choose the multiple so that
\[
 \left.\frac{\dd^2}{\dd q^2}
 \bigl[qG(q^{1/k})-\lambda qF(q^{1/k})\bigr]\right|_{q=z_c^k}=0 .
\]
The first possible term beyond the linear approximation in
$q$ is then cubic. This is why the third observable in
Lemma~\ref{lem:btmoment} is needed.

\begin{proposition}\label{prop:cusp}
Suppose $(-c_*/3,-b_*/2,-R,D^2)\to(a,b_1,c_1,d_1)$ in
\eqref{eq:V}, with $a,d_1\ge0$, $a+d_1>0$, and a double
zero $p_*>0$ of $V'$. Assume $k\to2$ and $A,B,C\to0$.
Thus $F(z)\to-zV'(z^2)$ smoothly near $\sqrt{p_*}$.
A nest at the splitting of
this point has at most two limit cycles, and at most one if
$BC\le0$. All such cycles shrink to the point in this chart.
\end{proposition}
\begin{proof}
We first bound the size of the nest and then normalize the
weighted divergence on that scale.

\textbf{Step 1. Size of the nest.}
Since $V'''(p_*)>0$, the relevant roots of $F$ in $z$ are
$z_c\pm\eps$ with $\eps\to0$, the left one a saddle.
They must both exist for this nest since $F$ is strictly concave
locally and the interior zero is simple. We have
\[
 F(z)=(\eps^2-(z-z_c)^2)D_*(z),\qquad D_*\to D_{*,0}>0
\]
locally with derivatives, by divided differences, with the limit
a positive function near the point. The left turn lies between
the roots. At any fixed abscissa $z$ just to the right of $\sqrt{p_*}$,
the limiting energy would give a negative squared speed, as in
Corollary~\ref{cor:regular}. Hence $r_*=n-m\to0$.
Since $G$ changes sign, $\sup|G|=o(r_*)$ on the cycle interval.
If $r_*/\eps\to\infty$, then $\int_m^n F\,\dd z\le-c r_*^3$
for some $c>0$. For $S=\max v_\pm$, \eqref{eq:energy} gives
$S^2\lesssim r_*^3+o(r_*^2)S$ since $F=O(r_*^2)$ on $[m,n]$.
Thus $S=O(r_*^{3/2})$ and the damping contributes only
$o(r_*^{7/2})$, a contradiction. Hence $r_*=O(\eps)$.

\textbf{Step 2. Removing a multiple of the force.}
Let $a_* =D_*(z_c)$ and set
\[
 z=z_c+\eps X,\quad v=\eps\sqrt{\eps a_*}\,Y,\quad
 \tau=\sqrt{\eps a_*}\,t .
\]
In this display $t$ is the time of \eqref{eq:lienard}.
The transformed field is
\begin{equation}\label{eq:scusp}
 X'=Y,\qquad Y'=\phi(X)+\gamma(X)Y,\qquad
 \phi=\frac{F}{\eps^2a_*},\qquad
 \gamma=\frac{G}{\sqrt{\eps a_*}} .
\end{equation}
On fixed compact intervals $\phi\to1-X^2$,
$\gamma\to0$ with derivatives. All cycles are bounded in these
variables and have limits in the closed disk of
\eqref{eq:btpotential}, again by the energy equation.

Write $T(q)=q F(q^{1/k})$ and $P_2(q)=qG(q^{1/k})$.
In the limit $T$ has a nonzero second and third derivative at
$p_*$. Indeed one can scale $p_*$ to one, changing the potential
coefficients accordingly. There $b_1=d_1-3a$ and
\begin{equation}\label{eq:cuspT}
 T_0(q)=-(q-1)^2 q^{-1/2}(3a q^2+2d_1 q+d_1).
\end{equation}
The derivative of the signed factor after $(q-1)^2$ at one is
$-(9a+d_1)/2$.
At $q_c=z_c^k$ let $\lambda=P_2''/T''(q_c)$, so
$\lambda=O(|B|)$. Write $e_0,e_1$ for the value and derivative
of $P_2-\lambda T$ at $q_c$. The exact expansion is
\begin{equation}\label{eq:res}
 P_2-\lambda T=e_0+e_1(q-q_c)-\lambda(q-q_c)^3 H_1(q),
 \qquad H_1(q_c)=T'''(q_c)/6 .
\end{equation}
Here $H_1$ and its derivatives are uniformly bounded and $H_1(q_c)$
stays away from zero.

Use the weight $\mu=(1+\lambda\eps\sqrt{\eps a_*}\,Y)^{-1}$
in \eqref{eq:scusp}. Its weighted divergence divided by $\mu$ is
\[
 \frac{\gamma-\lambda\eps\sqrt{\eps a_*}\,\phi}
      {1+\lambda\eps\sqrt{\eps a_*}\,Y}
 =\frac{\mu(P_2-\lambda T)}{q\sqrt{\eps a_*}} .
\]
By Step 1 the sign change of $G$ is within $O(\eps)$ of $z_c$,
so $G(z_c)=o(\eps)$ since $G'\to0$. The centered factorization
there gives $F(z_c),F'(z_c)=O(\eps^2)$, hence
$T(q_c),T'(q_c)=O(\eps^2)$. Thus $e_0=o(\eps)$ and
$e_1=o(1)$. We divide by
$\max(|e_0|,\eps|e_1|,\eps^3|\lambda|)/\sqrt{\eps a_*}$,
which tends to zero and is positive unless $G\equiv0$.
Since $(q-q_c)/\eps\to 2\sqrt{p_*}\,X$,
the normalized limit along a subsequence is a nonzero combination
of $1,X,X^3$. Lemma~\ref{lem:btmoment} gives the bound.

If $BC\le0$, the magnitude of
$\frac{\dd}{\dd q}G(q^{1/k})=B-C/q^2$ on the interval is
comparable to $|B|+|C|$ unless both vanish, a case without cycles.
The sign change gives $G(z_c)=O(\eps)(|B|+|C|)$. Thus
$|P_2'(q_c)|\asymp|B|+|C|$. Since $T'(q_c)=O(\eps^2)$,
$|e_1|\asymp |B|+|C|$. The normalized cubic coefficient tends
to zero, giving the one-cycle bound.
\end{proof}

\section{A boundary at the separating line}\label{sec:flat}

We now consider wells whose minimum stays away from $q=0$
but whose limiting boundary reaches that line. The boundary
may be a two-saddle loop, a homoclinic loop at a multiple
equilibrium, or the outer curve of a distant well after
rescaling. At a finite two-saddle loop the inverse moment
diverges. In the other two cases the limiting inverse moment
is finite but the eigenvalues at a moving saddle can tend to
zero. We treat all three cases by comparing the two branches
of the perturbed orbit.

\begin{proposition}\label{prop:flat}
In \eqref{eq:lienard} assume
\begin{equation}\label{eq:flat}
 \begin{gathered}
 k\to2,\qquad b_*\to b_0',\quad c_*\to-c_0',\\
 R\to R_0\ge0,\qquad A,B,D\to0,\qquad C=(2-k)D .
 \end{gathered}
\end{equation}
Suppose that
$V(q)=-R_0q-b_0' q^2/2+c_0' q^3/3$
decreases to a simple minimum at $p>0$ and increases from
there to a simple zero, with no other stationary point in
between. If $R_0=0$, take $b_0',c_0'>0$, so $p=b_0'/c_0'$.
The nest around the equilibrium with $q\to p$ has at most two
limit cycles. A pair requires $BC>0$.
\end{proposition}

We start at the same trial minimum
$(m,0)$ in opposite time directions and follow the two
branches to a fixed section $z=z_0$. In \eqref{eq:Lflat}
we sum the travel times on the two branches with weights
$1$ and $1/q$ to obtain $T_0$ and $T_{-1}$. We compare
$m\partial_m\log T_i=m(\partial_m T_i)/T_i$ for $i=0,-1$.
Here $R$ can be negative and $D$ can enter
the leading force on the scale of the turn.

We first show that two interior occurrences exclude a boundary
limit. We then show that two boundary occurrences
exclude an interior limit, and use the time comparison to
exclude three boundary occurrences. Here the interior includes
the center, and a multiple cycle counts according to its
multiplicity.

\subsection{Localization and limits of the moment equation}
For $Q=m^k$ at any left turn put
$\omega(z)=\sqrt{R_++z^k}$, $R_+=\max(R,0)$ and $R_-=\max(-R,0)$.
From $U(Q)>0$ it follows that
\begin{equation}\label{eq:smallturn}
 R_-+\frac{D^2}{2Q^2}\lesssim R_++Q+A^2 .
\end{equation}
On bounded intervals $z\ge m$ we consequently have
$G=o(1)$, $F\to-zV'(z^2)$ uniformly. The limiting value of
$m^k$ lies in $[0,p]$. To bound the right turn we apply the
energy argument of Corollary~\ref{cor:regular} just beyond the
simple right zero of $V$, where $V>0$. We obtain
\begin{equation}\label{eq:limits}
 v_\pm^2=h-V(z^2)+o(1),\quad
 V(m^2),V(n^2)\to h,\qquad V(p)\le h\le0
\end{equation}
on subsequences. In particular $m\to0$ is equivalent to a
boundary limit.

Divide $(A,B,C)$ by $K=\max(|A|,|B|,|C|)>0$ and denote a limiting
direction by $(\wh A,\wh B,\wh C)$. For interior levels, including
the center, the return estimates in the proof of
Lemma~\ref{lem:flux} reduce the count to the zeros of
\begin{equation}\label{eq:Mflat}
 M=\wh A+\wh B\xi+\wh C\eta .
\end{equation}
At the boundary let $\xi_b,\eta_b$ be the limiting area ratios.
The first is finite and positive. The second is finite for
$R_0=0$ since the speed there is of order $z^2$ near zero.
For $R_0>0$ the speed is of order $z$ and $\eta_b=+\infty$. For an actual cycle let
$\xi_*,\eta_*$ be the averages of $q,1/q$ with weight
$(v_++v_-)\dd z$. By \eqref{eq:energy} and \eqref{eq:limits},
on a sequence tending to the boundary
\begin{equation}\label{eq:oneside}
 0=A+B\xi_*+C\eta_*,\qquad
 \xi_*\to\xi_b,\qquad \liminf\eta_*\ge\eta_b .
\end{equation}
The last inequality follows by restricting to $z$ bounded away
from zero and then taking the limit of the restricted integrals.

Here $a=c_0'/3$ and $d_1=0$ in \eqref{eq:V}. For $a\ge0$
we use Lemma~\ref{lem:rational}, and for $a<0$ we use the
two-saddle case of Lemma~\ref{lem:realthree}. In both cases
$\xi'<0<\eta'$ and the curvature numerator is negative.
Indeed for $a<0$ we have $\nu=0$ in \eqref{eq:threeF}, so
$Q_1=4z_1^2F_+^2$ with $z_1$ the relative separation of
Section~\ref{sec:realthree}. Since $Q_2>0$, the sign follows from
\eqref{eq:curv} and \eqref{eq:changeenergy}, also at the center
where $\dot X\ddot Y-\dot Y\ddot X$ and $\dot h^{\,3}$ both
have order six in $z_1$. Lemma~\ref{lem:density}
preserves this sign. Thus $\eta$ is strictly convex
as a function of $\xi$. Two interior zeros of $M$, counting
a tangency twice, require $\wh C\ne0$ and exclude a cycle
tending to the boundary of this nest.
In fact $M/\wh C$ is then strictly convex in $\xi$ and its
limit at $\xi_b$, strictly to the left of the zeros,
is positive, possibly infinite, contrary to \eqref{eq:oneside}.
When $BC\le0$, a single interior zero of $M$
excludes any other cycle of this nest, by the opposite strict
monotonicities of $\xi,\eta$ and the same one-sided inequality.
In detail, after a common sign change $B\ge0$, $C\le0$.
The function $M$ decreases strictly at an interior zero,
so its boundary limit is negative. If $\wh C<0$ or
$\eta_b<\infty$, \eqref{eq:oneside} gives the same negative
upper bound for the limit superior of $(A+B\xi_*+C\eta_*)/K$.
If $\wh C=0$ and $\eta_b=+\infty$, we have directly
\[
 \limsup (C/K)\eta_*\le0,\qquad \wh A+\wh B\xi_b<0 ,
\]
again contradicting \eqref{eq:oneside}.

\subsection{The equation between two boundary cycles}
Suppose now that two cycles tend to the boundary. We vary the
left turn while keeping the field fixed. Let $m_1\le m_2$ be
the outer and inner minima, equal for a multiple cycle.
For each trial minimum $m\in[m_1,m_2]$, both branches from
$(m,0)$ reach a fixed small $z_0>0$ since $F>0$ on $[m,z_0]$. Indeed the only zero of $F$ between the turns of
the outer cycle is at the enclosed equilibrium, beyond $z_0$,
by Section~\ref{sec:normalform}. Integration from $m$ gives
\eqref{eq:limits} on this interval. Write
$\Theta_\pm=v_\pm^2/2$ and $\theta_\pm=\Theta_\pm(z_0)$.
The regular exterior passage from $z_0$ around
the right turn back to $z_0$ in kinetic energy is denoted by $P$.
For fixed $F$ it is the identity at $G=0$, so
$\|\log P'\|_{C^1}\lesssim K$. Put
\begin{equation}\label{eq:Lflat}
\begin{gathered}
 T_i=\int_m^{z_0}z^{ki}\left(\frac1{v_+}+\frac1{v_-}\right)\dd z
       \quad(i=0,1,-1),\qquad R_1=\log P'(\theta_+),\\
 \LL=AT_0+BT_1+CT_{-1}+R_1,\qquad
 \Delta=P(\theta_+)-\theta_- .
\end{gathered}
\end{equation}
The variational equation in \eqref{eq:energy} gives
\begin{equation}\label{eq:variation}
 \partial_m\Theta_\pm(z,m)
  =-F(m)\exp\left(\pm\int_m^z\frac{G}{v_\pm}\,\dd z\right),
 \qquad \Delta'=\theta_-'(\e^\LL-1).
\end{equation}
The initial derivative follows from
$\Theta_\pm=F(m)(z-m)+O((z-m)^{3/2})$ at each fixed $m$.
In particular $\theta_-'<0$. At each positive minimum, $v=0$ is a
transversal. The order of the zero of $\Delta$ agrees with the
multiplicity of the cycle since $\theta_-$ is a regular coordinate
change. Closure means $\Delta(m)=0$, whereas $\Delta'(m)=0$
is equivalent to $\LL(m)=0$. A pair gives such a stationary
position between the two minima or at their common value.

\begin{lemma}\label{lem:stationary}
Two boundary cycles require
\begin{equation}\label{eq:necessary}
 \wh C=0,\qquad \wh A+\wh B\xi_b=0,\qquad
 \wh A\wh B<0,\qquad BC>0
\end{equation}
eventually for the last inequality. At an intervening zero of
$\LL$ we have
\begin{equation}\label{eq:Aomega}
 A=o(\omega(m)),\qquad CT_{-1}=-AT_0(1+o(1)).
\end{equation}
\end{lemma}
\begin{proof}
For arbitrary intermediate turns $T_0\to\infty$,
$T_1=o(T_0)$, by \eqref{eq:limits} on subintervals away from
zero and the nonintegrability of $1/\sqrt{-V(z^2)}$ at zero.
Now take any intervening zero $m$ of $\LL$.
If $|A|\gtrsim\omega(m)$ on a subsequence, then
$|C|/Q=o(|A|)$ by \eqref{eq:smallturn}. On the inner cycle
the inverse term is bounded by $|C|/Q$. Thus \eqref{eq:oneside}
implies $\wh C=0$ and $\wh A+\wh B\xi_b=0$, so $|A|\asymp K$.
But $|CT_{-1}|\le (|C|/Q)T_0=o(|A|T_0)$, contradicting
$\LL=0$. This proves the first part of \eqref{eq:Aomega}.

On $[m,z_0]$ we now have
\begin{equation}\label{eq:est}
 F'\asymp\omega^2,\qquad
 |G|+z|G'|\le e_*\omega,\qquad e_*\to0 .
\end{equation}
Indeed
\[
 F'=R+(1+k)b_*q+(1+2k)c_*q^2
       +(k-1)AD/q+(2k-1)D^2/q^2 .
\]
The mixed term is $o(\omega(m)^2)$ and $D^2/Q^2=O(\omega(m)^2)$.
For $R_0>0$ the constant term is positive and $z_0$ can be
taken sufficiently small. For $R_0=0$ we have $b_0'>0$, and
if $R<0$ then $U(Q)>0$ implies $R\ge-b_*Q-o(Q)$.
This proves the first estimate, and the second follows from
$C=(2-k)D$. With $E(z)=\int_m^z F$ it follows that
\begin{equation}\label{eq:barrier}
 \Theta_\pm=E(1+O(e_*)),\qquad
 v_\pm\asymp z\omega(z)\quad(2m\le z\le z_0).
\end{equation}
Indeed $F(z)\gtrsim(z-m)\omega(z)^2$ by integration on the
last half of $[m,z]$. Since $E\le(z-m)F(z)$, the functions
$(1\pm C_1e_*)E$ are barriers in \eqref{eq:energy} for large $C_1$.

In particular
\begin{equation}\label{eq:Tbound}
 T_0/T_{-1}\lesssim Q(1+|\log m|).
\end{equation}
The part up to $2m$ has ratio at most $2^k Q$. For the remainder
use $T_0^{\rm tail}\lesssim|\log m|/\omega(m)$ and the lower bound
for $T_{-1}$ on $[2m,3m]$. Equation \eqref{eq:Lflat} now gives
$|C|/K\lesssim Q(1+|\log m|)$. On the inner cycle with minimum
$m_2\ge m$, the estimates \eqref{eq:est} hold from $m_2$ onward.
Thus $v_\pm\lesssim z\omega(z)$ there up to $z_0$, and
$\eta_*\lesssim 1+\int_{m_2}^{z_0}z^{1-k}\dd z\lesssim m^{-1/4}$
for $k\le9/4$. Hence $(C/K)\eta_*\to0$ on that cycle.
By \eqref{eq:oneside} on that cycle we obtain the first three
relations in \eqref{eq:necessary}. At the intervening minimum
$\LL=0$ in \eqref{eq:Lflat}. Since $T_1=o(T_0)$, $R_1=O(K)$
and $|A|\asymp K$, this gives the second relation of
\eqref{eq:Aomega}, hence $BC>0$.
\end{proof}

A pair of boundary cycles already excludes any lower level of
the same nest. By \eqref{eq:Mflat} and \eqref{eq:necessary},
$M=\wh B(\xi-\xi_b)$, with $\wh B\ne0$ and $\xi$ strictly
decreasing. It remains to rule out three boundary cycles.

\subsection{The sign of the derivative at a stationary position}
We show that at every intervening zero of $\LL$ one has
\begin{equation}\label{eq:slope}
 A\LL'(m)>0 .
\end{equation}
Keep the field fixed in all differentiations. Write
$\omega_m=\omega(m)$ and take limits
\[
 \frac{R}{\omega_m^2}\to\lambda,\qquad
 \frac{b_*Q}{\omega_m^2}\to\tau,\qquad
 \frac{D^2}{Q^2\omega_m^2}\to\gamma .
\]
For $R_0>0$ we have $\lambda=1$ and $\tau=0$.
For $R_0=0$ we have $\max(\lambda,0)+\tau/b_0'=1$.
In both cases $\tau,\gamma\ge0$ and $\lambda+\tau\ge\gamma$.
At $z=mr_0$ the limiting normalized force is
$\lambda r_0+\tau r_0^3-\gamma r_0^{-3}$. We distinguish
whether this force is positive or zero at $r_0=1$. In the
second case we separate the logarithmic contribution of the
nearby saddle before comparing derivatives.

\medskip\noindent\textbf{Case 1. $\lambda+\tau>\gamma$.}
Put $\Dop=m\partial_m$. At fixed field \eqref{eq:Lflat} gives
\[
 \frac{\Dop\LL}{AT_0}=\frac{\Dop T_0}{T_0}
  +\frac BA\frac{\Dop T_1}{T_0}
  +\frac{CT_{-1}}{AT_0}\frac{\Dop T_{-1}}{T_{-1}}
  +\frac{\Dop R_1}{AT_0}.
\]
By \eqref{eq:Aomega}, $CT_{-1}/(AT_0)\to-1$ at zeros of $\LL$.
Set $w_\pm=v_\pm(mr_0,m)/m$.
Uniformly for $1\le r_0\le N$ with $N$ fixed,
\begin{align*}
 \omega_m^{-2}F(mr_0)/m&\to f_0(r_0)
     =\lambda r_0+\tau r_0^3-\gamma r_0^{-3},\\
 \omega_m^{-2}\Dop(F(mr_0)/m)&\to f_1(r_0)
     =2\tau r_0^3+4\gamma r_0^{-3},\\
 \omega_m^{-1}(|G(mr_0)|+|\Dop G(mr_0)|)&\to0 .
\end{align*}
The derivative is taken before normalization.
Equation \eqref{eq:barrier} implies
\begin{equation}\label{eq:limitw}
 \frac{w_\pm}{\omega_m}\to W,\qquad
 W^2=(r_0^2-1)\left(\lambda+\frac{\tau}{2}(r_0^2+1)
                                    -\frac{\gamma}{r_0^2}\right).
\end{equation}
For $Y_\pm=\omega_m^{-2}\Dop(w_\pm^2/2)$, differentiating
\eqref{eq:energy} at fixed $r_0$ gives
\[
 \frac{\dd Y_\pm}{\dd r_0}
 =\pm\frac{G(mr_0)}{w_\pm}Y_\pm
  +\omega_m^{-2}\left[\Dop\left(\frac{F(mr_0)}m\right)
     \pm(\Dop G(mr_0))w_\pm\right],\qquad Y_\pm(1)=0 .
\]
The linear coefficient is $o(1)/\sqrt{r_0-1}$ and the forcing
tends uniformly to $f_1$.
Thus $Y_\pm=O(r_0-1)$ and $Y_\pm\to\int_1^{r_0} f_1$.
In particular $\Dop w_\pm/w_\pm$ is bounded on this interval
and tends for $r_0>1$ to
\begin{equation}\label{eq:Elog}
 E_1(r_0)=
 \frac{\tau(r_0^2+1)/2+2\gamma/r_0^2}
      {\lambda+\tau(r_0^2+1)/2-\gamma/r_0^2}.
\end{equation}
For $T_i^N$ truncated at $Nm$ we differentiate at fixed $r_0$
after substituting $z=mr_0$, before multiplying by
$\omega_m Q^{-i}$. Dominated convergence gives
\begin{equation}\label{eq:trunc}
 \omega_m Q^{-i}(T_i^N,\Dop T_i^N)\longrightarrow
 2\int_1^N\frac{r_0^{2i}}{W(r_0)}(1,2i-E_1(r_0))\,\dd r_0 .
\end{equation}

For the tail at fixed $z\ge Nm$, $N\ge2$, equations
\eqref{eq:variation} and \eqref{eq:barrier} imply
\[
 |\Dop\Theta_\pm|\lesssim m^2\omega_m^2 (z/m)^{1/4},
 \qquad |\Dop R_1|=o(K).
\]
Here the integral of $|G|/v_\pm$ up to $2m$ is $O(e_*)$,
and the integrand afterwards is $O(e_*/z)$. Thus
\[
 \omega_m\int_{Nm}^{z_0}|\Dop(1/v_\pm)|\,\dd z
 \lesssim \int_N^\infty r_0^{-3+1/4}\,\dd r_0,\qquad
 \frac{\omega_m Nm}{v_\pm(Nm,m)}
 \lesssim\frac{\omega_m}{\omega(Nm)} .
\]
The second bound accounts for the moving endpoint. Both bounds
are uniform in $N\ge2$ with $Nm\le z_0$ by the speed estimate
on $[2m,z_0]$. For $i=-1$ the multiplier $\omega_m Q$ gives
the additional factor $(m/z)^k\le N^{-k}$ in both bounds.
The undifferentiated tail after this normalization is also
$O(N^{-k})$ by \eqref{eq:barrier}.

For $i=1$ we compare with $T_0$ directly. The truncated
derivative in \eqref{eq:trunc}, the moving endpoint and the
integral differentiated at fixed $z$, respectively, give
\[
 \omega_m|\Dop T_1|
 \le O_N(Q)+O((Nm)^k)
       +O\left(z_0^k\int_N^\infty r_0^{-3+1/4}\,\dd r_0\right).
\]
Since $\omega_m T_0\gtrsim1$ by \eqref{eq:trunc} with $N=2$,
first taking the sequence limit and then $N\to\infty$ gives
$\Dop T_1/T_0\to0$.

For $i=0$ and $\tau>0$ we have $\omega_m^2\asymp Q$, so
$\omega_m(T_0-T_0^N)$ and $\omega_m\Dop(T_0-T_0^N)$ are both
$O(N^{-k/2})$, including the moving endpoint in the derivative.
If $\tau=0$, then $\omega_m T_0\to\infty$ by \eqref{eq:trunc},
whereas $\omega_m|\Dop T_0|=O(1)$ by the tail estimate with $N=2$.

Let $\E_{-1}$ denote expectation with normalized weight
$r_0^{-2}/W$ on $(1,\infty)$. This is integrable even when
$\tau=0$, since then $W\sim r_0$ at infinity. For $\tau>0$
we also have the expectation $\E_0$ with weight $1/W$. We obtain
\begin{equation}\label{eq:diff}
 \frac{\Dop T_0}{T_0}-\frac{\Dop T_{-1}}{T_{-1}}
 \longrightarrow 2+\E_{-1}E_1-\E_0 E_1\ \ge1 .
\end{equation}
In fact the positive part of $E_1-1$ is nonincreasing, since
its numerator before taking the positive part is
$3\gamma/r_0^2-\lambda$ and the denominator is increasing.
The expectation of that part under the additional decreasing
weight $r_0^{-2}$ can only increase. The rest of $E_1$ lies in
$[0,1]$. This proves \eqref{eq:diff}, including negative $\lambda$.
When $\tau=0$, the difference tends to $2+\E_{-1}E_1\ge2$.
Since $|A|\asymp K$, $\Dop T_1=o(T_0)$ and $\Dop R_1=o(K)$,
at a zero of $\LL$ we obtain
\[
 \frac{\Dop\LL}{AT_0}
 =\frac{\Dop T_0}{T_0}-\frac{\Dop T_{-1}}{T_{-1}}+o(1)
 \ge 1+o(1).
\]
Here we used \eqref{eq:Aomega} only after differentiation,
with $\Dop T_{-1}/T_{-1}$ bounded by \eqref{eq:trunc} and
the tail estimates.

\medskip\noindent\textbf{Case 2. $\lambda+\tau=\gamma$.}
The limiting force has a simple zero at $r_0=1$ with derivative
$2\tau+4\gamma>0$. Convergence with derivatives on a neighborhood
of one gives a saddle $a<m$, $a/m\to1$. Write
$\eps=m/a-1$, $L=a^k$, $\Omega=\omega(a)$,
$\partial_*=(m-a)\partial_m$. Put
\begin{equation}\label{eq:subtract}
 P_0=L T_{-1},\qquad H_1=T_0-P_0,\qquad J=T_1-LP_0 .
\end{equation}
Then \eqref{eq:Lflat} becomes
\[
 \LL(m)=G(a)P_0(m)+A H_1(m)+B J(m)+R_1(m).
\]
Only the weight of $P_0$ is nonzero at the saddle.
We hold $a$ and $L=a^k$ fixed under $\partial_*$. We claim
\begin{equation}\label{eq:local}
\begin{gathered}
 \Omega P_0\asymp1+|\log\eps|,\quad
 -\Omega\partial_*P_0\asymp1,\quad
 \Omega H_1\gtrsim1,\quad J=O(1),\\
 \Omega(|\partial_* H_1|+|\partial_* J|)\lesssim\sqrt\eps,\qquad
 |\partial_* R_1|\lesssim K\eps^{7/4}.
\end{gathered}
\end{equation}
On $[m,2a]$ put $x=z/a-1$, $w=v_\pm/(a\Omega)$.
Then $(w^2/2)'=f(x)+b(x)w$ with
\[
 f(x)=\frac{F(a(1+x))}{a\Omega^2},\qquad
 b(x)=\pm\frac{G(a(1+x))}{\Omega}.
\]
We have $f\asymp x$ with uniformly bounded derivatives
of each fixed order, and $b\to0$ smoothly on this interval.
We compute the logarithmic time on this rescaled interval
directly at the saddle.

Use the field $x'=w$, $w'=f(x)+b(x)w$ starting at
$(\eps,0)$. As in the proof of \eqref{eq:logreturn} in
Lemma~\ref{lem:flux}, we straighten the saddle uniformly in
coordinates
$U'=Ua_1(U,V)$, $V'=-Vc_1(U,V)$ with $a_1,c_1>0$ bounded away
from zero. The initial $U_i,V_i$ are positive and of order
$\eps$, since $w=0$ is strictly between the two eigendirections
on this side. Use $\log U$ as time up to a fixed outgoing
$U=U_1$. Then $V\lesssim\eps(U_i/U)^\nu$ for some $\nu>0$.
At fixed $U$ the logarithmic derivative
$\eps\partial_\eps\log V$ is bounded. In fact its initial
value, including the term for the change of lower endpoint,
is bounded and its linear equation has integrable coefficient
$O(V)$. Integrating a smooth bounded weight $p_1(x)$ with
bounded derivative in flow time therefore gives
\[
 \begin{aligned}
 \int_\eps^1 p_1(x)\,\frac{\dd x}{w}
       &=\frac{p_1(0)}{a_1(0,0)}\log(1/\eps)+O(1),\\
 \eps\partial_\eps\int_\eps^1 p_1(x)\,\frac{\dd x}{w}
       &=-\frac{p_1(0)}{a_1(0,0)}+O(\eps).
 \end{aligned}
\]
Indeed the derivative from the lower endpoint of the integral
of $p_1/a_1$ gives the displayed constant, and the integral
of the differentiated integrand is $O(\int V\,\dd\log U)$.
The continuation to $x=1$ is regular.
Moreover
$|\eps\partial_\eps(w(1)^2/2)|\lesssim\eps^{7/4}$ by
\eqref{eq:variation}, since $\eps f(\eps)=O(\eps^2)$ and
$\int_\eps^1 |b|\,\dd x/w=o(1)(1+|\log\eps|)$.
The weights for \eqref{eq:subtract} are $(1+x)^{-k}$,
$1-(1+x)^{-k}$ and $L((1+x)^k-(1+x)^{-k})$.

For $z\ge2a$ the speeds are comparable to $z\omega(z)$ by
\eqref{eq:barrier} and the same estimate starting above $m$
at any fixed ratio greater than one. The tail of $\Omega P_0$
is bounded by a constant times $\int_{2a}^{z_0}(a/z)^k\,\dd z/z$.
The interval $[2a,3a]$ gives $\Omega H_1\gtrsim1$.
Also $H_1\to\infty$ since $1-L/q$ is bounded below away
from zero above $2a$, and $v_\pm\lesssim z$ there.
For $J$ use $z^{k-1}/\omega(z)\le z^{k/2-1}$.
The cut $2a$ is fixed under $\partial_*$, so the variational
equation from \eqref{eq:energy} gives
\[
 \partial_*\Theta_\pm(z,m)=\partial_*\Theta_\pm(2a,m)
 \exp\left(\pm\int_{2a}^z\frac{G}{v_\pm}\,\dd z\right).
\]
At the cut $\partial_*=\eps\partial_\eps$ and
$\Theta_\pm=a^2\Omega^2w(1)^2/2$ for the corresponding branch.
Thus $|\partial_*\Theta_\pm(z,m)|\lesssim
a^2\Omega^2\eps^{7/4}(z/a)^{1/4}$ as in Case 1.
Dividing by $v_\pm^3$ and integrating bounds each tail derivative
by $O(\eps^{7/4}/\Omega)$, and evaluation at $z_0$ gives the last
bound in \eqref{eq:local}.

At a zero of $\LL$,
\[
 G(a)P_0=-AH_1-BJ-R_1=-AH_1(1+o(1))
\]
since $H_1\to\infty$. The term $G(a)\partial_*P_0$ in
$\partial_*\LL$ has sign $A$ and magnitude at least a constant
times $K H_1/(1+|\log\eps|)$. The remaining terms are
$O(K\sqrt\eps/\Omega)$, hence negligible. This proves
\eqref{eq:slope} in the second case.

\medskip
Boundary cycles of total multiplicity three require at least
two zeros of $\LL$ counted with multiplicity by \eqref{eq:variation}.
This contradicts \eqref{eq:slope}, since all those crossings are
simple and have the same orientation.
Together with Lemma~\ref{lem:stationary} and the count below the
boundary, this proves Proposition~\ref{prop:flat}.
\qed

\section{Counting on both sides of the separating line}\label{sec:apply}

In the coordinates of \eqref{eq:normal} for a simple real
direction, we now locate all possible nests and apply the
preceding estimates to each. When $c_0>0$
there is only one possible nest, and we defer the count at a
triangle to Sections~\ref{T:sec:normal}--\ref{T:sec:joint}.
When $c_0\le0$ the two sides may require different scales,
but the coefficients of \eqref{eq:normal} are common to both.
By \eqref{eq:scaled} and \eqref{eq:BC},
\[
 BC/\sigma=\beta(2-k)d,\qquad \sgn B=s\sgn\beta .
\]
Thus the sign of $BC$ is the same on both sides, whereas
$B$ changes sign if $\beta\ne0$. We use the first fact for
the joint count and the second to compare stabilities.

\subsection{Square-free leading part}\label{sec:squarefree}
We begin with a bound that lets us pass from the turns in
\eqref{eq:lienard} to limits in the original plane. It will
also apply to the finite well at a double direction.
At scale one, suppose the right turn $n$ is bounded.
By $U(Q)>0$ at $Q=m^k$ we have $|D|/Q=O(1)$, as in
\eqref{eq:smallturn}. Thus $|F(z)|\lesssim z$ and
$\|G\|_\infty=o(1)$ on the turning interval. For either branch let
$V_*(z)=\sup_{m\le w\le z}v_\pm(w)$. Integration of
\eqref{eq:energy} from $m$ gives
\begin{equation}\label{eq:finitebound}
 V_*^2(z)\le C_1 z^2+2\|G\|_\infty z V_*(z),\qquad
 |Y|\le |v|/z+|D|/Q=O(1),
\end{equation}
since $V_*(z)=O(z)$. The force converges uniformly, even if
$m\to0$, by the factor $z$ in its bound.

Suppose now that $d_0=0$, $\rho_0>0$ and $m\to0$ in a
nest about a continued center. The right turn stays away from
zero since it lies beyond that center. By \eqref{eq:energy}
the limiting energy is zero, so the
limiting graphs at positive $q$ are $y=\pm\sqrt{-V(q)/q}$.
They approach $(0,\pm\sqrt{\rho_0})$. For each small
$\delta>0$ the arc through the minimum between the cuts
$q=\delta$ lies in $0<q\le\delta$ and takes every ordinate
between those of the cuts. Passing to a Hausdorff limit and
then letting $\delta\downarrow0$ gives the entire intervening
segment on $x=0$. Compact invariance under $\dot y=\rho_0-y^2$
excludes all further points of that line.

For $c_0>0$ choose the line as in Section~\ref{sec:realthree},
taking a side of the triangle when one exists. The center
and the three saddles persist as the only finite equilibria,
and only the continuation of the center can be surrounded by a
cycle. At scale one $U(n^k)<0$ bounds $n$, so
\eqref{eq:finitebound} applies. If $d_0\ne0$ the left turn
stays away from zero. If $d_0=0$ then $\rho_0>0$ since
there are four simple real critical points. Both turns belong
to the same well since only the enclosed equilibrium lies
between them. By \eqref{eq:finitebound} the integral of $Gv_\pm$
on each branch is $o(1)$. Thus by \eqref{eq:energy} the limiting
turns are on one level in the closure of the well.
A limiting turn at a saddle gives the complete
boundary, including the segment just described if $m\to0$.

For four distinct critical values, Corollary~\ref{cor:generic}
now gives the count. For three values, if the boundary is
attained at the right saddle with $V<0$, the whole closed
disk stays away from the line. For $K=\max(|A|,|B|,|C|)>0$
each limit of $G/K$ is a nonzero combination of $1,q,1/q$
whose disk mean is the function in \eqref{eq:Mflat}.
Thus Lemmas~\ref{lem:flux}, \ref{lem:density}
and \ref{lem:realthree} give the count. If the boundary is
attained at the line, Proposition~\ref{prop:flat} applies.
The remaining possibility for $c_0>0$ is the triangle.

Suppose $c_0<0$. If $d_0=0$ and $\rho_0>0$ the level $H=0$
consists of a line and an ellipse, with a two-saddle loop on
each side. All four equilibria persist and account for all
possible nests. Proposition~\ref{prop:flat} applies separately
to the two wells since $V$ has a simple positive zero on
either side. On each side \eqref{eq:limits} bounds the right
turn, so at $m\to0$ the segment argument following
\eqref{eq:finitebound} gives the whole loop.
If $d_0\ne0$, all possible equilibria on either side stay
away from the line and from infinity. Each occupied side has
an ordinary well or a well splitting from a double root by
$V'''>0$. Corollary~\ref{cor:regular} and
Proposition~\ref{prop:cusp} apply. When $d_0=0$, $\rho_0<0$,
the same conclusion holds because $U(q)<0$ uniformly for all
sufficiently small $q$, using $-AD/q-D^2/q^2\le A^2/4$.
This includes $H=x(y^2+(1-x)^2)$, whose center shares a value
with two complex critical points. The remaining square-free case
has $d_0=\rho_0=0$.

\subsection{A multiple point on the line}\label{sec:multipleline}
We continue with $c_0<0$ and $d_0=\rho_0=0$. Here we must
distinguish a cycle tending to the full boundary through the
origin from one shrinking to the origin itself.
By reflecting $x$ and adjusting time and coordinates we may
take $b_0>0$.
The positive side has the main well of Proposition~\ref{prop:flat}
with $\sigma=1$. In the boundary limit \eqref{eq:limits}
bounds the right turn and \eqref{eq:finitebound} bounds $y$.
The part of a limit on $x=0$ consists only of the origin, by
$\dot y=-y^2$. Thus this limit is the entire homoclinic boundary
at the degenerate equilibrium.

We exclude a second nest on the positive side. If a positive
root $q_e\to0$ of $U$ has negative derivative, then
\[
 b_*q_e+2c_*q_e^2+AD/q_e+2D^2/q_e^2<0 .
\]
It follows that $q_e=O(A^2)$, $|D|/q_e=O(|A|)$ and
$|R|=O(A^2)$. At a corresponding minimum $Q<q_e$,
\eqref{eq:smallturn} gives $|D|/Q=O(|A|)$. The right turn
must stay before the next root, which is $O(A^2)$ in $q$
since $U(K_0 A^2)>0$ at a sufficiently large fixed $K_0$ by these
bounds. Hence $G=A+o(|A|)$ throughout, impossible. Here
$A=0$ is already excluded by the displayed strict inequality.

On the negative side put $S=R_++A^2$. At a left turn,
$b_*<0$, $c_*<0$ imply
\begin{equation}\label{eq:smallside}
 R_-+Q+D^2/Q^2\lesssim S,\qquad S>0 .
\end{equation}
We claim $n^k=O(S)$. Otherwise the branches reach $z_*^k=K_0 S$
for arbitrarily large fixed $K_0$. Up to that point
$|G|\lesssim\sqrt S$ and $F\le z(C_0 S-c_2 z^k)$ with
$c_2>0$ and constants independent of $K_0$ for small enough
parameters. For the first inequality use $|B|K_0S=o(\sqrt S)$
at fixed $K_0$. From \eqref{eq:energy},
$\sup v_\pm\lesssim z_*\sqrt S$. Integration to $z_*$ gives
$\Theta_\pm(z_*)\le z_*^2 S(C_3-c_3 K_0)$ with $c_3>0$,
a contradiction. The sign change of $G$ now yields
\[
 |A|\le |B|n^k+|2-k|\,|D|/Q=o(\sqrt S).
\]
Thus $R>0$, $S\sim R$, $D=O(R^{3/2})$.
Use \eqref{eq:scaled} again with $\sigma=1/R$, where $R$
on the right denotes the old coefficient. The new limits are
\begin{equation}\label{eq:smalllimit}
 \begin{gathered}
 R_{\rm new}=1,\qquad b_*\to-b_0,\qquad c_*\to0,\\
 D_{\rm new}\to D_0,\qquad A_{\rm new},B_{\rm new},C_{\rm new}\to0 .
 \end{gathered}
\end{equation}
The turns are bounded in the new scale. When $D_0=0$ this is
the finite well of a parabolic two-saddle loop, after a fixed
rescaling. Its only possible equilibrium with negative
$U'$ is near the positive root of $1-b_0 q$.
Indeed if $D_{\rm new}\ne0$ the only new positive root
near zero is simple with positive derivative, as seen by
$q=|D_{\rm new}|u$ after multiplying $U$ by $u^2$.
Proposition~\ref{prop:flat} gives at most two cycles and
requires $B_{\rm new}C_{\rm new}>0$ for a pair.
When $D_0\ne0$ there is an ordinary or coalescing well if there
are any cycles, since $V'''>0$, and the same conclusions follow
from Corollary~\ref{cor:regular} and Proposition~\ref{prop:cusp}.
By \eqref{eq:scaled} and \eqref{eq:smallside},
$|D_{\rm new}|/Q_{\rm new}=R_{\rm old}^{-1/2}|D_{\rm old}|/Q_{\rm old}=O(1)$,
so the argument of \eqref{eq:finitebound}
gives $v_\pm=O(z)$ and $Y=O(1)$. Since $q$ is also bounded,
\[
 |x|=R_{\rm old}q=O(R_{\rm old}),\qquad
 |y|=\sqrt{R_{\rm old}}\,|Y|=O(\sqrt{R_{\rm old}}).
\]
Thus the cycles shrink to the original degenerate point.

\subsection{A double direction at infinity}\label{sec:doublewell}
Now $c_0=0$ and we take $b_0>0$. The finite well is on the
negative side. We must also allow a nest on the positive side
whose equilibrium tends to infinity. For the rescaling in
Section~\ref{sec:btlower} we include the case where the
negative-side minimum and maximum have already coalesced
at the base, even though then there is no center.
Existence of the well or its coalescence implies $\rho_0>0$,
since at the base the well equation on this side is
$\rho_0-b_0q-d_0^2/q^2=0$.

For $d_0=0$ the base has a parabolic two-saddle loop.
In the original scale, for $d\ne0$ there is a simple root
with positive derivative at $q\sim |d|/\sqrt{\rho_0}$
on either side, by $q=|d|u$ in $u^2 U(q)=0$.
These are all the roots approaching zero since at such
a root $\rho_0+o(1)=d^2/q^2+O(|\alpha d|/q)$.
Use zero as the corresponding endpoint for $d=0$.
For $d_0\ne0$ all roots stay away from zero.

On the negative side the finite well is the one in
Proposition~\ref{prop:flat} for $d_0=0$ and is ordinary
or coalescing for $d_0\ne0$. Any additional positive root
tending to infinity on that side requires $c>0$ and has
positive derivative, as is seen by dividing $U$ by $q^2$
and using $1/q$. Thus it cannot be surrounded by a cycle.
The left turn of the finite nest stays between its left
endpoint and its equilibrium. The proof of Proposition~\ref{prop:flat},
Corollary~\ref{cor:regular} or Proposition~\ref{prop:cusp} bounds
the right turn in each case. For $d_0=0$ the argument following
\eqref{eq:finitebound} therefore recovers the entire segment
of the parabolic loop when $m\to0$.

On the positive side the left endpoint $q_a$ in the original
scale is the small root or zero just described if $d_0=0$.
Otherwise it is the unique finite root, simple with positive
derivative by strict increase of the limiting $U$.
There is a further root
with negative derivative precisely when $c<0$, and it is
asymptotic to $b_0/|c|$. Take $\sigma=-c$ in this case. For a
cycle on this side, $Q>\sigma q_a$. Since $|d|/q_a$
is bounded for $d\ne0$, we obtain
\[
 |A|+|C|/Q=o(\sqrt{\sigma}),\qquad
 |AD|/Q+D^2/Q^2=O(\sigma).
\]
Although $B=\beta/\sqrt{\sigma}$ has no prescribed bound,
a cycle implies $B\to0$. Otherwise reverse time and velocity
in \eqref{eq:lienard} if needed so $B\ge b_2>0$. Put
$\epsilon_0=|A|+|C|/Q$. A negative contribution in
\eqref{eq:energy} requires $q<\epsilon_0/B$. Up to this
point $|G|\le2\epsilon_0$ and the speeds are bounded by the
energy equation. The negative contribution is therefore $o(1)$.
But $Q<\epsilon_0/B\to0$ and $n^k>q_e$, where the scaled
equilibrium abscissa $q_e$ tends to $b_0$. Thus the increasing
branch traverses any fixed $[q_1,q_2]\subset(0,b_0)$ with
$q_1<q_2$. Its length in $z$ tends to $\sqrt{q_2}-\sqrt{q_1}>0$.
Here $F>0$ and $v_+'=F/v_++G\ge G\ge c_2>0$ uniformly.
Hence $v_+(z)\ge c_2(z-q_1^{1/k})$ on this interval and the
integral of $Gv_+$ stays bounded away from zero, a contradiction.
Proposition~\ref{prop:flat} now applies. Since $q_e<n^k=O(1)$
and $q_e\to b_0>0$, we get $\max x\asymp1/\sigma$.
In the original scale the minimum abscissa need not tend to
infinity.

\medskip
\noindent\textbf{Joint count for both sides.}
We now combine Sections~\ref{sec:squarefree}--\ref{sec:doublewell}
for $c_0\le0$, including the coalescence without a center at
$c_0=0$ considered above. On each side $s$ there is at most
one occupied nest. Write $N_s$ for its count with multiplicity,
zero if the side is empty. In the scale of that side the
estimates give $N_s\le2$ and $N_s=2$ requires $BC>0$.
When $BC>0$, the sign change in \eqref{eq:energy} gives a
simple positive root of $Bq^2+Aq+C$. The other root is also
positive since $C/B>0$. Two occupied sides would instead
require $BC<0$ by \eqref{eq:BC}. Since $BC/\sigma$ is common
to both sides, we obtain
\begin{equation}\label{eq:joint}
 N_s=2\ \Longrightarrow\ N_{-s}=0,\qquad N_++N_-\le2 .
\end{equation}

By \eqref{eq:scaled}--\eqref{eq:lienard}, $xG(z)/\sqrt{\sigma}$
is the same polynomial $P(x)=\beta x^2+\alpha x+(2-k)d$ on both
sides. Figure~\ref{fig:roots} shows the incompatible conditions
on its roots in the proof of \eqref{eq:joint}. In both cases
$\beta\ne0$ and the product of the roots is
$P(0)/\beta=BC/(\sigma\beta^2)$. If $N_-=2$, both roots must
be negative.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper plot]
  \begin{scope}
    \node at (7,22) {$N_+=2\ \Longrightarrow\ BC>0$};
    \draw[axis] (-23,0) -- (38,0) node[right] {$x$};
    \draw[axis] (0,-10) -- (0,16.5);
    \node[below left] at (0,0) {$0$};
    \draw[blue curve] (-5,15.36) .. controls (9,-12.864) and (23,-12.864) .. (37,15.36);
    \node[open mark=PlotBlue] at (5,0) {};
    \node[open mark=PlotBlue] at (27,0) {};
    \node[solid mark=PlotRust] at (0,6.48) {};
    \node[PlotRust,left] at (-1,6.48) {$P(0)/\beta>0$};
  \end{scope}
  \begin{scope}[shift={(80,0)}]
    \node at (0,22) {$N_->0,\ N_+>0\ \Longrightarrow\ BC<0$};
    \draw[axis] (-28,0) -- (28,0) node[right] {$x$};
    \draw[axis] (0,-10) -- (0,16.5);
    \node[above left] at (0,0) {$0$};
    \draw[blue curve] (-18,15.36) .. controls (-4,-12.864) and (10,-12.864) .. (24,15.36);
    \node[open mark=PlotBlue] at (-8,0) {};
    \node[open mark=PlotBlue] at (14,0) {};
    \node[solid mark=PlotRust] at (0,-5.376) {};
    \node[PlotRust,left] at (-3,-9.5) {$P(0)/\beta<0$};
  \end{scope}
\end{tikzpicture}
\caption{Necessary root signs for $c_0\le0$, illustrated on graphs of $P/\beta$.}
\label{fig:roots}
\end{figure}

\subsection{Stability in disjoint nests}\label{sec:disjoint}
If both sides are occupied, each has one simple cycle by
\eqref{eq:joint}. To decide which attracts we determine the
sign of the trace $G(q_e^{1/k})$ at each equilibrium $q=q_e$.

We first give the observation about averages in the form also
needed in Section~\ref{sec:bt}. Consider a sequence of smooth
fields converging to a Hamiltonian field near a nondegenerate
center $E$, with continued equilibria $E_j$. Take observables
$p_j\to p$ and positive densities $\mu_j\to 1$ smoothly.
Suppose that the disk average of $p$ has negative derivative
in increasing energy at the center. For cycles shrinking to $E$
we then have, eventually,
\begin{equation}\label{eq:centersign}
 \frac{\int_{\mathrm{disk}}\mu_jp_j}{\int_{\mathrm{disk}}\mu_j}
       <p_j(E_j).
\end{equation}
Indeed on a line through $E_j$ take the quotient of the two
integrals on the region closed by a full turn and the radial
segment, as a function of signed initial radius. Both integrals
are divisible by the squared radius as in Lemma~\ref{lem:flux}.
The quotient extends smoothly, has value $p_j(E_j)$ at zero
and has negative second derivative near zero, by convergence
and the positive quadratic term of the limiting energy.
The two positions of the same cycle have opposite signs and
equal quotients. Strict concavity proves \eqref{eq:centersign}.
A positive derivative gives the reversed inequality.

Suppose both sides are occupied. We claim that on either
side the disk average $\xi_*$ of $q$ in the $(z,v)$
plane satisfies
\begin{equation}\label{eq:qsign}
 \xi_*<q_e,\qquad q_e=\text{equilibrium value of }q .
\end{equation}
In every well of Corollary~\ref{cor:regular} or
Proposition~\ref{prop:flat} we use its own scale. The limiting
average $\xi$ decreases strictly by Lemma~\ref{lem:rational}
or the two-saddle case of Lemma~\ref{lem:realthree}.
At regular and boundary levels the actual average tends to
this value by the energy estimate of Corollary~\ref{cor:regular}
or by \eqref{eq:limits} and \eqref{eq:oneside}. At the center
$\xi'(0)<0$ in energy measured from the minimum, so
\eqref{eq:centersign} gives the strict inequality.
In a coalescing well use
\eqref{eq:scusp} and the observable $(q-q_c)/\eps$, which tends
smoothly to $2\sqrt{p_*}\,X$. Its limiting area average is strictly
decreasing with negative derivative at the center by
Lemma~\ref{lem:btmoment} and its proof. The change of coordinates
has constant Jacobian, so the same argument gives \eqref{eq:qsign}.

By Jensen's inequality the average $\eta_*$ of $1/q$ satisfies
$\eta_*>1/q_e$. Subtracting the zero area average of $G$ gives
\[
 G(q_e^{1/k})=B(q_e-\xi_*)+C(1/q_e-\eta_*) .
\]
Since $BC<0$, this trace has the sign of $B=s\beta/\sqrt\sigma$.
The trace test of Section~\ref{sec:orbitgeometry}
therefore gives opposite stabilities.

\subsection{The part of a distant cycle at finite distance}\label{sec:trace}
For a double direction we estimated the maximum abscissa of
an escaping cycle in Section~\ref{sec:doublewell}. To distinguish
the limits in Theorem~\ref{thm:positions} we also need the
minimum before rescaling. We use the normalization
\eqref{eq:normal} fixed in Section~\ref{sec:simultaneous}, with
$c_0=0$, $b_0,\rho_0>0$. The endpoint $u_*$ is zero for
$d_0=0$ and otherwise satisfies
$\rho_0+b_0u_*-d_0^2/u_*^2=0$, $u_*>0$.
Section~\ref{sec:realize} proves simultaneous realization.

Figure~\ref{fig:escape} illustrates the role of
$u=\lim\min_\Gamma x$ when $b_0=\rho_0=1$ and $d_0=0$. By Theorem~\ref{thm:positions}
two cycles of the same field can approach the same outer curve
in \eqref{eq:remotelevels} along one smooth arc, with $u=0$ and
$u=2$, respectively.
Every bounded sequence of points on either cycle tends to the
origin after rescaling. Before rescaling the finite accumulation
set for $u=0$ contains a vertical segment. For $u=2$ we obtain
$y^2=1+x/2-4/x$, $x\ge2$, by \eqref{eq:remotegraph}. The right
panel shows both sets up to $x=4$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper plot]
  \begin{scope}
    \node at (24,26) {Common scaled limit};
    \draw[axis] (-5,0) -- (53,0) node[right] {$q$};
    \draw[axis] (0,-19) -- (0,18) node[above] {$Y$};
    \draw[draw=PlotInk,line width=1.05pt] (22.5,0) ellipse [x radius=22.5mm,y radius=12.99038mm];
    \node at (22.5,5.2) {$Y^2=q/2-q^2/3$};
    \node at (22.5,-5.2) {$q=\sigma x,\ Y=\sqrt{\sigma}\,y$};
    \node[solid mark=black] at (0,0) {};
    \node[below left] at (0,0) {$0$};
    \node[below right] at (45,0) {$3/2$};
  \end{scope}
  \begin{scope}[shift={(76,0)}]
    \node at (21,26) {Finite accumulation sets};
    \draw[axis] (-5,0) -- (49,0) node[right] {$x$};
    \draw[axis] (0,-20) -- (0,20) node[above] {$y$};
    \draw[tick] (-.9,10) -- (0,10);
    \draw[tick] (-.9,-10) -- (0,-10);
    \node[left] at (-1,10) {$1$};
    \node[left] at (-1,-10) {$-1$};
    \node[below left] at (0,0) {$0$};
    \node[below left] at (20,0) {$2$};
    \draw[tick] (40,0) -- (40,-1) node[below] {$4$};
    \begin{scope}[x=10mm,y=10mm]
      \foreach \sign in {1,-1}{
        \begin{scope}[yscale=\sign]
          \draw[rust curve] \ZeroMinimum;
          \draw[blue curve,dash pattern=on 4pt off 1.7pt,dash phase=2pt] \PositiveMinimum;
        \end{scope}
      }
      \draw[rust curve,line width=1.6pt] (0,1) -- (0,-1);
      \node[solid mark=PlotRust] at (0,1) {};
      \node[solid mark=PlotRust] at (0,-1) {};
    \end{scope}
    \node[PlotRust] at (14,18) {$u=0$};
    \node[PlotBlue] at (32,5.2) {$u=2$};
  \end{scope}
\end{tikzpicture}
\caption{Two finite accumulation sets at a double direction.}
\label{fig:escape}
\end{figure}

\begin{proposition}\label{prop:double}
For an escaping cycle we have $c<0$ eventually. With $\sigma=-c$,
$q=\sigma x$, $Y=\sqrt{\sigma}y$, the scaled limits, after
subselection, are
\begin{align}
 &(b_0,0),\quad
 \{qY^2-b_0 q^2/2+q^3/3=h,\ q>0\},
          \quad -b_0^3/6<h<0,\notag\\
 &\{Y^2=b_0 q/2-q^2/3,\ 0\le q\le 3b_0/2\} .
 \label{eq:remotelevels}
\end{align}
For the last limit record also $u=\lim\min_\Gamma x$
in $[u_*,\infty]$. Escape is uniform for the first two types
and for $u=\infty$. For $u<\infty$ the finite accumulation set
is as follows. Write $V_+(x)=-b_0x^2/2-\rho_0x-d_0^2/x$ for
$x>0$. If $u>0$, it is
\begin{equation}\label{eq:remotegraph}
 x\ge u,\qquad
 x(y+d_0/x)^2=V_+(u)-V_+(x).
\end{equation}
If $u=0$, it consists of $y^2=\rho_0+b_0x/2$ for $x>0$
together with the segment $x=0$, $|y|\le\sqrt{\rho_0}$.
\end{proposition}
\begin{proof}
By the positive-side analysis of Section~\ref{sec:doublewell},
whether $d_0$ vanishes or not, we have
\[
 Q/\sigma>q_a,\qquad q_a\to u_*,\qquad
 |D|/Q=O(\sqrt{\sigma}),\qquad B\to0 .
\]
Here $q_a$ is the original positive endpoint, taken to be
zero when $d=0$. Hence
\[
 |F(z)|\lesssim z(\sigma+z^k),\qquad
 |G(z)|\lesssim\sqrt{\sigma}+z^k
\]
on the bounded turning interval in scaled variables. Integrate
\eqref{eq:energy} from $m$ up to $z$, taking a supremum of the
speed on that interval. The resulting quadratic inequality gives
$v_\pm\lesssim z\sqrt{\sigma+z^k}$. Hence
$|Y|\lesssim\sqrt{\sigma+q}$ and $|y|\lesssim\sqrt{1+x}$.
Now \eqref{eq:limits} gives \eqref{eq:remotelevels} for $q>0$,
and the bound on $Y$ gives the sole possible point at $q=0$.
For the outer limit we pass to a further subsequence on which
$\min_\Gamma x=Q/\sigma\to u\in[u_*,\infty]$. The bound on $y$
gives a bounded point on the cycle whenever the minimum stays
bounded.

For $0<u<\infty$ use \eqref{eq:energy} with scale one on
bounded intervals in $x$ starting from the minimum. The damping
tends uniformly to zero and the limiting energy is $V_+(u)$.
Since the right turn tends to infinity, the two branches give
exactly \eqref{eq:remotegraph}. For $u=0$ the bound on $y$
and $|d|/x=O(1)$ allow the same integration from the moving
minimum. The force converges uniformly up to that endpoint,
as it has a factor $z$, and the initial limiting energy is zero.
This gives the asserted two branches for positive $x$.
On $x=0$ the connecting part contains the intervening segment
by continuity from the minimum along both branches. More
explicitly, one may first intersect the two branches with
$x=\delta>0$ and then let $\delta$ decrease to zero. No larger
set on the line is possible because every finite limiting
trajectory on it stays bounded in both time directions by
$|y|\lesssim\sqrt{1+x}$, and satisfies $\dot y=\rho_0-y^2$.
\end{proof}

\section{A triple direction at infinity}\label{sec:bt}

It remains to consider the nontriangular case in which $H_3$
has no simple real factor. Then $H_3$ is a cube of a linear
form up to a constant. Normalizing the quadratic part at the
center gives the Bogdanov--Takens Hamiltonian
$x^2/2+y^2/2-y^3/3$, up to affine and time changes.
We use the two finite equilibria to distinguish bounded cycles
from escaping ones. For each nest we derive a bound of two and
retain the restrictions on the coefficients needed to count
both nests together in Section~\ref{sec:btjoint}.

\subsection{Coefficient restrictions from the finite nest}\label{sec:btfinite}
Every nearby field can be written
\begin{equation}\label{eq:BT}
 \dot x=y^2-y+x(a+by+cx),\qquad
 \dot y=x(1+dx+ey),\qquad (a,b,c,d,e)\to0 .
\end{equation}
Indeed first place the continued equilibria at $(0,0),(0,1)$.
On $x=0$ the two components are multiples of $y(y-1)$.
A shear of $y$ by $x$ makes the second multiple zero, and
rescalings normalize the two coefficients of $y(y-1)$ and $x$.
These operations are nonsingular near the base. A cycle meeting
$x=0$ has two crossings with opposite signs of $\dot x=y(y-1)$.
Exactly one of $0,1$ lies between the crossing ordinates.
By Section~\ref{sec:orbitgeometry} the enclosed equilibrium
cannot be the saddle $(0,1)$, so it is $(0,0)$. One crossing
has $0<y<1$. Every other cycle lies entirely on one side.

For a cycle meeting the line, start at the crossing $(0,y_0)$ with
$0<y_0<1$ and follow both half-orbits to the next intersections
with $x=0$. On compact subintervals this is regular. For
$y_0\to0$ it follows in polar coordinates about the equilibrium.
For $y_0\to1$ the downward ray lies strictly in the sector between
the two inner separatrices at the saddle. In straightened
coordinates the two arcs leave a fixed saddle box through points
tending to the corresponding outgoing and incoming separatrices.
Their continuations reach the negative ray transversely near
$y=-1/2$. Thus the entire cycle stays bounded and tends to the
center, a regular oval or the homoclinic loop.

Put $\lambda=2c+e$. On a fixed neighborhood of this disk take
\begin{equation}\label{eq:BTflux}
 \mu=\exp\left(-\lambda\int_0^y\frac{\dd t}{1+et}\right),
 \qquad
 \mu^{-1}\Div(\mu X)=a+by-\frac{\lambda d\,x^2}{1+ey}.
\end{equation}
If $a=b=\lambda d=0$ the weighted field is Hamiltonian there
and these cycles are not isolated. Otherwise normalize by
$K_f=\max(|a|,|b|,|\lambda d|)$. The base is equivalent to
\eqref{eq:btpotential} by $z=1-2y$, $v=-2\sqrt 2\,x$ and
time $t/\sqrt 2$. Hence Lemma~\ref{lem:btmoment} applies to
the normalized limits in \eqref{eq:BTflux}. In particular
\begin{equation}\label{eq:finite}
 \begin{aligned}
 \text{one or more finite cycles}&\ \Longrightarrow\
              |a|\lesssim |b|+|\lambda d|,\\
 \text{two finite cycles}&\ \Longrightarrow\
              |a|+|b|\lesssim|\lambda d|.
 \end{aligned}
\end{equation}
The first inequality follows also by integrating
\eqref{eq:BTflux}. For the second, if the normalized last
coefficient tended to zero the limiting test would involve
only $1,z$, giving at most one cycle.

\subsection{The reciprocal chart}
We turn to cycles disjoint from $x=0$ and first take $x>0$.
Interchanging $x$ with $-x$ and reversing time preserves
\eqref{eq:BT}, so the other side is covered as well. In the variables $u=y/x$, $z=1/x$ put
\begin{equation}\label{eq:slopepolys}
\begin{gathered}
 P=1+u^2-au,\qquad C=u^2+bu+c,\qquad D=d+eu,\\
 R=C+(u-a)D,\qquad N=uC-D=uR-PD,\\
 J(0)=1,\qquad J'/J=(u-a)/P,\qquad Z=z/J .
\end{gathered}
\end{equation}
Here $P>0$ on the real line. After multiplying the vector field
by $z/(P J)>0$ we get
\begin{equation}\label{eq:project}
 u'=Z-F(u),\qquad Z'=-Zg(u),\qquad
 F=\frac N{P J},\qquad g=\frac R{P^2 J}.
\end{equation}
Indeed $\dot u=P-N/z$, $\dot z=-C-(a-u)z$.
This change uses the slope about a finite equilibrium as in the
generalized Li\'enard reductions of \cite[\S5]{Zeg}.

\begin{lemma}\label{lem:remote}
A cycle on $x>0$ requires two simple real roots $h-L<h+L$
of $R$, both tending to zero. It surrounds the equilibrium at
$h+L$. On all such cycles $u\to0$ and $Z\to0$ uniformly.
There cannot be cycles on both $x>0$ and $x<0$ avoiding the line.
\end{lemma}
\begin{proof}
At a minimum of $u$ we have $Z=F>0$ and
$u''=-Zg>0$. The maximum has the opposite sign of $g$.
Consequently the minimum is between the two roots and the
maximum is to their right. For each intermediate $u$, the
line $u=\text{constant}$ has opposite crossing directions at
the two heights, one below and one above $F(u)$.
There are only two crossings since $Z-F$ is increasing in $Z$.
In particular $F>0$ over the projection of the cycle, and
the positive determinant equilibrium is the one at $h+L$.

The roots tend to zero since
\[
 R=(1+e)u^2+(b+d-ae)u+c-ad .
\]
On the upper branch $Z>F$ the height increases up to $h+L$
and then decreases. The lower branch has the reverse monotonicity,
so the upper height at $h+L$ is the largest. On the interval
between the minimum and $h+L$, let $M_0=\max F$. Because
$\dd Z/\dd u=-Zg/(Z-F)$,
\[
 (Z-M_0)_+^2\big|_{h+L}
 \le 2 Z_{\max}\int_{h-L}^{h+L}|g|\,\dd u .
\]
Both $M_0$ and the integral tend to zero. Thus $Z_{\max}\to0$.
The projection cannot reach any fixed small positive $u_0$,
since there $F(u_0)\to u_0^3/(1+u_0^2)^{3/2}>0$.
This proves uniform escape.

By Section~\ref{sec:orbitgeometry}, the equilibrium enclosed by
each proposed cycle has no real eigendirection; the enclosed
equilibria on the two sides are distinct from the origin and
from each other. A quadratic field has at most two equilibria with
nonreal eigenvalues. Along a line through two such points
the normal velocity is a quadratic with two simple roots,
so its derivatives there have opposite signs. At either point
the sign measured with a consistently oriented tangent and
normal is independent of the line, since there is no real
eigendirection. Three points would give three pairwise opposite
signs. The equilibrium at $(0,0)$ already has nonreal eigenvalues,
so at most one further nest is possible.
\end{proof}

\subsection{The coefficients after centering the two roots}
In the presence of a distant cycle put $u=h+Ls$, $Z=L^3 w$,
and divide the vector field in these variables by $L^2$.
Denote $F(h+Ls)/L^3$ by $\mathcal F(s)$ and $g(h+Ls)/L^2$
by $\mathcal G(s)$. Then
\begin{equation}\label{eq:scaledproject}
 \begin{gathered}
 s'=w-\mathcal F(s),\qquad w'=-w\mathcal G(s),\\
 \mathcal G(s)=(s^2-1)M(s),\qquad
 M=\frac{1+e}{P^2J}\Big|_{u=h+Ls}.
 \end{gathered}
\end{equation}
Here $M\to1$ smoothly on fixed intervals and uniformly over
the projection of every cycle by Lemma~\ref{lem:remote}.
Write $F_0=\mathcal F(1)>0$ and
$V(s)=\int_1^s\mathcal G(t)\,\dd t$. At $u=h+Ls$ we have
$F'(u)=L^2\mathcal F'(s)$ and $g(u)=L^2\mathcal G(s)$.
Thus on each inverse branch of $V$ the derivative of $\mathcal F$
with respect to $V$ is $\mathcal F'(s)/\mathcal G(s)=F'(u)/g(u)$.
Polynomial division gives
\begin{align}
 \frac{F'}g&=\frac{P N'-(P'+u-a)N}{R}
    =\kappa_0+\alpha_0 u+\frac{\beta_0 u+\gamma_0}{R},
       \label{eq:divide}\\
 \frac{\mathcal F'}{\mathcal G}
   &=\kappa+\alpha s+\frac{\beta s+\gamma}{s^2-1},\label{eq:fratio}\\
 \kappa&=\kappa_0+\alpha_0 h\to3,\quad
 \alpha=\alpha_0 L,\quad
 \beta=\frac{\beta_0}{(1+e)L},\quad
 \gamma=\frac{\beta_0 h+\gamma_0}{(1+e)L^2} .\label{eq:scaledcoeff}
\end{align}
Multiplying by $\mathcal G$ first, we obtain the identity
\begin{equation}\label{eq:regularquotient}
 \mathcal F'-\kappa\mathcal G
   =M(s)\bigl[\alpha s(s^2-1)+\beta s+\gamma\bigr],
\end{equation}
valid also at $s=\pm1$.
For use in comparing the two nests, the original coefficients
satisfy
\begin{equation}\label{eq:jetBT}
 \alpha_0=-\frac{a+b}{1+e},\qquad
 (\beta_0,\gamma_0)=(-b,-\lambda)+o(|a|+|b|+|\lambda|).
\end{equation}
Indeed the numerator in \eqref{eq:divide} equals
$R+P N'-P'N-PC$. The last three terms together are
\[
 -(a+b)u^3+(2-2c+e)u^2+(ac+b+2d)u-ad-e .
\]
The two remainder coefficients vanish identically for
$a=b=\lambda=0$. Their first derivatives at the base therefore
give the indicated error also when these three coefficients
are much smaller than $c,d$. In particular $\alpha=o(L)$ and
$L\beta=o(1)$.

\subsection{A necessary condition and a size bound}
Since $L\to0$, the estimate $u\to0$ alone gives no uniform
bound on the rescaled slope $s$. We bound its range in terms
of the coefficients of \eqref{eq:fratio} and obtain a necessary
condition on the same coefficients for a distant cycle.

\begin{lemma}\label{lem:balance}
On a sequence with a distant cycle of maximum $s=n$ we have
\begin{equation}\label{eq:balance}
 |\gamma|\lesssim|\beta|+|\alpha|,\qquad n=O(1+|\beta|).
\end{equation}
If $\beta\ne0$ and $\alpha=o(|\beta|)$, then eventually
\begin{equation}\label{eq:mstar}
 1/3<-\gamma/\beta<1 .
\end{equation}
\end{lemma}
\begin{proof}
\textbf{Step 1. Equal values on two branches.}
We first show there are $-1<l<1<r$ such that
\begin{equation}\label{eq:equal}
 V(l)=V(r),\qquad \mathcal F(l)=\mathcal F(r).
\end{equation}
Indeed in $y=\log w$ and reversed time the system is
$s'=\mathcal F(s)-\e^y$, $y'=\mathcal G(s)$.
The two arcs on either side of $s=1$ give positive functions
$v_l(y),v_r(y)$ of $y$ equal to $V(s)$, both zero at the same
two endpoints. They solve
\[
 \frac{\dd v_i}{\dd y}=\mathcal F_i(v_i)-\e^y ,
\]
where $\mathcal F_i$ is evaluated on the corresponding inverse
branch of $V$. Since $\mathcal G\to s^2-1$ on $[-1,3]$,
we have $V(3)>V(-1)$ eventually. Thus the right inverse up to
$V(-1)$ takes values in $[1,3)$, independently of $n$. The difference
$v_r-v_l$ satisfies a linear equation with forcing
$\mathcal F_r(v_l)-\mathcal F_l(v_l)$ and coefficient the
divided difference of $\mathcal F_r$ at $v_r,v_l$. This coefficient
is integrable up to the endpoints since both functions vanish
linearly there by transversality and the inverse derivative at
zero is $O(v^{-1/2})$. A strict constant sign of the forcing is impossible
by the integrating factor. This proves \eqref{eq:equal}.

By both equalities in \eqref{eq:equal} and the regular
identity \eqref{eq:regularquotient},
\[
 0=\int_l^r(\mathcal F'-\kappa\mathcal G)\,\dd s
   =\int_l^r M(s)\bigl[\alpha s(s^2-1)+\beta s+\gamma\bigr]\,\dd s .
\]
Hence
\begin{equation}\label{eq:avg}
 0=\gamma+\beta\langle s\rangle+
         \alpha\langle s(s^2-1)\rangle ,
\end{equation}
where the brackets denote the average with weight $M$ on $[l,r]$.
This proves the first bound of \eqref{eq:balance}.
For turns of the limiting cubic potential,
$(l+r)/2$ is between $1/2$ and $1$, strictly less than one
except at the minimum. Away from the minimum this proves
\eqref{eq:mstar} by compactness. For coalescing turns set
$t=(r-l)/2$. The identity $\int_l^r(s^2-1)M=0$ gives
$1-\langle s\rangle=\tfrac12\langle(s-1)^2\rangle\asymp t^2$.
Also $\langle s(s^2-1)\rangle=\langle(s-1)(s^2-1)\rangle=O(t^2)$.
Thus \eqref{eq:mstar} is strict even for these turns.

\textbf{Step 2. The extent of the cycle.}
Write $B_0=1+|\beta|$. On $[-1,1]$ we have
$\mathcal F=F_0+O(B_0)$ by \eqref{eq:regularquotient}.
On $1\le s\le n$, $|\alpha|s=o(1)$ by Lemma~\ref{lem:remote}.
Integrating \eqref{eq:regularquotient} gives
\begin{equation}\label{eq:cubicgrowth}
 \mathcal F(s)\ge F_0+c_1 s^3-C_1 B_0^3
\end{equation}
for positive constants $c_1,C_1$, by absorbing $O(B_0s^2)$.
As in Lemma~\ref{lem:remote},
$(w_{\max}-\max_{[-1,1]}\mathcal F)_+^2
 \le 2w_{\max}\int_{-1}^1|\mathcal G|\,\dd s$.
Consequently
\begin{equation}\label{eq:wmax}
 w_{\max}\le F_0+C_2(B_0+\sqrt{F_0}) .
\end{equation}
At the right turn $w(n)=\mathcal F(n)$, so
$n^3\lesssim B_0^3+\sqrt{F_0}$ by \eqref{eq:cubicgrowth}--\eqref{eq:wmax}.
Thus $n=O(B_0)$ if $F_0=O(B_0^6)$.
Otherwise take $F_0/B_0^6\to\infty$. On the right upper branch
$w\ge\mathcal F\ge F_0/2$, $w-\mathcal F\lesssim\sqrt{F_0}$.
Hence $-\dd w/\dd s\gtrsim\sqrt{F_0}\,\mathcal G$.
The total drop is $O(\sqrt{F_0})$ by
\eqref{eq:cubicgrowth}--\eqref{eq:wmax}, so
$\int_1^n\mathcal G=O(1)$ and $n$ stays bounded.
\end{proof}

\subsection{Uniqueness by monotonicity on the two branches}\label{sec:btmonotone}
If $\beta\ne0$ and $\alpha=o(|\beta|)$ there is at most one
distant cycle. To see this, take the largest of any proposed
finite collection and put $m_*=-\gamma/\beta$.
By \eqref{eq:mstar}, for $-1<s\le n$, $s\ne1$,
\[
 \left(\frac{\mathcal F'}{\mathcal G}\right)'
   =\alpha-\beta\frac{(s-m_*)^2+1-m_*^2}{(s^2-1)^2}.
\]
The fraction is bounded below by $c/(1+n)^2$ for an absolute
$c>0$. For $s\ge0$ the numerator is at least $(s-1)^2$,
and for $-1<s<0$ it is at least one. Moreover
\[
 \frac{|\alpha|(1+n)^2}{|\beta|}
 \lesssim \frac{|\alpha|}{|\beta|}+|\alpha\beta|\longrightarrow0
\]
by Lemma~\ref{lem:balance} and \eqref{eq:scaledcoeff}.
Hence the derivative has the same strict sign on both sides of $s=1$.

The quotient in \eqref{eq:fratio} can have a pole at $s=1$.
Monotonicity on each side then gives no comparison across the
pole. In the notation of Zegeling, \cite[Lemma 1(iii), p.~75]{Zeg93}
requires $f(0)(f/g)'(x)<0$ for $x\ne0$, whereas
\cite[Theorem 5.1(iii)]{Zeg} states monotonicity of $f/g$ on
the whole interval. For the history of the uniqueness problem
see Zhang \cite{Zhang}. We use the two branches of
Lemma~\ref{lem:balance} separately and compute the sign of the
log multiplier in \eqref{eq:chord}--\eqref{eq:btmult}.

\begin{lemma}\label{lem:chord}
Let $v'=f(v)-\psi(y)$ on $a<y<b$, with $v(a)=v(b)=0$,
$v>0$ in between, finite nonzero endpoint derivatives and
$\psi'>0$. Assume $f$ is continuous up to zero and smooth
elsewhere on the range, with $f'=O(1/\sqrt v)$ at zero.
Define $c_0$ by
\[
    f(0)=
       \frac{\int_a^b \e^{-c_0 y}\psi(y)\,\dd y}
            {\int_a^b \e^{-c_0 y}\,\dd y}.
\]
If $f'$ is strictly increasing, then
$\int_a^b f'(v(y))\,\dd y>c_0(b-a)$.
If $f'$ is strictly decreasing, the inequality is reversed.
\end{lemma}

\begin{proof}
The solution has a unique maximum $T$ because at each
stationary point $v''=-\psi'<0$. For $0\le t<T$ let
$a(t),b(t)$ be the two points with $v=t$ and put
$W(t)=b(t)-a(t)$. Define $M(t,c)$ to be the mean of $\psi$
with weight $\e^{-cy}$ on this interval. There is a unique
$c(t)$ with $M(t,c(t))=f(t)$. Indeed $f(t)$ lies strictly
between the endpoint values of $\psi$ by the signs of $v'$.
The weighted mean decreases strictly between these values
as $c$ runs from $-\infty$ to $+\infty$, since
\[
       \partial_c M=-\Cov_c(y,\psi(y))<0 .
\]
Thus $c(0)=c_0$ and $c$ is continuous at zero.
Integrating the derivative of $\e^{-c(t)y}(v-t)$ gives
\[
 \int_{a(t)}^{b(t)}\e^{-c(t)y}
           \{f(v)-f(t)-c(t)(v-t)\}\,\dd y=0 .
\]
Consequently $c(t)$ is an average of secant slopes. For
strictly increasing $f'$ it exceeds $f'(t)$ for $t>0$,
and for strictly decreasing $f'$ it is smaller. In either
case $c(t)\to f'(T)$ as $t\uparrow T$.

Write $A(t)=\Cov_{c(t)}(y,\psi(y))$ on the moving interval
and let $l=f(t)-\psi(a(t))$, $r=\psi(b(t))-f(t)$, both
positive. We have $a'=1/l$ and $b'=-1/r$, so at $c=c(t)$
\[
         \partial_t M=
        \frac{\e^{-c a(t)}-\e^{-c b(t)}}
             {\int_{a(t)}^{b(t)}\e^{-cy}\,\dd y}=c .
\]
Differentiating $M(t,c(t))=f(t)$ gives
$f'(t)=c(t)-A(t)c'(t)$. In particular $c'$ has the same
strict sign as $c-f'$. Furthermore
\[
 0<A(t)< W(t)\frac{lr}{l+r}.
\]
Indeed in the covariance subtract $a(t)$ from $y$ and
$f(t)$ from $\psi$. Keeping only the positive part gives
a strict upper bound of $W(t)$ times the mean positive
part of $x=\psi-f(t)$. Its mean positive part is at most
$lr/(l+r)$ since $x$ has mean zero and $x_+\le r(x+l)/(l+r)$
on $[-l,r]$.
Thus $W+A W'>0$. We obtain the exact formula
\begin{equation}\label{eq:chord}
 \int_a^b f'(v(y))\,\dd y-c_0(b-a)
    =\int_0^T c'(t)\big(W(t)+A(t)W'(t)\big)\,\dd t .
\end{equation}
Here the $W$ term follows by integrating $c(v)-c_0$ in the
opposite order, and $-W'$ is the density of the image of
$\dd y$ under $v$. These integrations are justified since
$c$ is bounded and monotone and $0<-A W'<W$. This proves
both signs.
\end{proof}

In \eqref{eq:scaledproject} set $y=\log w$. Apply
Lemma~\ref{lem:chord} to both branches of $v=V(s)$ with
$\psi(y)=\e^y$, $f=\mathcal F_l,\mathcal F_r$ as in the
proof of Lemma~\ref{lem:balance}, Step 1. Both branches have
the same crossing ordinates $a,b$ in $y$ and
$\mathcal F_l(0)=\mathcal F_r(0)=F_0$, hence the same $c_0$.
The endpoint slopes are nonzero since the two crossings
at $s=1$ are transverse. The inverse branches have at most
an inverse square root singularity in the derivative at
$v=0$. The derivatives of the two functions $f$ are
$\mathcal F'/\mathcal G$ on the respective inverse branches.
For $\beta>0$ the left derivative is strictly increasing
in $v$, the right strictly decreasing. For $\beta<0$ both
signs reverse. In forward time $\dot y=-\mathcal G(s)$,
so $y$ increases on the left. The divergence in $(s,y)$ is
$-\mathcal F'(s)$. The log multiplier is therefore
\begin{equation}\label{eq:btmult}
  -\oint\mathcal F'(s)\,\dd t
  =\int_a^b
   \big(\mathcal F_l'(v_l(y))-\mathcal F_r'(v_r(y))\big)\,\dd y ,
\end{equation}
where the two branch integrals $I_l,I_r$ have a common
comparison value $c=c_0(b-a)$. By \eqref{eq:chord} both terms
of $(I_l-c)+(c-I_r)$ have strict sign $\beta$. All cycles
in this nest are hyperbolic with the same stability, so
there is at most one by Section~\ref{sec:orbitgeometry}.

\subsection{The two Hamiltonian limits in the remaining case}\label{sec:btlower}
After taking subsequences the remaining case has
$|\beta|\lesssim|\alpha|$ and $|\gamma|\lesssim|\alpha|$.
If $\alpha=0$ all three coefficients vanish, and in the
$(s,\log w)$ system there is an integrating factor
$\exp(-\kappa\log w)$, excluding isolated cycles.
Assume $\alpha\ne0$. Lemma~\ref{lem:balance} bounds the
$s$ interval. The next scale depends on $F_0=\mathcal F(1)$.
We allow both $F_0\to\infty$ and every bounded subsequential
limit, including zero.

\medskip\noindent\textbf{Case 1. $F_0\to\infty$.}
Throughout the projection $\mathcal F=F_0+O(1)$.
In addition to \eqref{eq:wmax} we have
$w_{\min}\ge F_0-O(\sqrt{F_0})$. Indeed on the lower branch
from the minimum of $s$ to $1$, use
$(m_0-w)_+^2$ with $m_0=\min\mathcal F$ on this interval.
Its derivative is bounded above by $2w|\mathcal G|$
where $w<m_0$, giving the claim.
Put $\epsilon=F_0^{-1/2}$,
$Y=\epsilon^{-1}\log(w/F_0)$ and divide the field by $\sqrt{F_0}$.
The transformed system is
\begin{equation}\label{eq:logscaled}
 s'=\frac{\e^{\epsilon Y}-1}{\epsilon}
                   -\epsilon(\mathcal F(s)-F_0),\qquad
 Y'=-\mathcal G(s).
\end{equation}
It tends smoothly to \eqref{eq:btpotential} on compact sets.
The cycles stay in a compact set. Their left turns have
$-1<s<1$ and $Y=O(\epsilon)$, and the right turns have $s>1$
and $Y=O(\epsilon)$. The limiting levels are precisely among
the closed disk levels. The regular and central cases follow
by a flow box or polar coordinates. If the left turn tends to
$-1$, the curve $s'=0$ is transverse to both eigendirections
at the saddle and its right-hand part lies in the inner sector.
The two half-passages therefore follow the homoclinic loop, as
at the finite saddle.

With $\mu=\exp(-\epsilon\kappa Y)$ the weighted divergence
divided by $\mu$ is
\[
 -\epsilon M(s)\bigl[\alpha s(s^2-1)+\beta s+\gamma\bigr].
\]
After division by $\epsilon|\alpha|$ its limit is a nonzero
combination in Lemma~\ref{lem:btmoment}. This gives at most two
cycles.

\medskip\noindent\textbf{Case 2. $F_0\to f_0<\infty$.}
We return to a quadratic field by an anisotropic dilation.
We first verify the coefficient limits. At $u_\pm=h\pm L$
we have $R=0$, $R'(u_\pm)=\pm2(1+e)L$, and
\eqref{eq:regularquotient} gives
$\mathcal F'(\pm1)=M(\pm1)(\pm\beta+\gamma)=O(|\alpha|)$.
Thus $F'(u_\pm)=L^2\mathcal F'(\pm1)=o(L^2)$.
By \eqref{eq:slopepolys}, with $D(u)=d+eu$,
\begin{equation}\label{eq:rootcondition}
 u_\pm R'(u_\pm)+(u_\pm-a)D(u_\pm)-P(u_\pm)e=o(L^2),
 \qquad D(u_+)=-L^3J(u_+) F_0 .
\end{equation}
At $u_+$ we obtain $e=O(L(|h|+L))$.
Thus $D(u_-)=D(u_+)-2eL=o(L^2)$.
Subtracting the two equations gives $4(1+e)Lh=o(L^2)$
since $e(P(u_+)-P(u_-))=o(L^2)$.
Hence $h=o(L)$ and then
\begin{equation}\label{eq:limitsBT}
 \frac e{L^2}\to2,\quad\frac d{L^3}\to-2-f_0,\quad
 \frac bL\to0,\quad\frac c{L^2}\to-1 .
\end{equation}
The last two limits use the sum and product of the roots of $R$.

Taking $X=L^3 x$, $Y=L^2 y$ and time $t/L$ in
\eqref{eq:BT} now gives the limiting system
\begin{equation}\label{eq:infcusp}
 X'=Y^2-X^2,\qquad Y'=X(1-(2+f_0)X+2Y).
\end{equation}
It is Hamiltonian with polynomial
$X^2/2+X^2Y-Y^3/3-(2+f_0)X^3/3$ in the convention
$(-H_Y,H_X)$. The origin is a double critical point. If $f_0>0$
there is a center at $(1/f_0,1/f_0)$, the limit of the equilibrium
inside the chosen cycles since $X=1/(J(u_+)F_0)$ there and
$Y/X=u_+/L$. The leading cubic has one real simple factor and
two nonreal ones since $u^3-3u+2+f_0$ has one real root.
Thus $c_0<0$ in \eqref{eq:H} and the joint bound
\eqref{eq:joint} applies.
If $f_0=0$ the leading cubic has a double and a simple factor.
The finite critical points are the double point and a simple
saddle. We verify the hypotheses of the coalesced case
without a center at the start of Section~\ref{sec:doublewell}.
For $c_0=0$ the critical equations in \eqref{eq:H} are
\[
 y^2-\rho_0-b_0x=0,\qquad xy+d_0=0 .
\]
If $b_0=0$ these have at most two isolated solutions counted
with multiplicity. Thus $b_0\ne0$. Eliminating $x$ gives
$y^3-\rho_0 y+b_0 d_0=0$. For $d_0=0$ a multiple root would
require $\rho_0=0$ and would be triple. Hence $d_0\ne0$
and the double point is off the line.
After taking $b_0>0$, the double point must be on the
negative side, since the positive-side equation for a critical
point has strictly positive derivative there. Its existence
implies $\rho_0>0$. Thus Proposition~\ref{prop:cusp} applies
to the coalesced finite well. Section~\ref{sec:doublewell}
covers the distant well and \eqref{eq:joint} bounds their sum.
This completes the bound of two on the distant side.

\subsection{The joint count in the finite and distant nests}\label{sec:btjoint}
Suppose the finite and distant nests are both occupied.
We compare \eqref{eq:balance} with \eqref{eq:finite} to exclude
a second finite cycle and to verify the monotonicity condition
of Section~\ref{sec:btmonotone} in the distant nest.
Recall $\lambda=2c+e$ and put
$N_0=|a|+|b|+|\lambda|$. From
\eqref{eq:balance} and \eqref{eq:scaledcoeff},
\[
 |\gamma_0|\le |h\beta_0|+O(L|\beta_0|+L^2|\alpha|)
          =o(N_0).
\]
Hence $\lambda=o(N_0)$ by \eqref{eq:jetBT}.
A finite cycle requires $N_0\ne0$. By \eqref{eq:finite},
$|a|\lesssim |b|+|\lambda d|=|b|+o(N_0)$, so $|b|\asymp N_0$.
This excludes two finite cycles. By \eqref{eq:jetBT} we also
have $|\beta_0|\asymp N_0$, so $\beta\ne0$ and $\alpha=o(|\beta|)$.
By Section~\ref{sec:btmonotone} the log multipliers
\eqref{eq:btmult} all have the same strict sign. By alternation
there is at most one distant cycle. This gives the joint
bound of two in the triple-direction case.

To compare the stabilities, let $D_f$ be the disk bounded by
the finite cycle. Integrating \eqref{eq:BTflux} over $D_f$
gives the exact weighted mean
\[
 \left\langle y-\frac{\lambda d}{b}\frac{x^2}{1+ey}
 \right\rangle_{D_f,\mu}=-a/b .
\]
This mean is positive. Indeed the limiting
observable $y=(1-z)/2$ has strictly increasing area average,
zero at the center and with positive derivative there, by
Lemma~\ref{lem:btmoment} and its proof. Use convergence away
from the center and the reversed inequality in
\eqref{eq:centersign} at the center. Hence $\sgn a=-\sgn b$.
At the distant equilibrium \eqref{eq:scaledproject} and \eqref{eq:regularquotient}
give the trace
\[
 -\mathcal F'(1)=-M(1)(\beta+\gamma),\qquad
 1+\gamma/\beta>0
\]
by \eqref{eq:mstar}. Since $|b|\asymp N_0$,
\eqref{eq:scaledcoeff} and \eqref{eq:jetBT} give
$\sgn\beta=-\sgn b$. The distant trace thus has sign
$\sgn b$. Positive time changes preserve both trace signs.
Each cycle is simple and alone in its nest, so the test in
Section~\ref{sec:orbitgeometry} gives opposite stabilities.
If we used reflection and time reversal at the start of the
reciprocal chart, the conclusion is unchanged.

\section{Splittings and saddle ratios at a triangle}\label{T:sec:normal}

We return to the case left open in Section~\ref{sec:squarefree}.
When the three saddles lie on one level, the polynomial defining
it is proportional to the product of the three affine forms
defining the sides.
After an affine and time change we take $x+y+z=1$ and
$H=xyz$, with $\dot x=-H_y$, $\dot y=H_x$ in the coordinates
$x,y$. The sign convention here fixes the direction of travel.
Write $T=\{x,y,z>0\}$ and $C=(1/3,1/3,1/3)$. Its regular
ovals are $O_h=\{H=h\}\cap T$, $0<h<1/27$.

\begin{proposition}\label{T:thm:tri}
In a coefficient neighborhood of the Hamiltonian triangle there
are at most three limit cycles counted with multiplicity.
The possible limits are $C,O_h,\partial T$. Any three distinct
regular levels occur simultaneously as limits of hyperbolic cycles
on an analytic arc.
\end{proposition}

We fix two saddle ratios and two separatrix splittings and
solve for the third splitting $w$ as a function of position.
In Section~\ref{T:sec:joint} we count intersections at the
same height $w$ in the interior and near the boundary.
We first normalize each side to have constant normal velocity.
The signs of these velocities confine all periodic orbits and
determine which side to reach by following one saddle passage
backward and two forward.

\subsection{Affine coordinates and localization}
Write $(x_1,x_2,x_3)=(x,y,z)$, $(a_1,a_2,a_3)=(a,b,c)$,
$(d_1,d_2,d_3)=(d,e,f)$, and $D=d+e+f$. Our normalization is
\begin{equation}\label{T:eq:normal}
\begin{aligned}
 \dot x&=x(cy-bz-D)+d,\\
 \dot y&=y(az-cx-D)+e,\\
 \dot z&=z(bx-ay-D)+f,\qquad a+b+c=3 .
\end{aligned}
\end{equation}
At the base $a=b=c=1$ and $d=e=f=0$.

\begin{lemma}\label{T:lem:normalize}
Every nearby quadratic field has form \eqref{T:eq:normal} after an
affine change and a constant time scaling depending analytically on
the field and tending to the identity. All periodic orbits of the normalized field lie in $T$.
A limit cycle requires both signs among $d,e,f$.
\end{lemma}
\begin{proof}
For the first side take an affine form $l=x+\lambda y+\mu$. At
the base the coefficients of $y^2,y$ in $\dot l$ restricted to $l=0$
have linear parts $-3\lambda,\ 2\lambda-2\mu$, respectively.
Thus the restriction can be made constant. We apply the same argument
cyclically and scale the three forms by the unique factors near one
for which their sum is one. Write $\dot x_i=x_i L_i+d_i$, with
$L_i$ homogeneous linear in the three coordinates. Then
$\sum x_i(L_i+D\sum x_j)=0$ identically by homogenization. The
matrix of the three corrected linear forms is skew-symmetric.
Normalizing its three cyclic coefficients gives \eqref{T:eq:normal}.

The four simple equilibria persist. They exhaust the finite equilibria
by B\'ezout's theorem, since the two leading quadratic forms have no
common projective zero at the base. Three indices are $-1$ and the
central index is $+1$. Every periodic orbit surrounds the central
equilibrium and no other. Since the lines $x_i=0$ are invariant or
crossed in only one direction, the orbit lies in $T$.
For $X$ in \eqref{T:eq:normal} we have
\[
 xyz\,\Div\bigl(X/(xyz)\bigr)=D-\sum_i d_i/x_i .
\]
This expression has strict constant sign in $T$ if the nonzero
$d_i$ have just one sign. When all vanish, $\prod x_i^{a_i}$ is a
first integral with no critical point on a periodic orbit.
\end{proof}

The only possible Hausdorff limits are the listed levels. Indeed,
a limit meeting a regular oval contains it by flow invariance, and
the nearby first passage around that oval is the entire cycle.
To see the latter assertion, use a small transverse interval on
which all crossings have the same orientation. A Jordan orbit cannot
cross it twice. The same argument on rays near the central equilibrium,
where angular speed is bounded away from zero, applies to cycles
approaching the center. A limit contained in the boundary must be
the whole boundary since the cycles surround the central equilibrium
and meet each ray from it.

\subsection{Coordinates for the three connections}
To compare the two routes to the same side we measure both
separatrix traces on each side in a common coordinate.
On the midpoint transversal $x_j=x_k$ near side $x_i=0$ use the
inward coordinate
\begin{equation}\label{T:eq:coordinate}
 x_i\prod_{j\ne i}x_j^{a_j/a_i}+K,\qquad
 K=(e-D/3)x-(d-D/3)y .
\end{equation}
The index of a vertex is its nonzero coordinate at the base.
The circuit runs from vertex $z$ to $y$, then to $x$ and back to $z$.
Let $\tau_i^u$ be the coordinate \eqref{T:eq:coordinate} of
the unstable trace from the preceding saddle on side $i$,
and $\tau_i^s$ that of the stable trace of the next saddle.
We take $\sigma_i=\tau_i^u-\tau_i^s$, positive when the
unstable trace lies farther inward, and set
\begin{equation}\label{T:eq:shifts}
 u=-\sigma_y,\qquad v=\sigma_x,\qquad w=\sigma_z .
\end{equation}
Each $\sigma_i$ is analytic and vanishes for $d_i=0$ by invariance
of the corresponding line. If $a=b=c=1$ and $D=0$, the Hamiltonian
is $H+K$, and the three splittings are the differences of its critical
values at consecutive saddles. To first order these differences are
$d,e,f$. It follows by divisibility that $\sigma_i/d_i$ is an
analytic unit equal to one at the base. We choose a cyclic labeling
with $u=-\sigma_y\ge0$, $v=\sigma_x\ge0$, at least one positive.
This is possible by
Lemma~\ref{T:lem:normalize}, allowing one of the shifts to be zero.
Interchanging $x,y$ and reversing time interchanges $u,v$ and
changes the sign of $w$. More generally, permutation of coordinates
with time reversal for odd permutations preserves the form
\eqref{T:eq:normal}. The $d_i$ and the $\sigma_i$ are then permuted
with the sign of the permutation. Indeed, the linear term $K$
transforms up to an additive constant.

A saddle passage is measured from its two separatrix traces using
\eqref{T:eq:coordinate}. Let $J$ be the forward passage at $z$, $F$
the backward passage at $x$, and $G$ the forward passage at $y$,
each between the adjacent midpoint transversals. The saddle ratio
of a passage is the magnitude of its contracting eigenvalue divided
by its expanding eigenvalue in the direction used. Denote these
ratios for $J,F,G$ by
\begin{equation}\label{T:eq:ratios}
 r=1+\delta,\quad 1+A,\quad 1+\widehat B,\qquad
 B=(A-\delta)/r .
\end{equation}
When $d=e=f=0$ the ratios are $b/a,b/c,a/c$, respectively.
Consequently $(A,\delta,u,v,w)$ are analytic coordinates and
$\widehat B=B$ at zero splittings. Write $r_i$ for the
coordinate \eqref{T:eq:coordinate} on the section at side $i$.
The input of $J$ is $t=r_y-\tau_y^s>0$ and that of $F$ is
$r_y-\tau_y^u=t+u$. On side $x$ the arrival coordinate is
$\tau_x^u+J(t)$, so the input of $G$ is $J(t)+v$.
The two routes meet on side $z$ when
\[
 r_z=\tau_z^s+F(t+u)=\tau_z^u+G(J(t)+v),
\]
or equivalently
\begin{equation}\label{T:eq:matching}
 w= F(t+u)-G(J(t)+v).
\end{equation}
All three functions on the right depend on the five parameters,
including $w$. The three maps are
increasing, and for small positive $t$ and small shifts every
solution closes a circuit. Conversely every cycle tending to the
triangle has such a position $t\to0$.

\subsection{Identities from integrability and reflection}
We will solve for $w$ at each position, both on compact subsets of
the annulus and in \eqref{T:eq:matching}. For each quadruple
$(A,\delta,u,v)$ satisfying a condition in the first column
below, the second column gives a height closing every orbit
in the charts under consideration.
\begin{equation}\label{T:eq:planes}
\begin{array}{c|c|l}
\text{fixed parameters}&w&\text{reason}\\ \hline
 u=v=0&0&\prod x_i^{a_i}\ \text{is a first integral}\\
 A=\delta=0&u-v&H+K\ \text{is a first integral}\\
 \delta=0,\ u=v&0&x\leftrightarrow y\\
 A=0,\ v=0&u&y\leftrightarrow z\\
 A=\delta,\ u=0&-v&x\leftrightarrow z
\end{array}
\end{equation}
To verify the second row, the Hamiltonian subfamily has both
ratios one and the sum of its signed splittings is zero. Its
projection onto $(u,v)$ has full rank. In each reflection row the
two exchanged $a_i$ agree and the corresponding $d_i$ are opposites,
with the third $d_i$ zero. The fixed vertex has ratio one and the
other two forward ratios are reciprocal. The projection of each
such family onto the two free parameters of its row has full rank,
as follows from the first derivatives of the splittings and the
ratios at zero splitting. On compact ovals reversibility gives
periodicity by the two crossings of the fixed line. In
\eqref{T:eq:matching} the same identities follow by reflection of the
passages. For instance, in the fourth row $F$ is the identity and
$G\circ J$ is the identity. In the last row $G$ is the identity
and $F=J$. In the third row $J$ is the identity and $F=G$.
For zero splittings the passages are exact powers in the
coordinate \eqref{T:eq:coordinate}. In the second row it is $H+K$.
A passage measured at both ends from the traces of the same
saddle is the identity. On a single section the change of
origin is $r_i-\tau_i^s=(r_i-\tau_i^u)+\sigma_i$.

\section{The closing equation inside the triangle}\label{T:sec:inside}

For fixed $(A,\delta,u,v)$ we now solve for $w$ on compact
sets of levels including the center. By \eqref{T:eq:planes}
the difference between the closing value and $u-v$ vanishes
on five sets of parameters. We use these identities to obtain
an expansion that remains uniform even very close to a family
of centers. Put
\begin{equation}\label{T:eq:PQW}
 P=Au-Bv,\qquad Q=\delta Au,\qquad W=\delta uv .
\end{equation}

\subsection{Division under the five vanishing conditions}
We use a division valid for smooth functions and also for analytic
ones. In its statement $U,V$ are two variables in place of $u,v$.

\begin{lemma}\label{T:lem:division}
Let $E(A,\delta,U,V)$ vanish for each of the five conditions in the
first column of \eqref{T:eq:planes}, with $(u,v)$ replaced by $(U,V)$.
Then
\begin{equation}\label{T:eq:divide}
 E=(AU-BV)C_1+\delta AU C_2+\delta UV C_3 .
\end{equation}
On bounded rectangles $0\le U,V\le M$ and sufficiently small
$A,\delta$, the $C^k$ norms of the coefficients are bounded by a
constant times a $C^{k+4}$ norm of $E$. The estimate holds also with
additional parameters and their derivatives. Analytic germs give
analytic coefficients.
\end{lemma}
\begin{proof}
Subtract the restrictions to $V=0$ and $U=0$. These restrictions
are divisible by $AU$ and $BV$, respectively. The remainder is
divisible by $UV$ and its quotient vanishes at $A=\delta=0$.
Since $\delta=A-rB$, we can write
\[
 E=AU\,C+BV\,J_1=-(AU-BV)J_1+AU(C+J_1).
\]
At $\delta=0,\ U=V$ we have $C+J_1=0$ by continuity. Hence
$C+J_1=\delta H_1+(U-V)H_2$.
Use
\[
 AU(U-V)=U(AU-BV)-\delta(1+B)UV .
\]
All divisions here are integrals of first derivatives over segments.
At most four successive divisions are needed.
\end{proof}

\subsection{The equation from weighted divergence}
Write $s=-\log(27h)$, so $0\le s<\infty$, and put
\begin{equation}\label{T:eq:area}
 \begin{gathered}\Area(s)=\iint_{\{H\ge h\}\cap T}\dd x\,\dd y,\qquad
 I f(s)=\int_0^s f(\tau)\,\dd\tau,\\
 M=\frac{I\Area}{\Area},\qquad N=\frac{I^2\Area}{\Area}.\end{gathered}
\end{equation}
Ratios at $s=0$ are taken by continuation. A position on a compact
regular interval is any analytic choice of transversal and coordinate
with unperturbed coordinate $s$. At the center we use signed distance
$\rho$ on a line through the moving equilibrium. In this chart $s$
refers to the base value on the line and has a zero of order two
at $\rho=0$. For the radial return $P_w$ the closing equation
in this chart is
\[
 \begin{cases}
 (P_w(\rho)-\rho)/\rho=0,&\rho\ne0,\\
 P_w'(0)-1=0,&\rho=0 .
 \end{cases}
\]
The second line continues the first analytically. Only nonzero
solutions in radius represent periodic orbits.

\begin{proposition}\label{T:prop:compact}
On every such compact chart the closing equation has a locally
unique solution $w=w_*(\text{position})$, analytic in the
position and $(A,\delta,u,v)$. It has the form
\begin{equation}\label{T:eq:height}
 w_*-u+v=P C_1+Q C_2+W C_3 .
\end{equation}
At the base parameters, for constants independent of the position
and chart, the coefficient functions are
\begin{equation}\label{T:eq:basis}
 C_1^0=c_1-M,\qquad
 C_2^0=c_2+c_{21}M+N,\qquad
 C_3^0=c_3+c_{31}M-\tfrac{27}{2}\e^s .
\end{equation}
\end{proposition}

\begin{proof}
\textbf{Step 1. The analytic graph.}
For a regular oval the derivative of the closing displacement with
respect to $w$ is nonzero at the base. Indeed the first variation of
the flux through the oval is $-2\Area(s)$, as is also seen from
\eqref{T:eq:divergence} below. The flux through the closing
segment equals the return displacement times the mean signed
flux density on the segment. At closure this factor is nonzero
by transversality. At the center the
divided displacement is analytic by polar coordinates about
the continued equilibrium. The trace has $w$ derivative $-2$
at the base, so $\partial_w P_w'(0)=-2\pi/\omega\ne0$ there,
where $\omega>0$ is the linear angular frequency.
The implicit function theorem now applies in both charts.
The identities \eqref{T:eq:planes} give \eqref{T:eq:height} by
Lemma~\ref{T:lem:division}. For a fixed field at a central chart each
small cycle has two positions of opposite signs. The divided return
equation holds at both.

\textbf{Step 2. The first change in the weighted averages.}
Set $b_i=a_i-1$, $\mu=\prod x_i^{b_i}$. Direct calculation gives
\begin{equation}\label{T:eq:divergence}
 \mu^{-1}\Div(\mu X)=-2D+\sum_i b_i d_i/x_i .
\end{equation}
Let $R_i$ be the average of $1/x_i$ over the disk bounded by a
closed orbit, with measure $\mu\,\dd x\,\dd y$. On the graph,
\begin{equation}\label{T:eq:flux}
 2D=\sum_i b_i d_i R_i .
\end{equation}
At a fixed regular position write $R$ for the common base value.
By \eqref{T:eq:flux}, $D$ has zero first variation on the graph.
The first variation of the disk is therefore given by the integrable
directions $d_i=0$ and $b_i=D=0$. More explicitly, its level
equation to first order is
\[
 H+H\sum b_i\log x_i+K=h+\Delta h ,
\]
where $\Delta h$ depends on the chosen position. This follows by
differentiating the two first integrals in \eqref{T:eq:planes} and
adding the first variations of the orbit. Write $K=\sum k_i x_i$
as in \eqref{T:eq:coordinate}. Adding a common constant to the
$k_i$ changes $K$ by that constant since $\sum x_i=1$, so we
can absorb it in $\Delta h$. We may therefore use permutation
symmetry before setting $k_3=0$. To first order we obtain
\begin{equation}\label{T:eq:variation}
 R_i=R+b_i C+k_i J_0+\text{a common linear term}+O(2).
\end{equation}
Here $O(j)$ indicates terms of total order at least $j$ in
$(A,\delta,u,v)$. The common term includes the change of denominator
and the change of transversal. The differences of the diagonal and
off-diagonal coefficients are
\begin{align}
 \Area C&=\iint_{H\ge h}\frac{\log(x/y)}x
       +\iint \delta_h(H)\frac{H\log(x/y)}x ,\label{T:eq:C}\\
 \Area J_0&=\iint \delta_h(H)\frac{x-y}x .\label{T:eq:J}
\end{align}
All integrals are in $T$ with measure $\dd x\,\dd y$.
Integration against $\delta_h(H)$ means integration on $H=h$
with the coarea factor $1/|\nabla H|$.

\textbf{Step 3. Evaluation by the Dirichlet integral.}
Take the Laplace transform in $s$ with variable $p>1$. Then
\begin{equation}\label{T:eq:lap}
 \Lap\Area(p)=\frac{27^p\Gamma(p+1)^3}{p\Gamma(3p+3)} .
\end{equation}
Dividing the transforms of $\Area R,\Area C,\Area J_0$ by
\eqref{T:eq:lap} gives respectively
\begin{equation}\label{T:eq:ratL}
 3+\frac2p,\qquad
 -\frac{p+1}{p}\left(3+\frac2p\right),\qquad
 -\frac{3(3p+1)(3p+2)}{p(p-1)} .
\end{equation}
Indeed the transform of the indicator of the disk is $(27H)^p/p$,
and that of $\delta_h(H)$ is $(27H)^p/H$.
The log difference in \eqref{T:eq:C} gives the logarithmic derivative
difference $\psi(p)-\psi(p+1)=-1/p$ for $\psi=\Gamma'/\Gamma$.
For \eqref{T:eq:J} the two Dirichlet numerators are $\Gamma(p)^3$
and $\Gamma(p-1)\Gamma(p+1)\Gamma(p)$ with denominator
$\Gamma(3p)$. The last ratio in \eqref{T:eq:ratL} equals
$-27\Lap\Area(p-1)/\Lap\Area(p)$. Thus
\begin{equation}\label{T:eq:RCJ}
 R=3+2M,\quad C=-3-5M-2N,\quad J_0=-27\e^s .
\end{equation}

\textbf{Step 4. Extraction of the three coefficients.}
On the graph we have
\[
 (d,e,f)=(v,-u,u-v)+O(2),\qquad
 (b_1-b_3,b_2-b_3,b_2-b_1)=(A-\delta,A,\delta)+O(2).
\]
Indeed $D$ has zero first variation, and the Hamiltonian
variations with $b_i=D=0$ preserve the saddle ratios.
Thus we can compute the last three differences at zero
splittings. We keep the exact $P=Au-Bv$ in \eqref{T:eq:height}.
In what follows $\equiv$ denotes equality through degree three
modulo the products of $P_2=Au-(A-\delta)v$ with linear forms.
The jets give
\begin{equation}\label{T:eq:jet}
 \sum b_i d_i=-P+O(3),\qquad
 \sum b_i^2 d_i\equiv-Q,\qquad
 \sum b_i d_i k_i\equiv W .
\end{equation}
For the second identity use $(A-\delta)^2v-A^2u$ modulo
$P_2$ times linear forms. For the third use $(b_1-b_2)de$.

Fix $A,\delta,u,v$ and put $w_0=u-v$,
$S(w)=\sum b_i(w)d_i(w)$. Both $D(w_0)$ and $S(w_0)$ depend
only on the field and vanish on the five sets of
Lemma~\ref{T:lem:division}. By \eqref{T:eq:height} the
quadratic part of $w_*-w_0$ is a multiple of $P_2$.
Since $\partial_w D=1$ and $\partial_w S=0$ at the base,
Taylor expansion gives
\[
 D(w_*)\equiv D(w_0)+(w_*-w_0),\qquad S(w_*)\equiv S(w_0).
\]
The common linear term of \eqref{T:eq:variation} multiplies
$S(w_*)=-P+O(3)$ and thus contributes nothing in this quotient.
Substitution of \eqref{T:eq:variation} and \eqref{T:eq:jet}
in \eqref{T:eq:flux} now gives
\[
 2(w_*-w_0)\equiv -2D(w_0)+R\,S(w_0)-CQ+J_0W .
\]
Apply Lemma~\ref{T:lem:division} separately to $D(w_0)$
and $S(w_0)$. Their coefficients depend only on the field,
and $S(w_0)=-P+O(3)$. Hence the nonconstant terms in the
coefficient of $P$ in \eqref{T:eq:height} are those of $-R/2$.
In the coefficients of $Q,W$ they are those of $-C/2,J_0/2$,
respectively, up to constant multiples of $R$. These coefficients
are unambiguous since the initial forms of $Q,W$ are independent
modulo the quadratic initial form of $P$ times linear forms.
For example, on $Au=(A-\delta)v$ the ratio $Q/W=A/v$ varies
freely. This proves \eqref{T:eq:basis} for regular positions.
Analytic continuation in signed radius gives the same coefficients
at the center.
\end{proof}

\noindent\textbf{Comparison with the third-order Melnikov integral.}
For the disk bounded by $O_h$, put $X=3x$, $Y=\sqrt3\,(y-z)/2$.
In the coordinates of Iliev \cite[Appendix, (viii)]{Iliev98} we have
\[
 H_I=X\left(\frac{Y^2}{2}-\frac{(X-3)^2}{24}\right)
     =-\frac92 xyz,\qquad h_I=-\frac16\e^{-s}.
\]
The Jacobian is constant, so disk averages, denoted by bars,
are unchanged. After division by the disk area, Iliev's $M_3$
in \cite[Theorem 3(viii), p.~119]{Iliev98} is a linear combination of
\[
 1,\qquad \overline{1/X},\qquad h_I^{-1},\qquad
 h_I^{-1}B_I,\qquad B_I=\overline{(X-1)\log X}.
\]
By \eqref{T:eq:RCJ}, $\overline{1/X}=R/3=1+2M/3$.
For the logarithmic term, the Dirichlet integral in Step~3 gives
\[
 \frac{\Lap(\Area B_I)(p)}{\Lap\Area(p)}
 =\frac{1}{p+1}-\frac{1}{3p+3}=\frac{2}{3(p+1)}.
\]
Indeed $\overline X=1$ by symmetry, so the $\log 3$ terms
cancel. The factor $3x$ in $X\log x$ increases the first
Dirichlet parameter by one.
Multiplication by $h_I^{-1}=-6\e^s$ shifts the transform
argument to $p-1$ and multiplies the result by $-6$. Thus
by \eqref{T:eq:lap} and \eqref{T:eq:area},
\[
 h_I^{-1}B_I=-4\left(\e^s-1-M-\tfrac29 N\right).
\]
Since the coefficient of $N$ is $8/9$, these four functions
have the same span as $1,M,N,\e^s$ on regular ovals. In
\cite[Theorem 3(viii)]{Iliev98} the coefficients are cubic
polynomials in the perturbation parameters. Equality of spans
alone implies neither equality of the attainable coefficient
sets nor uniform control of the remainders. For the latter
we use \eqref{T:eq:divide} on each compact chart.

\section{Zero counts from the area series}\label{T:sec:areas}

By \eqref{T:eq:height} and \eqref{T:eq:basis}, counting cycles
with interior limits, including the center, requires zero bounds
for the successive spans of $1,M,N,\e^s$. To combine this count
with the boundary count in Section~\ref{T:sec:joint} we will also
need the growth of $M,N$ and their derivatives. For interpolation
we use $\operatorname{span}(1,M,\e^s)$, treated in
Section~\ref{T:sec:prescribed} using the same series.

\begin{lemma}\label{T:lem:ect}
Each nonzero linear combination of the first $j$ functions in
\begin{equation}\label{T:eq:ect}
 1,\quad M,\quad N,\quad \e^s
\end{equation}
has at most $j-1$ zeros, counted with multiplicities, on
$0\le s<\infty$, for $1\le j\le4$. The functions are independent.
Moreover, as $s\to\infty$,
\begin{equation}\label{T:eq:growth}
 M=s+O(1),\qquad M'=1+o(1),\qquad
 N=s^2/2+O(s),\qquad N'=s+O(1).
\end{equation}
\end{lemma}

\begin{proof}
Set $z_0=1-\e^{-s}$. Write $\Area_0$ for the positive multiple
of $\Area$ with leading term $z_0$. This normalization cancels
in $M,N$ in \eqref{T:eq:area}. We have
\begin{equation}\label{T:eq:series}
 \Area_0=\sum_{n\ge1}p_{n-1}\frac{z_0^n}n,\qquad
 p_0=1,\qquad p_n=\left(1-\frac1n+\frac{\kappa}{n^2}\right)p_{n-1},
 \qquad\kappa=2/9 .
\end{equation}
Indeed $\dd\Area_0/\dd z_0={}_2F_1(1/3,2/3;1;z_0)$.
To check \eqref{T:eq:series}, take its Laplace transform in $s$
and use the beta integral. Termwise integration gives
\[
 \frac1{p(p+1)}\,{}_2F_1(1/3,2/3;p+2;1)
 =\frac{\Gamma(p)\Gamma(p+1)}{\Gamma(p+5/3)\Gamma(p+4/3)} .
\]
Gauss summation and triplication give \eqref{T:eq:lap} up to a
constant.

Let $S_n=\sum_{j=1}^n p_{j-1}/j$ and
$T_n=\sum_{j=1}^n S_{j-1}/j$, with $S_0=T_0=0$.
Using $\dd s=\dd z_0/(1-z_0)$ and $S_n=np_n/\kappa$,
we obtain the coefficients of $z_0^n$ in
$\Area_0,I\Area_0,I^2\Area_0,\e^s\Area_0$.
After division by $p_{n-1}/n$ they are
\begin{equation}\label{T:eq:rows}
 1,\qquad (n-1)/\kappa,\qquad
 c_n=T_{n-1}/p_{n-1},\qquad 1+n(n-1)/\kappa.
\end{equation}
We have $c_1=0$ and
\[
 c_{n+1}=\frac{n^2 c_n+n(n-1)/\kappa}{n(n-1)+\kappa}.
\]
Let $\Delta$ be the forward difference. Two substitutions and
then a third give, for $D_n=(3n-2)(3n-1)(3n+1)(3n+2)$,
\begin{align*}
 2D_n\Delta^2 c_n&=8c_n+729n^3-162n^2-243n,\\
 -2D_n(3n+4)(3n+5)\Delta^3 c_n
   &=(216n+160)c_n+6561n^4+10206n^3\\
   &\hspace{2em}{}-2511n^2-4860n-648 .
\end{align*}
Both right sides are positive for $n\ge1$.
The divided differences of orders two and three at arbitrary
distinct increasing integer nodes thus have signs $+$ and $-$.
Indeed, inserting a missing integer between the extreme nodes
expresses a divided difference as a convex combination of the
two obtained by dropping one extreme node, and iteration gives
consecutive nodes.

It follows that all minors from increasing rows and the first $j$
columns of \eqref{T:eq:rows} are strictly positive. For $j=4$ interchange
the last two columns before using the third divided difference.
Dividing the four power series by $z_0$, their successive Wronskians
are positive for $0\le z_0<1$. By Cauchy--Binet each is a sum of
these minors times positive row factors and Wronskians of increasing
monomials. The initial rows alone give a positive constant term.
Absolute convergence holds on compact subintervals. Dividing all
four series by the positive first series preserves the signs, as
does the increasing change from $z_0$ to $s$. Successive applications
of Rolle's theorem after division by the first function and
differentiation give the asserted zero counts.

Finally $p_n=O(1/n)$ by the recurrence, so
$\Area'(s)=O((1+s)\e^{-s})$ and $\Area(s)$ tends to a positive
limit with error of this same order. Integration and differentiation
of \eqref{T:eq:area} give \eqref{T:eq:growth}.
\end{proof}

\section{The derivatives of the three passages}\label{T:sec:passages}

To count cycles approaching the boundary we study stationary
points of the closing graph in \eqref{T:eq:matching} as $t\to0$.
At fixed $t$ the base position is $h=t$. When $t$ varies with
the field, the shifts need not be small relative to $t$ or
$t^r$. We retain both ratios $u/t,v/t^r$ in the derivative
formulas.

\subsection{A uniform saddle estimate}
We give the elementary passage estimate we use, including the
parameter derivatives required for division. Write
$\lambda=(A,\delta,u,v,w)$. In estimates with a positive unspecified
exponent $\nu$, we may decrease $\nu$ finitely many times.

\begin{lemma}\label{T:lem:passage}
Each of $J,F,G$, denoted here by $D_0$, with ratio $p_0$, has
\begin{equation}\label{T:eq:passage}
 \log\frac{D_0(z)}{z^{p_0}}=c_0+R_0(z),\qquad
 \log\frac{D_0'(z)}{p_0 z^{p_0-1}}=c_0+R_1(z).
\end{equation}
For any fixed finite number of derivatives, $c_0$ is smooth in
$\lambda$ and the $R_i$ are $O(z^\nu)$ for some $\nu>0$, with
the same bound after derivatives in $\lambda$ and $z\partial_z$.
The constants and remainders vanish at $u=v=w=0$ and at
$A=\delta=w-u+v=0$. The same vanishing holds for
$\Delta_B=\widehat B-B$.
\end{lemma}
\begin{proof}
Straighten the two analytic separatrices at a hyperbolic saddle.
In the interior quadrant, after a positive time change, the
equations have the form
$\dot U=U,\ \dot V=V(-p_0+g(U,V))$ with $g(0,0)=0$.
An analytic change of $V$ alone linearizes the restriction at
$U=0$. A subsequent multiplication of $V$ by a positive analytic
function of $U$ removes the term in the logarithmic derivative
depending on $U$ alone, by integrating $g(U,0)/U$ with the
appropriate sign. Thus we may assume $g=UVg_1$ with $g_1$ analytic.
These changes are uniform for the nearby parameters.

On the local passage from $V=b_0$ to $U=b_0$ put
$U=z\e^\tau,\ V=b_0\e^{-p_0\tau+E_0(\tau)}$.
The equation for $E_0$ has zero initial data and right hand side
$UVg_1(U,V)$. Up to $\tau=\log(b_0/z)$ its integral is bounded by
\[
 C z\int_0^{\log(b_0/z)}\e^{(1-p_0)\tau}\,\dd\tau
 \ \lesssim\ z^{\nu_0}
\]
for a fixed $0<\nu_0<\min(1,\inf p_0)$, first assuming $|E_0|\le1$
and then by continuation. Differentiating the integral equation
with respect to the parameters and $\log z$ at fixed $\tau$ gives
the same estimate with powers of $1+|\log z|$. Indeed the linear
coefficient in each variational equation is $O(UV)$, and the
remaining terms are bounded by $C UV(1+\tau)^m$ by induction.
The endpoint derivatives use the same bounds on time derivatives
of $UVg_1$. Decreasing the exponent absorbs all the logarithms.
The regular changes at the two sections are analytic
diffeomorphisms fixing zero. Composing them with this local passage
gives the first formula of \eqref{T:eq:passage}, and differentiating
gives the second.

For zero splittings \eqref{T:eq:coordinate} is the corresponding
root of $\prod x_i^{a_i}$. For $A=\delta=w-u+v=0$ it is the
Hamiltonian. In the first case all maps are exact powers and in
the second case they are identities. This proves the asserted
vanishing.
\end{proof}

\subsection{The equation for stationary points}
For small $t>0$, $u,v\ge0$ and $A,\delta$ small, equation
\eqref{T:eq:matching} has a unique small solution $w=w_*(t)$.
Indeed the right side is $o(1)$ and its $w$ derivative is $o(1)$,
uniformly as $t+u+v\to0$. For the composed term this follows from
$|\partial_w J|\lesssim J$ and $G'(z)\lesssim G(z)/z$.
On a fixed compact interval of sufficiently small positive $t$,
the input section of $J$ gives a chart of
Proposition~\ref{T:prop:compact} with base coordinate
$s=-\log(27t)$. Both graphs solve the same closing equation,
so local uniqueness identifies them. Outside the five sets
in the first column of \eqref{T:eq:planes}, a stationary
point occurs exactly at a zero of
\begin{equation}\label{T:eq:L}
 L=\log\frac{F'(t+u)}{G'(J(t)+v)J'(t)} ,
\end{equation}
evaluated at $w=w_*(t)$. Indeed, near a positive closing
position the return to the input section of $J$ at fixed field is
\begin{equation}\label{T:eq:return}
 \Pi_w(t)=F_w^{-1}\bigl(w+G_w(J_w(t)+v)\bigr)-u ,
 \qquad \Pi_w'(t)=\exp(-L)\quad\text{at closure}.
\end{equation}
The subscripts indicate dependence on the field parameter $w$.
For the graph derivative, write $H_*$ for the right side
of \eqref{T:eq:matching} and $\ell=-\log t$. Then
\begin{equation}\label{T:eq:graphderivative}
 \D w_*=-\frac{t G'(J(t)+v)J'(t)}{1-\partial_w H_*}
                      \big(\exp L-1\big).
\end{equation}
The factor preceding $\exp L-1$ is strictly negative for every
positive input in this range. Thus a stationary point has the
same multiplicity as a zero of $L$, with $\sgn\D w_*=-\sgn L$.
We write $\D$ for differentiation along the graph at fixed
$A,\delta,u,v$, and a superscript $\circ$ for differentiation
in $\ell$ at fixed field followed by evaluation on the graph.
Thus $\D L=L^\circ+(\partial_w L)\D w_*$, with
$\D L=L^\circ$ at zeros of $L$.

For the rest of the boundary analysis use the notation
\begin{equation}\label{T:eq:XY}
 \begin{gathered}p=t+u,\quad q=t^r+v,\quad X=\log(p/t),\quad
 Y=\log(q/t^r),\\ m=\max(p,q),\quad
 \omega=\e^{-X}+\e^{-Y}.\end{gathered}
\end{equation}
In particular $\D X=1-\e^{-X}$, $\D Y=r(1-\e^{-Y})$.
Write
\begin{equation}\label{T:eq:E}
 L=AX-BY+E .
\end{equation}
The following expression exhibits all the possibly large logarithms
in the error. Set $j=J(t)/t^r$, $\theta=t^r/q$,
$k=1+\theta(j-1)$, so that $qk=J(t)+v$. Use the subscripts
$F,G,J$ for the constants and derivative remainders in
\eqref{T:eq:passage}. Then
\begin{align}
 E={}&c_F-c_G-c_J+\log\frac{1+A}{r(1+\widehat B)}
       -\Delta_B\log q-\widehat B\log k \notag\\
     &+R_{1,F}(p)-R_{1,G}(qk)-R_{1,J}(t).
 \label{T:eq:errdetail}
\end{align}

\begin{lemma}\label{T:lem:coarse}
On the graph we have, with $\eta=|A|+|\delta|$,
\begin{equation}\label{T:eq:coarse}
 |E|\lesssim \eta m^\nu(1+|\log q|),\qquad
 |E^\circ|\lesssim \eta m^\nu\omega^\nu .
\end{equation}
On bounded rectangles $0\le X,Y\le M_0$ the error as a function
of $A,\delta,X,Y,\ell$ is $O(t^\nu)$ with any fixed finite
number of derivatives in those variables.
\end{lemma}
\begin{proof}
Write $w_0=u-v$. By the passage estimates $w_*=O(m^\nu)$.
At fixed $t,u,v$ we have
\begin{equation}\label{T:eq:heightderivative}
 |\partial_A w_*|+|\partial_\delta w_*|\lesssim m^\nu .
\end{equation}
For the derivative of $J$ in the composition use
$t^r(1+|\log t|)/q\lesssim 1+|\log q|$ and absorb this logarithm
in a power of $q$. The implicit denominator is bounded away from
zero. To integrate \eqref{T:eq:heightderivative} from
$A=\delta=0$, where $w_*=w_0$, keep the shifts fixed.
Choose $0<r_-\le1+\delta'\le r_+$ throughout this segment.
Then $t^{1+\delta'}\le(t^r)^{r_-/r_+}$ for $t<1$.
Since $p,v$ stay fixed, the intermediate maximum is at most
$2m^{r_-/r_+}$ in terms of the final $m$. Decreasing $\nu$
if necessary gives
\begin{equation}\label{T:eq:heightbound}
 |w_*-w_0|\lesssim\eta m^\nu .
\end{equation}
Each vanishing coefficient in Lemma~\ref{T:lem:passage} is bounded
by a constant times
\[
 \eta(|u|+|v|)+|w-w_0|,
\]
by subtracting its value at $w=w_0$ and dividing that
restriction in the two groups $(A,\delta)$ and $(u,v)$.
For the remainders this estimate retains
the factor $z^\nu$ and holds also for logarithmic input derivatives.
It applies in particular to $j-1$ with bounded input derivatives.
This proves the first part of \eqref{T:eq:coarse} by
\eqref{T:eq:errdetail}. For the fixed-field derivative,
$\log p,\log q,\theta$ have derivatives $O(\omega)$.
For the $J$ remainder use $t^\nu\le\omega^\nu$.
This gives the second bound of \eqref{T:eq:coarse}.

Finally on the bounded rectangles substitute
$u=t(\e^X-1)$ and $v=t^r(\e^Y-1)$. The arguments $p,q$
are comparable to $t,t^r$, respectively. All derivatives of the
right side of \eqref{T:eq:matching} in the indicated variables and
$w$ are $O(t^\nu)$ by \eqref{T:eq:passage}, after absorbing logarithms.
Implicit differentiation gives the same bounds for $w_*$.
The constants and remainders of \eqref{T:eq:errdetail} vanish at
zero splittings, so substitution gives the claimed derivative
bounds for $E$.
\end{proof}

\section{Stationary points when the two logarithms are bounded}
\label{T:sec:bounded}

In this section and Section~\ref{T:sec:large} we study zeros
of $L$ on the closing graph $w=w_*(t)$ in the joint limit
\[
 t\downarrow0,\qquad (A,\delta,u,v)\to0,\qquad u,v\ge0 ,
\]
excluding the quadruples in the first column of
\eqref{T:eq:planes}. In differentiating along each graph we
keep the quadruple fixed. If $X,Y$ in \eqref{T:eq:XY} stay bounded, the
estimate of Lemma~\ref{T:lem:coarse} alone loses information near
the reflection families. We apply Lemma~\ref{T:lem:division} to
the derivative equation itself. Put
\[
 g(x)=\frac{1-\e^{-x}}x,\qquad
 K_1(x,y)=\frac{g(x)-g(y)}{y-x}
\]
with the continuous values at zero and on the diagonal.
Both functions are positive on bounded nonnegative arguments,
and $K_1(0,0)=1/2$.

\begin{lemma}\label{T:lem:small}
For $X,Y$ bounded and at a zero of $L$ off \eqref{T:eq:planes},
we have $\delta\ne0$, $X,Y>0$. If $X,Y$ do not both tend to
zero, then along a subsequence with a positive limiting maximum
$\D L/\delta>0$ eventually. When $X,Y\to0$, at a zero
we have $\D L/\delta=(1+e_0)X\sfn$, where $e_0=o(1)$ and
\begin{equation}\label{T:eq:Ssmall}
 \sfn=\tfrac12 Y-A+o(Y+|A|).
\end{equation}
On intervals where $A>0$, $Y/A\to2$ and $X,Y\to0$ uniformly,
there is a positive factor $\mu$ such that
$\delta^{-1}\D(\mu L)$ changes sign at most once, from
negative to positive, for $\delta\ne0$. Here we differentiate
along $w=w_*(t)$ at fixed $A,\delta,u,v$.
\end{lemma}

\begin{proof}
For the five conditions of Lemma~\ref{T:lem:division} in the
variables $X,Y$, both $L$ and $AX-BY$ vanish. In particular,
when $\delta=0$, $X=Y$ is equivalent to $u=v$.
Applying Lemma~\ref{T:lem:division} to $E$ in \eqref{T:eq:E}
with the derivative bounds on bounded rectangles in
Lemma~\ref{T:lem:coarse} gives
\begin{equation}\label{T:eq:normalizedL}
 \widetilde L=\frac{L}{1+e_0}
 = AX-BY+\delta X R,\qquad R=A e_1+Y e_2 ,
\end{equation}
where $e_i=O(t^\nu)$ with two derivatives, including along $\ell$
at fixed $A,\delta,u,v$. For $\delta=0$ any zero requires $A=0$
or $X=Y$. For $X=0$ it requires $B=0$ or $Y=0$, and for $Y=0$
it requires $A=0$ or $X=0$. These are all identities
\eqref{T:eq:planes}.

The relation $A-B=\delta(1+B)$ and the derivatives of $X,Y$
give the exact equation
\begin{align}
 \D\widetilde L+(XK_1-rg(Y))\widetilde L
    &=\delta X \sfn,\label{T:eq:ode}\\
 \sfn&=(1+B)Y K_1-A g(Y)\notag\\
     &\quad{}+\D R+\bigl(g(X)+XK_1-rg(Y)\bigr)R. \label{T:eq:S}
\end{align}
Here $K_1=K_1(X,Y)$. In fact the terms involving $AX-BY$
on the left reduce to
$X\{A[g(X)-rg(Y)]+K_1(AX-BY)\}$.
The last two terms of \eqref{T:eq:S} and their derivatives
under $\D$ are $O(t^\nu)(|A|+Y)$, since $\D Y=O(Y)$.
At a zero, \eqref{T:eq:normalizedL} and \eqref{T:eq:ode}
give $\D L/\delta=(1+e_0)X\sfn$.

If $Y$ has positive limit, $\sfn>0$. If $Y\to0$ but $X$ has
positive limit, the equation $\widetilde L=0$ yields
$|A|\lesssim|\delta|Y$ by using
$A(X-Y)=-\delta(1+B)Y-\delta X R$. Again $\sfn>0$.
If both tend to zero, \eqref{T:eq:S} gives \eqref{T:eq:Ssmall}.
In the transition range $Y/A\to2$ we have
$\D\sfn=Y/2+o(Y)>0$. If $\chi>0$ solves
$\D\chi=(XK_1-rg(Y))\chi$, then \eqref{T:eq:ode} gives
\[
 \delta^{-1}\D(\chi\widetilde L)=\chi X\sfn .
\]
Thus $\mu=\chi/(1+e_0)$ gives the assertion, including tangency.
\end{proof}

\section{Stationary points at large logarithms}\label{T:sec:large}

A large value of $X$ means that the passage at $z$ starts much closer
to the separatrix than the backward passage at $x$. We must still
allow $v$ to be very small, or both shifts to be large relative to
the passage distances. We give the estimates separately because
different reflections apply. In the joint limit specified in
Section~\ref{T:sec:bounded} we estimate
$E^\circ$ also away from zeros. We use $L^\circ=\D L$ at
zeros of $L$ only to determine the sign of the first derivative.
By $rB=A-\delta$ we have the
fixed-field identity
\begin{equation}\label{T:eq:fixedslope}
 L^\circ=\delta(1-\e^{-Y})+A(\e^{-Y}-\e^{-X})+E^\circ .
\end{equation}

\subsection{One unbounded logarithm}
We first keep the second logarithm bounded and use the symmetry
of the passages for the reverse case.

\begin{lemma}\label{T:lem:one}
If $X\to\infty$ and $Y$ is bounded, then at zeros of $L$ we
eventually have $\delta\ne0$, $Y>0$ and $\D L/\delta>0$.
The analogous assertion holds with the roles reversed.
\end{lemma}
\begin{proof}
In this range $p\sim u$ and $q\asymp t^r$. We claim
\begin{equation}\label{T:eq:one}
 |E|=o(|A|X+|\delta|Y),\qquad
 |E^\circ|=o(|A|+|\delta|Y).
\end{equation}
For the contribution obtained by varying $A$ from zero use
\eqref{T:eq:errdetail}. With $t,u,v,\delta$ fixed,
\[
 |\partial_A E|\lesssim m^\nu(1+\ell),\qquad
 |\partial_A E^\circ|\lesssim m^\nu .
\]
Indeed $\partial_A w_*=O(m^\nu)$, and $p,q,\theta$ are fixed in
this differentiation. Also $m^\nu(1+\ell)=o(X)$ because
$\ell=X+|\log p|$ and the contribution of $q^\nu(1+\ell)$ tends
to zero.

At $A=0$ both errors vanish for $Y=0$ by the fourth row of
\eqref{T:eq:planes}. Vary $Y$ from zero at fixed $t,u,\delta$.
We detail the bound that avoids multiplying $m^\nu$ by $\ell$
in this variation. We have $\partial_Y v=q$, $\partial_Y q=q$,
$\partial_Y\theta=-\theta$. Write $w_*=u-v+\zeta$.
Implicit differentiation gives
\begin{equation}\label{T:eq:zy}
 |\partial_Y w_*|\lesssim q^\nu,\qquad
 |\partial_Y\zeta|\lesssim|\delta| q^\nu .
\end{equation}
For the first estimate the explicit dependence of a passage
on the parameter $v$ contributes through $q\partial_v$.
Differentiation through its input $J+v$ gives a term bounded
by $C G(J+v)$ since $J+v\asymp q$.

For the second estimate differentiate in $\delta'$ along the
segment from $0$ to $\delta$ at fixed $t,u,Y$. Now
$v=t^{1+\delta'}(\e^Y-1)$ and $q(\delta')=t^{1+\delta'}\e^Y$.
In both $q\partial_v$ and the input term $qG'(J+v)$,
differentiation in $\delta'$ costs at most powers of $1+\ell$,
since $\partial_{\delta'}v=-\ell v$ and $\partial_{\delta'}w_*$
stays bounded by implicit differentiation. Hence
$|\partial_{\delta'}\partial_Y\zeta|\lesssim q(\delta')^\nu(1+\ell)^j$
for some fixed $j$.
With $r_\pm$ as in the proof of Lemma~\ref{T:lem:coarse},
for any fixed $j$ and $0<\nu'<\nu r_-/r_+$ we have
\[
 q(\delta')^\nu(1+\ell)^j\lesssim q(\delta)^{\nu'}
\]
uniformly for bounded $Y$. At $\delta'=0$ we have $\zeta=0$
for every $Y$. Integrating $\partial_{\delta'}\partial_Y\zeta$
therefore gives \eqref{T:eq:zy} with a decreased exponent.

At $A=0$ and fixed $t,u,\delta$, the chain rule for
$\Delta_B=\widehat B-B$ on $w_*=u-v+\zeta$ gives
\[
 \partial_Y\Delta_B
 =q(\partial_v-\partial_w)\Delta_B
   +(\partial_Y\zeta)\partial_w\Delta_B
 =O(|\delta|q^\nu).
\]
Indeed $(\partial_v-\partial_w)\Delta_B$ vanishes at
$\delta=\zeta=0$, so we use \eqref{T:eq:heightbound} for the
first term and \eqref{T:eq:zy} for the second. In particular
$-(\partial_Y\Delta_B)\log q=O(|\delta|q^\nu|\log q|)$.
All other terms of $\partial_Y E$ and $\partial_Y E^\circ$
are $O(|\delta| m^\nu)$ after decreasing $\nu$. For these
terms one uses \eqref{T:eq:zy} for parameter changes, the
logarithmic argument derivatives in Lemma~\ref{T:lem:passage} for
$qk$, and $j-1=O(|\delta|m^\nu)$ for the change in $\theta$.
This proves \eqref{T:eq:one}.

At a zero it follows from $rB=A-\delta$ that
$|A|X\lesssim|\delta|Y$. If $\delta Y=0$, then $A=0$,
which gives an excluded row. Otherwise $A=o(|\delta|Y)$.
Now \eqref{T:eq:fixedslope} and \eqref{T:eq:one} give
$L^\circ=\delta(1-\e^{-Y})+o(|\delta|Y)$.
Since $Y$ is bounded and positive, $\D L/\delta>0$.
For the reversed case interchange $x,y$ and reverse time.
At a point of the closing graph this sends
$(u,v,w,t,J,F,G)$ to $(v,u,-w,J(t),J^{-1},G,F)$.
The transformed data again lie on the closing graph by uniqueness
in \eqref{T:eq:matching}. The five families in \eqref{T:eq:planes}
are permuted among themselves. The logarithms are interchanged
up to $o(1)$ since $j=1+o(1)$, and the new $\delta$ is
$-\delta/r$. For the fixed field the new log ratio is $-L$ as
a function of the old input. The derivative of the new $\ell$
with respect to the old one is $tJ'(t)/J(t)>0$. At a zero the
fixed-field and graph derivatives agree in both charts. Thus the
orientation after division by $\delta$ is unchanged. A zero with a
vanishing shift is also excluded by the first argument in the
reversed coordinates.
\end{proof}

\subsection{Two unbounded logarithms}
When both logarithms grow, a cancellation of the two terms in
\eqref{T:eq:E} may reflect the near equality $u=v$. We measure
that equality on a logarithmic scale.

\begin{lemma}\label{T:lem:both}
At zeros of $L$ with $X,Y\to\infty$ we have $\delta\ne0$
eventually and $\D L/\delta\to1$.
\end{lemma}

\begin{proof}
Take $u\ge v$ by the reversal in Lemma~\ref{T:lem:one} if needed.
For the limit of the quotient under reversal, the derivative of
the new logarithmic coordinate with respect to the old one is
$tJ'(t)/J(t)=r+o(1)$ and $r\to1$.
Set
\[
 d_0=\log(u/v),\quad m_0=\min(X,Y),\quad
 Z=|A|d_0+|\delta|\ell .
\]
Here $m\sim u$, $q\sim v$, and $|\log v|\le r\ell$. We first
prove for some $\nu>0$ that
\begin{align}
 |E|&\lesssim u^\nu Z,\label{T:eq:both1}\\
 |E^\circ|&\lesssim u^\nu \e^{-\nu m_0} Z .\label{T:eq:both2}
\end{align}
When $d_0\ge1$ these follow from \eqref{T:eq:coarse} since
$|\log q|\le|\log u|+d_0$ and a factor $1+|\log u|$ is absorbed
by decreasing the exponent of $u$.

Suppose $d_0<1$. Then $q\asymp p\asymp u$.
First take $\delta=0$ and vary $d_0$ from zero keeping $u$ fixed.
At the starting point $E=E^\circ=0$ by \eqref{T:eq:planes}.
For this variation \eqref{T:eq:errdetail} gives
\begin{equation}\label{T:eq:bothd}
 |\partial_{d_0}E|\lesssim |A|u^\nu,\qquad
 |\partial_{d_0}E^\circ|\lesssim |A|u^\nu (t/u)^\nu .
\end{equation}
Indeed $\partial_{d_0}v=-v$, the logarithmic derivatives of $q$
are bounded, and $\partial_{d_0}\theta=O(\theta)$.
In \eqref{T:eq:matching} this yields
$\partial_{d_0}w_*=O(u^\nu)$ with one $A$ derivative, as
$q\asymp u$. The same holds for $E$ after absorbing $|\log q|$.
Every term of $E^\circ$ retains a factor
$(t/u)^\nu$ on differentiation, from $t/p,t/q$ or a positive
power of $t$. Integration in $A$ gives \eqref{T:eq:bothd}.

Next increase or decrease $\delta$ from zero to its specified value,
at fixed $t,u,v,A$. Throughout the segment
$t^{1+\delta'}\le\max(t,t^r)$, so that $q\asymp u$ and
$\omega\lesssim\e^{-m_0}$ also at intermediate points. Now
\begin{equation}\label{T:eq:bothdelta}
 |\partial_{\delta'} E|\lesssim u^\nu(1+\ell),\qquad
 |\partial_{\delta'} E^\circ|
    \lesssim u^\nu\e^{-\nu m_0}(1+\ell).
\end{equation}
To verify these bounds, note that the input derivatives of $\log q$
and $\theta$ in $\delta'$ are $-\ell\theta$ and
$-\ell\theta(1-\theta)$. By \eqref{T:eq:heightderivative},
$|\partial_{\delta'} w_*|\lesssim u^\nu$ since $m\asymp u$
on the segment. In \eqref{T:eq:errdetail}
the term $(\partial_{\delta'}\Delta_B)\log q$ is
$O(u^\nu|\log u|)$ before decreasing the exponent. The fixed-field
derivatives of $\log q,\theta$ in $\ell$ are $-r\theta$ and
$-r\theta(1-\theta)$, respectively. Their parameter derivatives
retain $\theta$ and cost at most $C(1+\ell)$. The remaining
logarithmic input derivatives satisfy Lemma~\ref{T:lem:passage}.
This proves \eqref{T:eq:bothdelta} and hence
\eqref{T:eq:both1}--\eqref{T:eq:both2}.

For $h_0(z)=\log(1+\e^z)$ the derivative is $1+O(\e^{-z})$
at positive infinity. Since $X=h_0(\log u+\ell)$ and
$Y=h_0(\log v+r\ell)$, the mean value theorem gives
\begin{equation}\label{T:eq:xygap}
 X-Y=(d_0-\delta\ell)(1+O(\e^{-m_0})).
\end{equation}
At a zero, $A(X-Y)+\delta(1+B)Y+E=0$.
Since $Y\lesssim\ell$, \eqref{T:eq:both1} and \eqref{T:eq:xygap}
give $|A|d_0\lesssim|\delta|\ell$. If $\delta=0$ this implies
$A=0$ or $u=v$, which were excluded. Thus $Z=O(|\delta|\ell)$.

If $d_0\ge\ell/2$, then $|A|=O(|\delta|)$, so
\eqref{T:eq:coarse} and \eqref{T:eq:fixedslope} immediately give
$L^\circ/\delta\to1$. Otherwise
\[
 \ell\lesssim m_0+|\log u|
\]
by $\ell=X+|\log p|$, $r\ell=Y+|\log q|$ and
$|\log q|\le|\log u|+d_0$. Thus
$\e^{-m_0}|E|+|E^\circ|=o(|\delta|)$ by
\eqref{T:eq:both1}--\eqref{T:eq:both2}.
In \eqref{T:eq:fixedslope} the exponential difference
is at most $\e^{-m_0}|X-Y|$. When $m_0=Y$ use
$|A||X-Y|\le C|\delta|Y+|E|$.
When $m_0=X$ use the alternate form
$L^\circ=\delta(1-\e^{-X})+rB(\e^{-Y}-\e^{-X})+E^\circ$
and $|B||X-Y|\le C|\delta|X+|E|$.
We again obtain $L^\circ/\delta\to1$.
\end{proof}

\section{The joint count at the triangle}\label{T:sec:joint}

We first order the possible stationary points of the closing
graph near the boundary. If some cycles have interior limits,
we use \eqref{T:eq:growth} to compare the signs of the height
difference and its derivative in the overlap of the two charts.
These signs restrict how often the graph can return to the
prescribed height as we approach the boundary.

\subsection{Ordering the stationary points}
We keep the four parameters $A,\delta,u,v$ fixed for each field.
On each set in the first column of \eqref{T:eq:planes} the
closing graph is constant at the indicated height. No horizontal
line then gives isolated intersections. By \eqref{T:eq:PQW}
the union of these sets is precisely $\{P=Q=W=0\}$.

\begin{proposition}\label{T:prop:turns}
For every sufficiently small quadruple $(A,\delta,u,v)$ with
$u,v\ge0$ and $\max(|P|,|Q|,|W|)>0$, the function $L$ on
the closing graph has at most two zeros counted with multiplicity
for sufficiently small $t>0$, uniformly in the quadruple.
If there are any, $\delta\ne0$ and $uv>0$. In order of increasing $\ell$
two distinct zeros of $L/\delta$ are simple, the first with
negative and the second with positive slope. A nonsimple zero is
a strict quadratic minimum of $L/\delta$ and is the only zero.
A zero with
nonpositive slope for $L/\delta$ requires, along sequences tending
to the base and $t\to0$,
\begin{equation}\label{T:eq:negnecessary}
 A>0,\quad X,Y\to0,\quad Y\le(2+o(1))A.
\end{equation}
\end{proposition}
\begin{proof}
The uniform statements follow by contradiction along sequences,
using the three possible ranges of $X,Y$ in
Lemmas~\ref{T:lem:small}, \ref{T:lem:one} and \ref{T:lem:both}.
The estimates immediately give \eqref{T:eq:negnecessary}. A nonsimple
zero lies in the transition range $Y/A\to2$. There $\sfn=0$
at the zero and $\D\sfn=Y/2+o(Y)>0$ by the proof of
Lemma~\ref{T:lem:small}. For the second derivative we
differentiate \eqref{T:eq:ode} along the graph. Since
$\widetilde L=\D\widetilde L=0$ at the nonsimple zero,
we obtain $\partial_\ell^2\widetilde L/\delta=X\D\sfn>0$,
so $L/\delta$ has a strict quadratic minimum.

There cannot be a zero of nonnegative slope followed by a distinct
one of nonpositive slope. Otherwise the second satisfies
\eqref{T:eq:negnecessary}. Since $X,Y$ are increasing, the first has
both arguments small as well. By \eqref{T:eq:Ssmall}, $Y/A$ tends
to two at both zeros and uniformly between them. For the
positive factor $\chi$ in the proof of Lemma~\ref{T:lem:small},
\eqref{T:eq:ode} gives
$\D(\chi\widetilde L/\delta)=\chi X\sfn$.
Here $X>0$ and $\D\sfn>0$. At the first zero $\sfn\ge0$,
so the derivative is strictly positive thereafter, even if
the initial slope is zero. This excludes the second zero.
The assertions now follow from the signs between successive
zeros. More explicitly,
two successive descending crossings or two successive ascending
crossings are impossible, and on either side of a quadratic minimum
the sign is positive. The functions are analytic for $t>0$ and
the estimates exclude an interval of zeros.
\end{proof}

\subsection{Counting interior and boundary limits together}
Suppose the total multiplicity reaches four along a sequence
tending to the triangle. Select four occurrences, allowing a
cycle to be repeated up to its multiplicity. In both the compact
and the boundary charts, the order of contact of the graph with
the prescribed height is the order of the return displacement.
Indeed in the closing equation the derivative in $w$ is nonzero,
and for each positive boundary input $F_w'$ in
\eqref{T:eq:return} is positive. Thus the return displacement
and matching difference differ by a nonvanishing factor.
In the central chart division by a nonzero radius preserves
the order. Label as in \eqref{T:eq:shifts} and pass to a
subsequence. The constant graphs of \eqref{T:eq:planes}
cannot give the selected isolated cycles.

Let $k$ of the four have limits in $T$ and $4-k$ tend to
$\partial T$. If $k=0$, Rolle's theorem with multiplicities
gives at least three zeros of $\D w_*$ and hence of $L$ by
\eqref{T:eq:graphderivative}. This contradicts
Proposition~\ref{T:prop:turns}.

\noindent\textbf{Restrictions from the interior limits.}
For $k>0$, set
\[
 \Lambda=\max(|P|,|Q|,|W|).
\]
We have $\Lambda>0$ by the exclusion of the first column
of \eqref{T:eq:planes}.
The existence of an interior cycle implies
$|w-u+v|\lesssim\Lambda$ by \eqref{T:eq:height}. Pass to a limit
\[
 (P,Q,W,w-u+v)/\Lambda\longrightarrow (p_1,p_2,p_3,p_0).
\]
On compact charts $(w_*-w)/\Lambda$ converges with derivatives to
\begin{equation}\label{T:eq:limit}
 \Phi(s)=-p_0+\sum_{i=1}^3 p_i C_i^0(s).
\end{equation}
By \eqref{T:eq:basis} the coefficients of $M,N,\e^s$ in $\Phi$ are
$-p_1+c_{21}p_2+c_{31}p_3$, $p_2$ and $-27p_3/2$, respectively.
Since $\max_{1\le i\le3}|p_i|=1$, Lemma~\ref{T:lem:ect} gives
a nonconstant $\Phi$. A cluster of $j$ cycles at a regular
position requires a zero of order at least $j$.
At the center the same conclusion in $s$ follows from the two
signed positions for each cycle and the double zero of $s$ in
signed radius. Consequently
\begin{equation}\label{T:eq:hierarchy}
 k\le3,\qquad k\ge2\ \Longrightarrow\ (p_2,p_3)\ne(0,0),
 \qquad k=3\ \Longrightarrow\ p_3\ne0 .
\end{equation}

\noindent\textbf{Stationary points near the boundary.}
By \eqref{T:eq:growth} the signs of $\Phi$ and $\Phi'$ agree and
are nonzero for sufficiently large $s$. Choose such a fixed
position in the overlap of the compact and boundary charts,
where $s=\ell-\log 27$ at the base. For each field in the
sequence, compare $w_*$ with the third splitting $w$ of that
same field. At this position $w_*-w$ and $\D w_*$ eventually have
the same nonzero sign. By a diagonal choice we let the starting $\ell$
tend to infinity so slowly that it stays on the interior side
of all $4-k$ selected boundary positions.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper plot]
  \draw[axis] (-3,-15) -- (121,-15) node[right] {$\ell$};
  \draw[guide] (0,-15) -- (0,4);
  \node[below] at (0,-15) {$\ell_0$};
  \foreach \x in {34,70,106}
    \draw[guide] (\x,-15) -- (\x,0);
  \draw[tick] (-3,0) node[left] {$w$} -- (121,0);
  \draw[blue curve]
    (0,4) .. controls (4,7.6) and (10,10) .. (16,10)
    .. controls (28,10) and (40,-10) .. (52,-10)
    .. controls (64,-10) and (76,10) .. (88,10)
    .. controls (94,10) and (100,5) .. (106,0)
    .. controls (110,-3.3333) and (114,-6.6667) .. (118,-8.5185);
  \node[PlotBlue,left] at (0,4) {$w_*$};
  \foreach \x/\y in {16/10,52/-10,88/10}{
    \draw[rust curve] (\x-5,\y) -- (\x+5,\y);
    \node[solid mark=PlotRust] at (\x,\y) {};
  }
  \foreach \x in {34,70,106}
    \node[open mark=PlotBlue] at (\x,0) {};
  \node[PlotRust,above] at (16,10) {$\D w_*=0$};
\end{tikzpicture}
\caption{The excluded case of three distinct boundary crossings for $k=1$.}
\label{fig:turns}
\end{figure}

As $\ell=-\log t$ increases towards the triangle, $w_*-w$
initially moves away from zero. Thus $\D w_*$ must vanish
before the first selected boundary intersection with height $w$.
Figure~\ref{fig:turns} shows this extra stationary point after the
starting position $\ell_0$ in the hypothetical case of three
distinct crossings for $k=1$.
If there are $d$ distinct selected positions with multiplicities
$m_1,\ldots,m_d$, there is also a zero between each successive pair.
At a repeated position the derivative has a zero of order
at least $m_i-1$. Thus by \eqref{T:eq:graphderivative} the number of
zeros of $L$ beyond the starting point is at least
\[
 1+(d-1)+\sum_{i=1}^d(m_i-1)=4-k
\]
with multiplicities. Proposition~\ref{T:prop:turns} excludes
$k=1$. For the remaining cases we compare the allowed order
of crossings with the initial sign given by the leading term
of \eqref{T:eq:limit} at infinity.

\noindent\textbf{Case 1. The exponential term is present.}
If $p_3\ne0$, then $\delta uv\ne0$ and $|A|=O(v)$ since
$Q/W=A/v$. At the starting point $L/\delta>0$, because the
dominant growth in \eqref{T:eq:limit} is $-27p_3\e^s/2$ and the
graph derivative has sign opposite to $L$. No subsequent zero
can satisfy \eqref{T:eq:negnecessary}, since
$Y/v\ge 1/(t^r+v)\to\infty$ as $v,t\to0$.
Thus no zero is possible. This excludes $k=3$ and
part of $k=2$.

\noindent\textbf{Case 2. The exponential term vanishes.}
By \eqref{T:eq:hierarchy} we need only consider
$k=2$, $p_3=0$, $p_2\ne0$.
Here $Q=\delta Au\ne0$ and the dominant growth is $p_2 s^2/2$.
Hence $L/\delta$ starts with sign $-\sgn A$.
If $A<0$, all possible zeros have positive slope, so none can
occur. If $A>0$, starting with a negative sign allows at most
one zero by Proposition~\ref{T:prop:turns}. Two simple zeros
would start with a descending crossing, and a double zero
would have positive sign on both sides. This completes the upper bound.

\subsection{Three prescribed regular levels}\label{T:sec:prescribed}
We prove the realization assertion of Proposition~\ref{T:thm:tri}
by an analytic family that allows the targets to vary in the
proof of Theorem~\ref{thm:positions}. For fixed distinct regular
levels we construct the straight line of Theorem~\ref{thm:global}
in Section~\ref{sec:lines}.

For $0<s_1<s_2<s_3<\infty$
choose constants $q_1,q_2,q_0$ so that
\begin{equation}\label{T:eq:interpol}
 C_3^0(s)+q_2 C_2^0(s)+q_1 C_1^0(s)-q_0
\end{equation}
vanishes at these three points. By \eqref{T:eq:basis},
$\operatorname{span}(1,C_1^0,C_2^0)=\operatorname{span}(1,M,N)$,
so Lemma~\ref{T:lem:ect} gives existence and uniqueness. The four-function bound gives
simplicity. We also have
\begin{equation}\label{T:eq:skipped}
 0\ne f\in\operatorname{span}(1,M,\e^s)
 \quad\Longrightarrow\quad
 f\text{ has at most two zeros on }[0,\infty)
\end{equation}
counted with multiplicity. Indeed columns $1,2,4$ of
\eqref{T:eq:rows} are polynomials of degrees zero, one and two
with positive leading coefficients, so the same Wronskian
argument applies. By \eqref{T:eq:basis} this excludes $q_2=0$.

Take $v=\eps,\ u=\theta\eps,\ A=q_2\eps$ with
$\theta=2$ or $1/2$, and solve
$Au-Bv=q_1\delta uv$ for $\delta$ near $(1-\theta)q_2\eps$.
After division by $\eps$ the derivative in $\delta$ at the origin
is one. This gives an analytic choice with $W\ne0$ for small
positive $\eps$. Thus $Q/W=A/v=q_2$ and $P/W=q_1$.
Set $w=u-v+q_0 W$. The normalized graph
$(w_*-w)/W$ converges with derivatives to \eqref{T:eq:interpol}.
The three nearby roots are simple, hence the corresponding cycles
are hyperbolic. The sign of
$W$ can be reversed by switching $\theta$. At the innermost
root this reverses the stability, since the derivative of the
return displacement in $w$ is nonzero and has a fixed sign
near the specified level. The choices in these coordinates determine actual
quadratic coefficients by the inverse of the analytic chart
\eqref{T:eq:shifts}--\eqref{T:eq:ratios}.

This proves the regular realization in Proposition~\ref{T:thm:tri}.
\qed

\subsection{A polynomial family with three cycles}\label{T:sec:example}
We can give the coefficients directly without inverting the
coordinate change \eqref{T:eq:shifts}--\eqref{T:eq:ratios}.
In \eqref{T:eq:normal} take
\begin{equation}\label{T:eq:example}
 \begin{aligned}
 (a,b,c)&=(1+60\eps,1,1-60\eps),\\
 (d,e,f)&=(\eps+130\eps^2,-2\eps,\eps-130\eps^2+14280\eps^3).
 \end{aligned}
\end{equation}
For every sufficiently small $\eps>0$ there are three hyperbolic
limit cycles. On the section $x=y=r$, $3/40\le r\le7/25$,
each crosses in a different open interval between successive
entries of the list
\begin{equation}\label{T:eq:tests}
 r=7/25,\quad 1/5,\quad 1/8,\quad 3/40,\qquad
 s=-\log(27r^2(1-2r)).
\end{equation}
Indeed, on this interval and a small fixed neighborhood
inside $(0,1/3)$ we have
\[
 \dot x-\dot y=2r(3r-1)+(3-60r)\eps+130\eps^2<0
\]
uniformly for small $\eps$, since the constant term is bounded
away from zero.

We compute the displacement for an analytic family in
\eqref{T:eq:normal} through the base. The same calculation
will apply in Section~\ref{sec:lines}. Let $P_\eps(r)$ be
the first return for $r$ in a compact subinterval of
$(0,1/3)$.
Close the return arc by the segment from $P_\eps(r)$ to $r$.
Write $\mathcal F_\eps(r)$ for the outward flux of $\mu X$ divided by the
$\mu$-weighted area of this disk, with $\mu=\prod x_i^{b_i}$
and $b_i=a_i-1$. By \eqref{T:eq:divergence},
$\mathcal F_\eps=-2D+\sum b_i d_i R_i$, where $R_i$ now denotes the
weighted mean of $1/x_i$ on the disk closed by the segment.
Only the segment contributes to the flux. Since the motion is
clockwise and $\dot x-\dot y<0$ there, $\mathcal F_\eps$ is
$P_\eps(r)-r$ times a negative analytic factor.

Suppose $D,\sum b_i d_i=O(\eps^3)$. The condition
$D'(0)=0$ alone gives $\partial_\eps(P_\eps(r)-r)|_{\eps=0}=0$ at fixed $r$,
since each $b_i d_i$ is of order at least two. The first
variation of the field is a sum of the two integrable
variations in Step 2 of Proposition~\ref{T:prop:compact}.
Thus the first variation of the disk is the one used in
\eqref{T:eq:variation}, with the level variation determined
by $r$. The common linear term multiplies $\sum b_i d_i$.
Consequently $\mathcal F_\eps=O(\eps^3)$ and
\begin{equation}\label{T:eq:openflux}
 [\eps^3]\mathcal F_\eps=[\eps^3]\left(-2D+R\sum b_i d_i+
        C\sum b_i^2 d_i+J_0\sum b_i d_i k_i\right).
\end{equation}
A simple zero of this coefficient gives a hyperbolic cycle
by the implicit function theorem applied to $\mathcal F_\eps/\eps^3$.

For \eqref{T:eq:example} both order conditions hold.
By \eqref{T:eq:openflux} and \eqref{T:eq:RCJ} we obtain
\[
 \begin{aligned}
 [\eps^3]\mathcal F_\eps
 &=-28560+15600R+7200C-120J_0\\
 &=-120\bigl(28+40M+120N-27\e^s\bigr).
 \end{aligned}
\]

For the sign checks here and in Section~\ref{sec:lines}
use $\Area_0$ from \eqref{T:eq:series}. By \eqref{T:eq:rows}
the coefficients of $(\lambda_0+\lambda_1M+\lambda_2N+
\lambda_3\e^s)\Area_0$ in $z_0$ are
\begin{equation}\label{T:eq:checkcoeff}
 B_n=\frac{\lambda_0 p_{n-1}+\lambda_1 S_{n-1}+\lambda_2 T_{n-1}}n
       +\lambda_3 S_n,\qquad n\ge1 .
\end{equation}
As $p_n\le1$ and $S_n,T_n\le n$, we have $|B_n|\le C_*n$
for $C_*=\sum_{i=0}^3|\lambda_i|$. For $0\le z_0<1$,
\begin{equation}\label{T:eq:tail}
 \left|\sum_{n>256}B_nz_0^n\right|
 \le C_*\,\frac{z_0^{257}(257-256z_0)}{(1-z_0)^2}.
\end{equation}
For $(\lambda_0,\lambda_1,\lambda_2,\lambda_3)=(28,40,120,-27)$
we have $C_*=215$. Summing through
$n=256$ and including \eqref{T:eq:tail} places
$1000(28+40M+120N-27\e^s)\Area_0$ at the four positions of
\eqref{T:eq:tests}, respectively, in
\[
 (37,39),\quad (-152,-150),\quad (1300,1320),\quad
 (-11240,-11220).
\]
The area is positive there. The three sign changes thus give
three distinct zeros, all simple by Lemma~\ref{T:lem:ect},
and hence the three cycles.

\section{Attaining the bound and prescribing simultaneous limits}\label{sec:realize}

For Theorem~\ref{thm:global} we find one perturbation direction
for the prescribed distinct regular ovals of the original
Hamiltonian. For Theorem~\ref{thm:positions} we let the ovals
and possibly the Hamiltonian vary. The ovals remain distinct
even when their limits coincide, and one further perturbation
gives cycles near all of them.

\subsection{Interpolation at two ovals}
Write $C(h)$ for the centroid of the disk bounded by a regular
oval, with energy increasing from the center. The following
two classes suffice for the Hamiltonians prepared in
Section~\ref{sec:prepare}. We treat the remaining original
bases in Section~\ref{sec:lines}.

\begin{lemma}\label{lem:interpolate}
Suppose either that $H_3$ has three distinct real factors and
the four critical values are distinct, or that $H$ has
form \eqref{eq:H} with $c_0<0$ and $d_0\ne0$.
For any two distinct regular ovals, possibly in different annuli,
the two centroids are distinct and the line through them is
transverse to both centroid curves. A quadratic perturbation
in a single direction gives two hyperbolic cycles tending to
the specified ovals.
\end{lemma}
\begin{proof}
In the first case there is just one annulus.
By Corollary~\ref{cor:generic} every line intersects the
parametrized centroid curve at most twice with multiplicities.
In particular the two centroids cannot coincide, since a line
through the common point annihilating the derivative at one
position would give at least three intersections. A secant
at distinct centroids must likewise be transverse at each.

In the second case the centroid on side $s$ has coordinates
\begin{equation}\label{eq:centroid}
 (s\xi,-s d_0\eta)
\end{equation}
in the notation of Lemma~\ref{lem:rational}. The midpoint
and Jacobian calculation in the proof of
Corollary~\ref{cor:generic} uses only \eqref{eq:H} at scale one.
On one side strict curvature and $\xi'<0$ give the result.
Between sides the secant has slope
$-d_0(\eta_++\eta_-)/(\xi_++\xi_-)$, of sign opposite
to the slopes $-d_0\eta'/\xi'$ of both tangents.

Write the line as $a+bx+cy=0$ and put
\begin{equation}\label{eq:perturb}
 Y=(ax+bx^2/2+cxy,0),\qquad X=X_H+\eps Y .
\end{equation}
At either oval the first variation in a flux coordinate is,
up to orientation, the disk area times $a+bC_x(h)+cC_y(h)$
by the divergence theorem. Both zeros are simple. Taking one
sufficiently small nonzero $\eps$ gives the two cycles, and
changing its sign reverses their stabilities.
\end{proof}

\subsection{One direction for prescribed regular ovals}\label{sec:lines}
The secant construction of Lemma~\ref{lem:interpolate} uses
the first variation of the flux. When the centroids in an
annulus are collinear or even coincide, we choose a straight
line of fields along which a higher variation has simple
zeros at the prescribed ovals.

\begin{proposition}\label{prop:lines}
At a nontriangular base let two distinct regular ovals be given,
in the same or different original period annuli. At a triangular
base let three distinct regular ovals be given. There is a fixed
real quadratic field $Y$ such that $X_H+tY$ has hyperbolic
cycles approaching all the specified ovals as $t\downarrow0$.
In a single nest either alternating order of stability is
possible. In two nests either cycle may be the attracting one,
with the other repelling.
\end{proposition}
\begin{proof}
\textbf{Case 1. Nontriangular bases with a simple real direction.}
Lemma~\ref{lem:interpolate} applies for three simple real
directions with four distinct critical values and also for
$c_0<0$ with $d_0\ne0$. When $c_0=0$ and $d_0\ne0$, the finite well
lies on just one side. Formula \eqref{eq:centroid} and
Lemma~\ref{lem:rational} with $a=0$, $d_1>0$ in \eqref{eq:V}
give the same transverse secant on that side, so we can use
\eqref{eq:perturb}.

For three real directions and three distinct critical values,
Section~\ref{sec:normalform} gives $d_0=0$ and $\rho_0>0$.
We treat all the remaining cases with $d_0=0$ together.
Write $f(x)=\rho_0+b_0x+c_0x^2$ and $L(x)=a+b x$.
For free real coefficients $a,b,\gamma$ and $\kappa=\pm1$
consider the line
\begin{equation}\label{eq:oddline}
 \begin{aligned}
 \dot x&=(2+\kappa t)xy+2t x L(x)+t \gamma,\\
 \dot y&=f(x)-y^2-2t(L(x)+xL'(x))y .
 \end{aligned}
\end{equation}
The affine divergence $\kappa t y$ has zero mean on each disk
bounded by an unperturbed oval. With $k=2+\kappa t$ use the shear
$y_{\rm new}=y_{\rm old}+2t L(x)/k$. Then \eqref{eq:normal}
has $d=t \gamma/k$ and
$\alpha+\beta x=-2\kappa t^2 L(x)/k$. Thus the velocity
coefficient of \eqref{eq:lienard} at scale one is exactly
\[
 -\frac{\kappa t^2}{k}\left(2L(x)+\frac{\gamma}{x}\right),\qquad
 x=s q .
\]
On a regular disk the averages of $x,1/x$ in the limiting
$(z,v)$ plane are $(s\xi,s\eta)$. For $c_0\le0$ their curve
on either side has nonzero first coordinate derivative and
strict curvature by Lemma~\ref{lem:rational}. For $c_0>0$
with $d_0=0$, Lemma~\ref{lem:realthree} gives nonzero curvature
and $\xi'>0$ at interior energies if the right barrier is lower,
$\xi'<0$ if the line is lower. Equality of the barriers would
give a triangle.

Thus a secant gives the two desired simple zeros. For targets
on opposite sides $c_0<0$, so the secant slope is positive
and both tangent slopes are negative by Lemma~\ref{lem:rational}.
Choose $a,b,\gamma$ so that $2a+2b(s\xi)+\gamma(s\eta)=0$ is
the secant equation. The regular flux argument of
Lemma~\ref{lem:flux}, divided by $t^2$, gives the two simple
cycles. The choice $\kappa=\pm1$ gives either stability order.

\medskip\noindent\textbf{Case 2. A triple direction.}
In the finite coordinates of \eqref{eq:BT} choose an affine
function $L$ of $y$, a free coefficient $\gamma\in\R$
and $\kappa=\pm1$. Take
\begin{equation}\label{eq:BTline}
 \dot x=y^2-y+t(\kappa x^2/2-xL'(y)),\qquad
 \dot y=x+t(\gamma x^2+L(y)).
\end{equation}
For $\mu=\exp(-\kappa t y)$ the exact weighted divergence
divided by $\mu$ is $-\kappa t^2(\gamma x^2+L(y))$.
The change of variables following \eqref{eq:BTflux} gives
$(y,x^2)=((1-z)/2,v^2/8)$. By the proof of
Lemma~\ref{lem:btmoment} the disk means of $v^2$ and
$z(z^2-1)$ agree. Thus the curve of disk means of $y,x^2$
has strict curvature and a strictly increasing first coordinate
with nonzero derivative. With bars denoting disk means, choose
$L,\gamma$ so that $L(\bar y)+\gamma\overline{x^2}=0$ is the secant
through the two targets. The flux divided by $t^2$ has two simple limiting
zeros. Again $\kappa$ can take either sign.

\medskip\noindent\textbf{Case 3. A triangle.}
With $s$ as in \eqref{T:eq:area}, let $p,q,\lambda$ be chosen
so that
\begin{equation}\label{eq:pencilinter}
 N(s)+pM(s)+q-\tfrac{27}{2}\lambda\e^s
\end{equation}
vanishes at the three given levels. Such a choice exists uniquely
by \eqref{T:eq:skipped} in Section~\ref{T:sec:prescribed}.
The four-function bound of Lemma~\ref{T:lem:ect} gives
simplicity and the bound for $1,M,N$ excludes $\lambda=0$.
Put
\[
 U=5/2-p,\qquad K_*=2q+3U-3 .
\]
To obtain a multiple of \eqref{eq:pencilinter} in
\eqref{T:eq:openflux}, we will prescribe $[t^2]d=\lambda U$
and $[t^3]D=\lambda K_*$ after normalization to
\eqref{T:eq:normal}. We choose a real root $h$ of
\begin{equation}\label{eq:linecubic}
 h^3-h^2/2+\lambda(U+1/2)h-K_*\lambda^2=0
\end{equation}
and set $g=U+(h^2-h/2)/\lambda$. In the original triangle
coordinates use
\begin{equation}\label{eq:pencil}
 \begin{aligned}
 \dot x&=x\big((1+tg)x+(2-t)y-1+2th\big)+2th y+t(\lambda-h),\\
 \dot y&=y\big(1+t(1-2h)-2(1+tg)x-(1+t)y\big)-2\lambda t .
 \end{aligned}
\end{equation}
For the affine change of variables set
\[
 L=1+tg,\qquad \omega=\frac{2th L}{2-t},\qquad
 T=1+\frac{4t^2h(1+2g)}{4-t^2} .
\]
Take new coordinates $X=(Lx+\omega)/T$, $Y=y/T$ and divide the
field by $T$. Direct substitution gives \eqref{T:eq:normal}
with
\begin{equation}\label{eq:penconvert}
 \begin{aligned}
 (a,b,c)&=(1+t,1,1-t),\qquad D=\frac{t(T-1)}{2T},\\
 d&=\frac{\omega^2+\omega(1-2th)+Lt(\lambda-h)}{T^2},
             \qquad e=-2\lambda t/T^2 .
 \end{aligned}
\end{equation}
Thus $e=-2\lambda t+O(t^3)$ and
\[
 d=\lambda t+(h/2-h^2+g\lambda)t^2+O(t^3),\qquad
 D=h(g+1/2)t^3+O(t^4).
\]
The choice of $g$ gives $[t^2]d=\lambda U$, and
\eqref{eq:linecubic} is precisely $h(g+1/2)=\lambda K_*$
after substitution and multiplication by $\lambda$.
Here $b_i=a_i-1$, so $\sum b_i d_i=t(d-f)=O(t^3)$
with $f=D-d-e$.
Using the coefficients $k_i$ of the linear form in
\eqref{T:eq:coordinate}, we obtain
\[
 [t^3]\Bigl(D,\sum b_i d_i,\sum b_i^2d_i,\sum b_i d_i k_i\Bigr)
   =(\lambda K_*,2\lambda U,2\lambda,-2\lambda^2).
\]
Thus \eqref{T:eq:openflux} with parameter $t$ and
\eqref{T:eq:RCJ} give the cubic coefficient of the normalized
outward flux
\[
 -2\lambda K_*+2\lambda U R+2\lambda C-2\lambda^2 J_0
   =-4\lambda\big(N+pM+q-\tfrac{27}2\lambda\e^s\big).
\]
All lower coefficients vanish. The simple zeros give the
three cycles, and $t\mapsto-t$ reverses their stabilities.
\end{proof}

For an explicit straight line take $t=427\eps$ and
$(\lambda,g,h)=(6,-148,174)/427$ in \eqref{eq:pencil}.
Then $427$ times \eqref{eq:pencilinter} is
\[
 94+70M+427N-81\e^s .
\]
For $(\lambda_0,\lambda_1,\lambda_2,\lambda_3)=(94,70,427,-81)$
use \eqref{T:eq:checkcoeff}--\eqref{T:eq:tail} with $C_*=672$.
The product $(94+70M+427N-81\e^s)\Area_0$ takes values in
$(0.685,0.686)$, $(-0.152,-0.151)$,
$(0.237,0.238)$ and $(-22,-21.999)$ at the four positions
in \eqref{T:eq:tests}, respectively.
Thus one fixed direction with integer coefficients
produces three cycles at distinct regular levels.

\subsection{Preparing two ovals for prescribed limits}\label{sec:prepare}
We now turn to the pairs of Theorem~\ref{thm:positions}.
For each nontriangular base we give a polynomial family $H_t$
of Hamiltonians tending to $H$ as $t\downarrow0$ and satisfying
the hypotheses of Lemma~\ref{lem:interpolate} after affine and
time changes. We choose two distinct regular ovals of the same
$H_t$ smoothly for $t>0$, one for each prescribed position.

An original center persists and we can prescribe any of its
limiting levels. Indeed, measure energy from that center with
the sign chosen to give a minimum, and use affine polar coordinates
depending smoothly on $t$ to write it as
$r^2(1-rP_t(\theta))$. Along directions with $P_t>0$ the first
radial maximum has value $4/(27P_t^2)$. Thus the first boundary
energy is
\begin{equation}\label{eq:outer}
 h_b(t)=4/(27\max_\theta P_t(\theta)^2)
\end{equation}
since $P_t$ is odd under reversal of direction. Indeed the
inner radial solution exists with positive radial derivative up
to this energy in every direction, and at equality a maximizing
direction gives a critical point. The inner solution is continuous
also at equality by uniqueness on the closed increasing branch.
It follows that $h_b(t)=h_b(0)+O(t)$ and that the ovals converge
to the indicated compact sets, including the entire boundary.
For target energy $h<h_b(0)$ take $h+i\sqrt t$, and at the boundary
take $h_b(0)-i\sqrt t$, with $i=1,2$ for the two choices.
They are distinct on a common annulus for small $t$ even for
repeated targets.

We specify the Hamiltonians and the additional positions in
four cases.

\medskip\noindent\textbf{Case 1. Three simple real directions.}
Add $t$ times a real linear form separating all the critical
points. Its values there are the derivatives of the continued
critical values at zero. Hence all four values are distinct for
small $t>0$.

\medskip\noindent\textbf{Case 2. One real direction and a conjugate pair.}
In \eqref{eq:H} take $\rho=\rho_0+t$ and keep $d=d_0$ if
$d_0\ne0$, taking $d=t^2$ otherwise. Keep $b,c$ fixed.
At a double zero of $V'$ off the line the increase in $\rho$
splits the zero into a maximum and a minimum at separation
comparable to $\sqrt t$ since $V'''>0$. The minimum gives
a new center. If instead the multiple point lies on the line,
take $b_0>0$ as in Section~\ref{sec:multipleline}.
On the negative side at scale one, \eqref{eq:lienard} gives
$U(tu)/t=1-b_0u+t(c_0u^2-u^{-2})$.
Thus there is a center at $|x|\sim t/b_0$ and $y=O(t)$.

In either case the new center $C_t$ tends to the prescribed
degenerate point. For a point off the line the smaller absolute
eigenvalue of the Hessian is comparable to $\sqrt t$ by the
potential representation. For a point on the line it is
comparable to $t$ by $H_{yy}=2x$, $H_{xy}=2y$ and
$H_{xx}\to-b_0$.
Choose the sign of $E_t=\pm(H_t-H_t(C_t))$ to give a minimum.
The third derivatives are bounded, so for fixed $c,c'>0$
sufficiently small,
\[
 D^2 E_t\ge ct I\quad\text{on }B(C_t,c't),\qquad
 \min_{\partial B(C_t,c't)} E_t\gtrsim t^3 .
\]
Thus the levels $E_t=it^4$, $i=1,2$, give ovals shrinking
to the prescribed point.

\medskip\noindent\textbf{Case 3. A double direction.}
Take $b_0>0$ and $c=-t$. Keep $\rho,b$ fixed and choose $d$
as in Case 2. In the positive well use $q=t x$.
With $q_a$ the unscaled left endpoint of
Section~\ref{sec:doublewell}, the scaled saddle and center
abscissas are
\[
 t q_a=t(u_*+O(t)),\qquad q_e(t)=b_0+O(t),
\]
by the simple roots in the two scales, with $t q_a=O(t^3)$
if $d_0=0$. The potential increases to infinity to the right
of the minimum, so every left turn strictly between these two
points gives a regular oval. To prepare the positions of
Proposition~\ref{prop:double}, use the following left turns.
\[
\begin{array}{c|c}
 \text{limiting position} & \text{left turn in }q\\ \hline
 \text{scaled center} & q_e(t)-i\sqrt t\\
 \text{scaled oval with left turn }q_0 & q_0+i\sqrt t\\
 \text{outer curve},\ u=\infty & i\sqrt t\\
 \text{outer curve},\ u<\infty & t(u+i\sqrt t)
\end{array}
\]
The energy estimates in the proof of Proposition~\ref{prop:double}
apply to these ovals with $G=0$ and $\sigma=t$. The unscaled
minimum of $x$ is the listed left turn divided by $t$.
The two choices are distinct
whenever two such ovals are requested. For a common outer
curve the smaller minimum belongs to the outer orbit.

For $\min q=\sqrt t$ we have $\min x=t^{-1/2}$ and
$\max x\sim3b_0/(2t)$. By $|y|\lesssim\sqrt{1+x}$ the least
and greatest distances from the origin have orders $t^{-1/2}$
and $t^{-1}$, respectively. The cycles chosen below within
Hausdorff distance $t$ of these ovals thus escape uniformly
in our sense, with unbounded ratio in \cite[Definition 3.1]{GI02}.

\medskip\noindent\textbf{Case 4. A triple direction.}
Use the Hamiltonian
\[
 H_t=x^2/2+y^2/2-y^3/3+t x^3/3 .
\]
Its four critical points have coordinates in
$\{0,-1/t\}\times\{0,1\}$, and all four values are distinct.
The leading cubic has just one simple real direction, so after
\eqref{eq:H} we have $c_0<0$ and $d_0\ne0$. In fact $d_0=0$
would give a repeated critical value or a multiple point.
The second center $C_t=(-1/t,1)$ has Hessian $-I$.
The ovals $H_t(C_t)-H_t=it$, $i=1,2$, escape uniformly.

After translation by $C_t$ the Hamiltonian fields converge
smoothly with linear frequency one at the origin. The flat
perturbation chosen below has coefficient norm $\eta=o(t^2)$,
hence $C^1$ norm $O(\eta/t^2)=o(1)$ on a fixed translated ball.
At the continued equilibrium $C_t+o(1)$ the imaginary parts
of the eigenvalues therefore tend to $\pm1$, so \textup{(H2)}
of \cite[p.~1047]{GI02} fails.

\subsection{Passing to a smooth arc}
\label{sec:smootharc}
For fixed $t>0$ we use Lemma~\ref{lem:interpolate} for a pair
and Section~\ref{T:sec:prescribed} for a triple. The allowed
perturbation size $\eps$ may shrink as $t\downarrow0$. We choose
$\eps$ smoothly so that the cycles exist for every sufficiently
small $t>0$ and the perturbation of the prepared Hamiltonian
field is flat at zero.

\begin{lemma}\label{lem:flatselection}
Let $D(t,\eps)$ be a smooth finite-dimensional vector function
defined near $\{(t,0):0<t<t_0\}$, with $D(t,0)=0$. Suppose
a condition on $(t,\eps)$ holds for all sufficiently small
$\eps>0$ locally uniformly in $t>0$. There exists a smooth
$\eps(t)>0$ for $t>0$ small satisfying the condition, for
which $\eps(t)$ and $D(t,\eps(t))$ extend smoothly by zero
with all derivatives zero at $t=0$.
\end{lemma}
\begin{proof}
On each compact interval $[2^{-n-1},2^{-n}]$ for large $n$,
a sufficiently small $C^n$ norm of a positive function $\eps$
ensures the condition and bounds the $C^n$ norms of both
functions by $2^{-n^2}$. This follows from smoothness on a
neighborhood of the compact zero section and $D(t,0)=0$.
Take a smooth locally finite partition of unity subordinate
to slightly enlarged dyadic intervals. Give each member a
strictly positive constant coefficient small enough that their
sum has all the required bounds. Indeed each member meets only
finitely many of the compact intervals, and on each such interval
one divides the admissible norm among the finitely many members
meeting it. These bounds give the asserted extension.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:global} and \ref{thm:positions}]
\textbf{The plane bound.}
If a neighborhood bound failed, we could take fields tending
to the base and select in each field three cycle occurrences,
or four at a triangle, repeating a cycle at most up to its
multiplicity. For this finite list take a common subsequence
in all localization and counting arguments. For a simple real direction with
$c_0>0$ outside the triangle, Section~\ref{sec:squarefree} bounds
the only possible nest by two. For $c_0\le0$ use the joint
bound \eqref{eq:joint}. For a triple factor, Lemma~\ref{lem:remote}
allows at most one distant nest. Sections~\ref{sec:btfinite},
\ref{sec:btmonotone} and \ref{sec:btlower} bound each nest
and Section~\ref{sec:btjoint} gives the joint bound.
At a triangle the contradiction follows from
Proposition~\ref{T:thm:tri}, proved in
Section~\ref{T:sec:joint}.

\textbf{Attainment and stability.}
Choose any two distinct regular ovals at a nontriangular base
or three at a triangle. By Proposition~\ref{prop:lines} we
attain the bound along a straight line with these ovals as
limits. Whenever distinct cycles attain the bound, each is
simple. Their stabilities alternate in a nest by
Section~\ref{sec:orbitgeometry} and are opposite in disjoint
nests by Sections~\ref{sec:disjoint} and \ref{sec:btjoint}.

\textbf{Possible limits.}
For a single sequence of cycles the same localization arguments
give the three alternatives of Theorem~\ref{thm:positions} after
passage to a subsequence.

\noindent(1) For a simple real direction the limiting turns
in Sections~\ref{sec:squarefree}--\ref{sec:doublewell}
give the finite levels in the original wells. When the
boundary meets $x=0$, the argument following
\eqref{eq:finitebound} includes the whole segment on the line,
reduced to the origin in
Section~\ref{sec:multipleline}. For a triple direction see
Section~\ref{sec:btfinite}, and for a triangle see the ray
argument after Lemma~\ref{T:lem:normalize}.

\noindent(2) Off the line, Proposition~\ref{prop:cusp}
applied in Section~\ref{sec:squarefree} gives collapse to the
double critical point. On the line, undoing the scaling
\eqref{eq:smalllimit} in Section~\ref{sec:multipleline}
gives collapse to the degenerate equilibrium.

\noindent(3) Proposition~\ref{prop:double} describes escape
for a double factor. Lemma~\ref{lem:remote} gives uniform
escape for a triple factor. For square-free $H_3$ all cycles
remain in a common bounded set by Sections~\ref{sec:squarefree}
and \ref{sec:multipleline}.

\textbf{Simultaneous realization.}
For a nontriangular base we apply Lemma~\ref{lem:interpolate}
to the two ovals of Section~\ref{sec:prepare}.
Order the two ovals once and let $C_1,C_2$ be the centroids
of their disks in the original plane. Affine changes preserve
centroids and transversality of the secant. In \eqref{eq:perturb}
take
\[
 (a,b,c)=(1,C_{1x},C_{1y})\times(1,C_{2x},C_{2y}) .
\]
This vector is nonzero and varies smoothly for $t>0$.

For the triangle we keep the Hamiltonian fixed and choose
three distinct ordered regular energies tending smoothly to
the requested levels. For example interpolate linearly from
the target energies to a fixed strictly ordered triple in
$(0,1/27)$ using $t$ as the weight of the latter. Apply
\eqref{T:eq:interpol} and the analytic parameter choices of
Section~\ref{T:sec:prescribed}. They depend smoothly on $t>0$
since interpolation is nonsingular.

\textbf{Choice of a common parameter.}
In both cases let $D(t,\eps)$ be the change in the twelve
coefficients from the prepared Hamiltonian to the perturbed
field. For each fixed $t>0$ we impose the following conditions
simultaneously for all sufficiently small $\eps>0$.
The cycles must be distinct and simple. For each selected oval
$O$ take the cycle $\Gamma$ continuing the simple zero at $O$
and require
$d_H(\Gamma,O)<t$ in the original plane, where
$d_H$ denotes Hausdorff distance. For a double direction the
first of the following conditions applies to every escaping
target and the second to every occurrence of the scaled outer
curve, including $u=+\infty$.
\[
 d_H(\Gamma_{\rm sc},O_{\rm sc})<t,\qquad
 \left|\min_{\Gamma_{\rm norm}}x-\min_{O_{\rm norm}}x\right|<t .
\]
Here each curve uses its own field's coordinates in
\eqref{eq:normal} for the subscript $\rm norm$ and the further
rescaling of Proposition~\ref{prop:double} for $\rm sc$.

By simplicity of the zeros at the ovals and continuity of the
coordinate changes at each fixed $t$, these conditions hold
locally uniformly in $t>0$. Applying Lemma~\ref{lem:flatselection}
to the entire list gives one choice of $\eps(t)$ for which
$D(t,\eps(t))$ is flat at zero. Since the Hamiltonian changes
were polynomial, we obtain a smooth arc through the original
field.

By continuity and simplicity the cycle continuing the first
chosen oval has constant stability for $t>0$ small. We can
reverse it by negating the direction in \eqref{eq:perturb}
for pairs or by switching $\theta$ and hence the sign of $W$
for triples in Section~\ref{T:sec:prescribed}. The plane
bound and the relative stabilities proved above then give
both assignments for the full list.
\end{proof}

\ifdefined\PlaneBoundOnly
\section*{Declaration of AI use}
The author used OpenAI Codex (GPT-6.3 Astra) to assist with developing
and drafting mathematical arguments, editing the manuscript, and
checking proofs and symbolic calculations. The author takes full
responsibility for the mathematical claims and the final text.
\fi

\end{document}